\documentclass[10pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,bookmarksnumbered=true]{hyperref}
\hypersetup{
 pdftitle={Linear-Key Unclonable Encryption with Multiplicative Recovery Bounds for Commuting Receivers},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Joint message recovery and distinguishing with one fresh secret key}
}
\newtheorem{theorem}{Theorem}
\newtheorem*{labelbound}{Joint test bound}
\newtheorem{corollary}{Corollary}
\newtheorem*{criterion}{Comparison principle}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{transfer}{Fixed-message transfer}
\newtheorem*{propagation}{Corollary (Propagation to the last block)}
\newtheorem*{directframe}{Direct frame lemma}
\newtheorem*{headerbound}{Single-ciphertext header theorem}
\newcommand{\Fm}{F^{\rm msg}}
\newcommand{\Ft}{F^{\rm term}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\K}{\mathcal K}
\newcommand{\G}{\mathcal G}
\newcommand{\bn}{\mathsf b}
\newcommand{\cn}{\mathsf c}
\newcommand{\tp}{\mathsf T}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pstr}{p_{\mathrm{STR}}}
\newcommand{\pind}{p_{\mathrm{IND}}}
\newcommand{\win}{p_{\mathrm{win}}}
\newcommand{\qc}{\mathcal{C}_{qc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\re}{Re}

\newcommand{\rms}{\mathrm{rms}}
\newcommand{\logp}{\log_2^{+}}
\allowdisplaybreaks[1]

\title{Linear-Key Unclonable Encryption\\
with Multiplicative Recovery Bounds\\
for Commuting Receivers}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\and Peiwei Wu}
\date{December 31, 2026; expanded January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We construct a stateless linear-key unclonable encryption scheme
with joint recovery probability at most \(2^{-m}(1+2^{-\lambda})\)
and joint distinguishing probability at most
\(1/2+2^{-\lambda-(m+1)/2}\) for any finite number \(t\ge2\) of
commuting receivers on an arbitrary Hilbert space, even when their
algebras are of type~III.
A splitter distributes one ciphertext before the receivers learn
the entire fresh key. They can guess a uniform \(m\)-bit message with
probability \(2^{-m}\) by agreeing on an answer in advance. The recovery bound
limits their relative gain over this strategy to \(2^{-\lambda}\).
In the distinguishing game they must all identify a fair choice
between two prescribed messages.

The scheme uses \(16m+14\lambda+22\) secret bits and
\(n=2m+2\lambda+4\) qubits. It achieves perfect decryption and secrecy
with \(O(n^2)\) Boolean operations and Clifford gates. Both bounds
follow from one estimate for tests of a hidden label. A polynomial
hash and quadratic phases determine the third moments of each
message block. A variational decomposition over mutual commutants
lets us count the guessing probability exactly once. For distinguishing
alone, perfect decryption forces advantage of order at least
\(2^{-(n-m)/2}\). Successive Pauli measurements attain this order
with \((1+o(1))n\) key bits when \(n-m\) tends to infinity sublinearly
in \(n\).
\end{abstract}

\section{Introduction}\label{sec:intro}

Two receivers who agree in advance on a fixed answer recover a
uniform \(m\)-bit message together with probability \(2^{-m}\).
If one keeps the entire ciphertext and decrypts perfectly after key
release while the other sticks to the agreed answer, their joint
success probability stays the same. How much can splitting the
ciphertext improve the chance that \emph{both} are right?
Even an exponentially small additive error of \(2^{-m/2}\) would leave
room for a gain by a factor of order \(2^{m/2}\).

We ask for a multiplicative bound in the splitting game of
Broadbent and Lord~\cite{BL}. A splitter distributes one ciphertext
before the receivers learn the fresh secret key. They then receive the
entire key and answer without communicating. In \emph{UE-STR} all must
recover the uniform message. In \emph{UE-IND} all must identify a fair
bit selecting one of two distinct messages fixed before key generation.
In the commuting-operator model \(\qc\), effects at different sites
commute for every pair of keys. We write \(\pstr,\pind\) for the
respective suprema of unanimous success over strategies and, in
UE-IND, over message pairs.

\begin{theorem}[Simultaneous recovery and distinguishing bounds]\label{thm:joint}
For integers \(m,\lambda\ge1\) a single stateless symmetric scheme
encrypts \(m\) bits into \(n=2m+2\lambda+4\) qubits using exactly
\(\ell=16m+14\lambda+22\) independent fair key bits, including the mask,
and \(m+2\lambda+4\) private fair bits. Decryption is perfect and each
message has mean ciphertext \(I/2^n\). Encryption and decryption are
uniform and use \(O(n^2)\) Boolean operations and Clifford gates.
For every finite number \(t\ge2\) of receivers in \(\qc\),
\[
  \boxed{\displaystyle
    \pstr\le 2^{-m}(1+2^{-\lambda}),\qquad
    \pind\le\tfrac12+2^{-\lambda-(m+1)/2}.}
\]
The bounds hold on arbitrary Hilbert spaces, including for type~III
von Neumann algebras. They require neither computational assumptions
nor a Connes embedding assumption.
\end{theorem}

Since a fixed answer achieves \(2^{-m}\), the leading coefficient
approaches its optimum of one as \(\lambda\) grows. Even for fixed
\(\lambda\) we have \(\log_2\pstr=-m+O(1)\). Both games use the same
encoder and key law, with one fresh key for one ciphertext. The
receiver strategies may differ. An abort or missing answer counts as failure.
Accepting states retain their original subnormalized mass.
A local abort outcome can be assigned an ordinary answer for an
upper bound, and a splitter that aborts can supply a fixed state on
that branch. Neither completion decreases unanimous success.
The finite-field variant in Section~\ref{sec:open} gives both bounds
with \(7m+8\lambda+16\) key bits. Its Clifford diagonal has size
\(O(n^2)\) and its classical field preparation takes polynomial time.

\subsection{Counting the guessing probability once}

Both games hide a label \(J\). It names the message in one game and
selects a member of a pair in the other. Suppose that for every key
the acceptance effect at each site, averaged over \(J\), is at most
\(aI\). A measurement that guesses one of \(D\) equiprobable labels
satisfies this condition with \(a=1/D\). With \(s=n-m\) private bits,
we bound the probability of joint acceptance by
\[
                     a+4\sqrt{a\,2^{-s}} .
\]
The factor \(\sqrt a\) in the error matters for large alphabets.
For \(a=2^{-m}\) the relative error is at most
\(4\cdot 2^{(m-s)/2}\). Separate bounds for the \(m\) bits would not give a
product bound, since the receivers' answers can be correlated.

Estimating the two marginals separately risks counting the same
successful guess twice. Even controlling their centered product
leaves this possibility open, as a two-dimensional example in
Section~\ref{sec:joint} shows. We keep both tests on a common reference
and split a vector there by a variational argument. The overlap of the
pieces determines how much of the guessing probability belongs to the
joint term. Two sums over directed triangles control the error without
a trace on the receiver algebras.

\subsection{The cost of distinguishing}

How much of the key can we save if the receivers need only distinguish
two messages? Let \(\eps=\pind-1/2\). Perfect decryption forces
\(\eps\ge (\sqrt 2/12)2^{-s/2}\). For its choice of \(s\),
Theorem~\ref{thm:joint} achieves the same order with
\(\eps\le 2\sqrt2\,2^{-s/2}\). This order requires at least \(n-O(1)\)
key bits as \(s\to\infty\), and successive Pauli measurements attain
the leading coefficient one when \(s=o(n)\). If we allow any positive
exponent at a fixed message rate \(\alpha\), the infimum key rate
drops to \(\alpha\). Section~\ref{sec:rates} gives the tradeoffs.

\subsection{Relation to earlier work}

\begin{table}[tbp]
\centering
\small
\textbf{Security and key length for one ciphertext}\par\smallskip
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.21\linewidth}@{\hspace{.02\linewidth}}p{.33\linewidth}@{\hspace{.02\linewidth}}p{.42\linewidth}@{}}
\hline
\textbf{Result} & \textbf{Construction and model} & \textbf{Guarantee} \\
\hline
BL20~\cite{BL}\newline AK21~\cite{AK}\newline AKLLZ22~\cite{AKLLZ}
 & \raggedright Quantum oracle (two receivers)\newline Computational reductions\newline QROM (efficient adversaries)
 & \raggedright Per-adversary recovery and zero-vs.-message bounds~\cite{BL}\newline
   Private- and public-key one-time unclonability~\cite{AK}\newline
   One-time UE-IND with negligible advantage~\cite{AKLLZ}\tabularnewline[3pt]
BBC26~\cite{BBC26}\newline \(\Theta(n^2)\)-bit key label
 & \raggedright Full uniform Clifford\newline
   Two spatially separated receivers
 & \raggedright \(\pstr\le 2\cdot 2^{-m}+2^{-(s+1)/2}\) for \(m\ge2\)\newline
   \(\eps\le 2^{-(s+1)/2}/2\)\tabularnewline[3pt]
Botteron~\cite{Botteron}\newline Ragavan~\cite{Ragavan}
 & \raggedright One-bit Pauli families\newline Finite-dimensional adversaries
 & \raggedright Botteron applies Ragavan's sign-matrix
   criterion to three families.\tabularnewline[3pt]
Earlier binary results\newline Theorems~\ref{thm:successive}--\ref{thm:lower}
 & \raggedright Successive measurements in \(\qc\)\newline
   \(s=o(n)\), \(s\to\infty\)
 & \raggedright \(\eps=\Theta(2^{-s/2})\) with \(\ell=(1+o(1))n\).\newline
   This order requires \(\ell\ge n-O(1)\) under perfect decryption.\tabularnewline[2pt]
\hline
\textbf{This work}\newline Theorem~\ref{thm:joint}\newline Binary polynomials
 & \raggedright \(\ell=16m+14\lambda+22\)\newline
   Uniform \(O(n^2)\) Boolean operations and Clifford gates
 & \raggedright \(n=2m+2\lambda+4\) qubits\newline
   \(\pstr\le 2^{-m}(1+2^{-\lambda})\)\newline
   \(\pind\le 1/2+2^{-\lambda-(m+1)/2}\)\tabularnewline[3pt]
\textbf{This work}\newline Section~\ref{sec:open}\newline Finite fields
 & \raggedright \(\ell=7m+8\lambda+16\)\newline
   \(O(n^2)\) Clifford diagonal
 & \raggedright Same ciphertext length and both bounds
   of Theorem~\ref{thm:joint}, with polynomial-time
   classical field preparation.\tabularnewline[2pt]
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{\linewidth}
\footnotesize
Here \(s=n-m\) and \(\eps=\pind-1/2\). The first three rows concern
two spatial or finite-dimensional receivers, with per-adversary query
bounds in the first row. The last three count the mask in \(\ell\)
and hold for every finite \(t\ge2\) in \(\qc\), including type~III.
\end{minipage}
\end{table}

Broadbent and Lord~\cite{BL} distinguish recovery from telling a
prepared message from zero. Here any distinct pair is allowed.
For computational and quantum random oracle constructions see
\cite{AK,AKLLZ}. Majenz, Schaffner and Tahmasbi~\cite{MST21} study
optimal recovery in the spatial model. For distinguishing, see the
one-bit constructions of Bhattacharyya and Culf~\cite{BC25} and
Bhattacharyya, Broadbent and Culf~\cite{BC26}.

For arbitrary messages the full Clifford scheme of
Bhattacharyya, Broadbent and Culf~\cite{BBC26} uses a maximally mixed
suffix. Right invariance under embedded Cliffords reduces a pair to
one bit. Their recovery bound in the table retains two copies of
\(2^{-m}\) as \(s\) grows, whereas~\eqref{eq:jointbound} gives
\(2^{-m}+4\cdot2^{-(m+s)/2}\). The full ensemble has the smaller
distinguishing constant. These upper bounds do not separate game values.

A projective Clifford label takes \(\Theta(n^2)\) bits. Subsets of
the controlled signs give \(2^{\binom n2}\) elements, and the signed
images of \(2n\) Pauli generators specify a label. A single-qubit axis
cycle has order three, so no fixed number of fair bits samples the
uniform law exactly. Neither observation constrains the key length
of a smaller ensemble.

\begin{figure}[tbp]
\centering
\setlength{\fboxsep}{6pt}
\fbox{\begin{minipage}{0.96\linewidth}
\small
\textbf{The polynomial Clifford scheme}\hfill
\emph{one fresh key, one ciphertext}\par\smallskip
The five strings in \(k=(w,r,d,b,c)\) are independent and uniform.
Here \(w\) masks the message, \(r,d\) give the hash \(L\)
in~\eqref{eq:jointhash}, and \(b,c\) give the phases \(\theta_y\)
in~\eqref{eq:jointphase}.
\par\smallskip
\(\mathsf{Enc}_k(z)\) samples a uniform private suffix \(v\in\F_2^s\)
and prepares \(\diag(\theta_y)H^{\otimes n}\ket{z+w+L^\tp v,\,v}\).
The sender averages the density matrix over \(v\) before the split
and releases neither the coins nor a purification.
\par\smallskip
\(\mathsf{Dec}_k\) inverts the diagonal and the Hadamards, measures
the prefix and suffix, and adds \(w+L^\tp v\) to the prefix using the
measured suffix \(v\).
\par\smallskip
\(\mathsf{Exp}_{\mathrm{UE\text{-}STR}}\) encrypts a uniform
\(z\in\F_2^m\). The receivers win if every output equals \(z\).
\par\smallskip
\(\mathsf{Exp}_{\mathrm{UE\text{-}IND}}\) starts with distinct
\(z(0),z(1)\) fixed before key generation. It encrypts \(z(J)\)
for an independent fair bit \(J\). The receivers win if every output equals \(J\).
\par\smallskip
In both games the splitter first distributes the ciphertext.
Only then do the \(t\) receivers learn the full key \(k=(w,r,d,b,c)\)
and perform local POVMs without communicating. Effects at different
sites commute across all outcomes and keys. Effects at one site need
not commute.
\end{minipage}}
\end{figure}

Our \href{https://doi.org/10.5281/zenodo.25855504}{preceding manuscript}
established the binary results in Theorems~\ref{thm:successive}--\ref{thm:packed}.
The aligned rows over mutual commutants, the estimate on the opposite
input and the two ordered triangle sums all appear there.
In its finite-field construction each triangle lies in one parity
class, giving the weighted third-moment coefficient
\(\beta u+\beta^2(4u^2+u)\) in~\eqref{eq:third}.
Theorem~\ref{thm:joint} treats an arbitrary hidden label with local
mean bound \(aI\). The polynomial encoder retains the entire block
of each message, allowing triangles to cross parity classes. A
variational split and the three squares in~\eqref{eq:jointsquares}
leave a single leading term \(a\). For \(a=2^{-m}\) the excess
\(4\sqrt{a\,2^{-s}}\) gives the multiplicative guarantee.

For Pauli encryption, see~\cite{BotEt,ARS26,Ragavan,Botteron,BDF26}
and the BB84 construction in~\cite{CLX26}. Related approaches use
two-piece decompositions~\cite{BC26} and conditional overlaps~\cite{ARS26,BBC26}.
We derive the operator estimates used here in full. The successive
measurements draw on randomness extraction with side information~\cite{BFW}.
The secret key is classical throughout. For persistent quantum memory
in signing tokens see~\cite{HSVZ26}.

A smaller ensemble need not have the symmetry that reduces a pair to
one bit. For distinguishing we follow the \(m-1\) shared parity checks
along two decoding paths or retain their common support projection.
For recovery we treat all the labels at once.

\emph{Part I} (Section~\ref{sec:joint}) proves
Theorem~\ref{thm:joint} from first principles.
\emph{Part II} (Sections~\ref{sec:rates}--\ref{sec:open} and
Appendices~\ref{sec:positive}--\ref{sec:application}) develops
the key-length tradeoffs for binary distinguishing, constructs
explicit Clifford frames and proves the unconditional converses.
Both parts use the row pairing~\eqref{eq:jointarray}, the covariance
estimate~\eqref{eq:adj} and the row adjustments~\eqref{eq:jointinput}
and~\eqref{eq:oppositetool}. The binary proofs also share the disagreement
estimate~\eqref{eq:residual}. Table~\ref{tab:budget} records the error costs and release order.

\section{A multiplicative bound for joint recovery}\label{sec:joint}

Theorem~\ref{thm:joint} varies the label distribution while keeping the encoder fixed.
For now the suffix length \(s\ge1\) is arbitrary. We write \(n=m+s\),
\(N=2^n\) and \(\beta=2^{-s}\). The fresh key is independent of the
challenge. The sender samples the suffix privately and gives the
splitter the resulting mixed state, with no register purifying the
private coins.

\subsection{Tests of a hidden label}

A uniform message and a fair bit have different guessing
probabilities. In both cases the relevant quantity is the mean of
the effect corresponding to the correct answer, with the key held
fixed. Bounding this mean also lets us treat nonuniform priors.

Let \(J\) have any law on a finite set, independently of the key,
and let \(z(J)\in\F_2^m\) be the message to encrypt. The map \(z\) may
have repetitions. At two sites let \(B_{k,j},C_{k,j}\) be the effects
of accepting label \(j\) after release of key \(k\). An effect is a
positive contraction. The index \(j\) tells us which outcome counts as
a success and remains hidden from the receivers. The two families act
on one Hilbert space \(\HH\). Every effect at one site commutes with
every effect at the other, across all keys and labels. We require no
commutation within a site.

In the Heisenberg picture, a splitter pulls each joint test back to
the ciphertext space. More precisely, if \(\mathcal A\) is the unital
\(C^*\)-algebra generated by the effects, the splitter is a unital
completely positive map \(\Phi:\mathcal A\to M_N(\CC)\). Thus every
matrix amplification of \(\Phi\) is positive. The map is fixed
independently of the key and label and may incorporate ancillary
systems independent of the fresh input.

\begin{labelbound}
For the encoder below, suppose that for each \(k\) and a common
\(a\in[0,1]\),
\begin{equation}\label{eq:jointmean}
       \E_J B_{k,J}\preceq aI,\qquad \E_J C_{k,J}\preceq aI .
\end{equation}
Then every splitter satisfies
\begin{equation}\label{eq:jointbound}
 p_{\rm joint}:=\E_{k,J}\Tr\big(\rho_{k,z(J)}
                 \Phi(B_{k,J}C_{k,J})\big)
       \le \min\{1,\ a+4\sqrt{a\beta}\}.
\end{equation}
Here \(\rho_{k,z}\) is the ciphertext averaged over the private suffix.
\end{labelbound}

For a measurement whose outcomes are the labels, the effects sum
to the identity at each key. We can therefore take
\(a=\max_j\Pr[J=j]\), in particular \(1/D\) for \(D\) equiprobable
labels. This is precisely the best success probability of a guess
based on the prior alone. More generally, the separate mean constraints
in~\eqref{eq:jointmean} suffice even if the effects do not form one
measurement. A randomized prior choice of the list, with retained
side information, is covered by conditioning on that choice before
sampling the fresh label and key.

\paragraph{What the marginals lose.}
Suppose we replace the joint test by the inequalities
\(0\preceq W_0\preceq A_1,A_2\) relating a joint operator to its
marginals, together with a bound on \((A_1-aI)(A_2-aI)\).
For \(0<a<1/2\) consider
\[
 A_1=\diag(1-a,a),\quad A_2=\diag(a,1-a),\quad
 W_0=a(1-a)\begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
Here the centered product vanishes. Both \(A_i-W_0\) have
nonnegative diagonals and determinant zero, yet
\(\norm{W_0}=2a(1-a)\). For small \(a\) this is almost twice the
desired leading term. This example concerns only the relaxed
inequalities. To retain the coefficient one in~\eqref{eq:jointbound},
we keep the two effects together on a common reference.

\subsection{A Clifford encoder over binary polynomials}\label{sec:polyencoder}

Averaging the private suffix leaves a linear constraint on each
ciphertext entry. Polynomial multiplication lets us count two at once.

We identify \(y=(y_0,\ldots,y_{d-1})\) with
\(Y=\sum_{j=0}^{d-1}y_jt^j\) in \(\F_2[t]\). Here \(t\) is an
indeterminate and products are never reduced modulo another polynomial.
For a string \(b\), we denote by \(b(P)\) its binary dot product with
the zero-padded coefficient vector of \(P\). The key consists of five
independent uniform strings.
\[
\begin{array}{ccl}
\text{String}&\text{Length}&\text{Role}\\ \hline
 w&m&\text{message mask}\\
 r&s+m-1&\text{linear term of the hash}\\
 d&s+2m-2&\text{Frobenius term of the hash}\\
 b&2n-1&\text{fourth-root phase}\\
 c&3n-2&\text{sign}
\end{array}
\]
Together these strings use \(9m+7s-6\) fair bits. For \(u\in\F_2^m\)
with polynomial \(U\), the hash \(L:\F_2^m\to\F_2^s\) is given by
\begin{equation}\label{eq:jointhash}
 (Lu)_i=r(t^iU)+d(t^iU^2)
       =\sum_{j=0}^{m-1}(r_{i+j}+d_{i+2j})u_j
                    \qquad(0\le i<s).
\end{equation}
Squaring doubles the exponents in characteristic two, so \(L\) is
binary linear. For \(y\in\F_2^n\) we lift the bits to integers in the
quadratic form defining the phase,
\begin{equation}\label{eq:jointphase}
 D_{ij}=b_{i+j},\qquad Q_b(y)=\sum_{i,j=0}^{n-1}y_iD_{ij}y_j\bmod 4,
 \qquad \theta_y=\ii^{Q_b(y)}(-1)^{c(Y^3)} .
\end{equation}
To encrypt \(z\), the sender samples a uniform private \(v\in\F_2^s\) and prepares
\begin{equation}\label{eq:jointenc}
         \diag(\theta_y)\,H^{\otimes n}
                 \ket{z+w+L^\tp v,\,v},
\end{equation}
where \(H\) is the normalized Hadamard gate. The splitter receives
the density matrix averaged over \(v\). Only after the split does
each receiver learn the full key \(k=(w,r,d,b,c)\). Neither the
suffix coins nor a purification are released.

The honest decoder inverts the diagonal and the Hadamards and measures
in the computational basis. The measured suffix determines the
correction \(w+L^\tp v\), which the decoder adds to the measured
prefix to recover \(z\) exactly. At a fixed key, varying \((z,v)\)
permutes the basis inputs, so \(\rho_{k,z}\) is a rank-\(2^s\)
projection divided by \(2^s\). Averaging over \(w\) makes the input
uniform even conditional on \(r,d,b,c\). This proves
\(\E_k\rho_{k,z}=I/N\) for every \(z\).

Each diagonal term of \(Q_b\) gives a phase gate, and each symmetric
pair of off-diagonal terms gives a controlled sign. The cubic power
in the other phase will help distinguish triples of indices. Its
contribution to the circuit is still quadratic in the bits, since
\[
               Y^3=Y\,Y^2,\qquad
               c(Y^3)=\sum_{i,j=0}^{n-1}c_{i+2j}y_i y_j\pmod 2 .
\]
Terms with \(i=j\) give single-qubit signs and the others give
controlled signs. Nested loops over the coordinates generate all
gate indices and the hash coefficients in~\eqref{eq:jointhash}.
This gives the uniform \(O(n^2)\) counts for both gates and Boolean
operations in either direction.

\subsection{Exact moments of the ciphertext}\label{sec:jointmoments}

Secrecy determines the first moment of each message block. For
security after the split we will need a covariance estimate and a
third moment in which the same ciphertext supplies the weight.
The fourth roots and the signs in~\eqref{eq:jointphase} let us
determine exactly which pairs and triples survive the key average.

In the computational basis, split each index as \(i=(i_1,i_2)\in\{0,1\}^m\times\{0,1\}^s\) (and similarly \(j=(j_1,j_2)\)), and set \(R=N\rho_{k,z}^{\tp}\), \(\Fm=R-I\).
For any binary linear \(L\), mask \(w\) and unit phases in~\eqref{eq:jointenc},
averaging the private suffix in entry \(i,j\) gives the character sum
\(2^{-s}\sum_v(-1)^{v\cdot(L(i_1+j_1)+i_2+j_2)}\).
It is one at zero frequency and vanishes otherwise. Thus
\begin{equation}\label{eq:jointedge}
 R_{ij}=\overline{\theta_i}\theta_j
     (-1)^{(i_1+j_1)\cdot(z+w)}
     \one{L(i_1+j_1)=i_2+j_2}.
\end{equation}
In particular \(R\succeq0\), \(\E_kR=I\), \(\Fm_{ii}=0\), and every
nonzero entry of \(\Fm\) joins distinct prefixes.

The indicator in~\eqref{eq:jointedge} prescribes one hash output.
The triangle calculation below will require two at once. For
distinct nonzero \(u,u'\), a binary relation on the \(2s\)
output coordinates of \((Lu,Lu')\) is specified by coefficient
polynomials \(P,P'\) of degree below \(s\). Equating the coefficients
of \(r\) and \(d\) in~\eqref{eq:jointhash} gives
\[
              PU+P'U'=0,\qquad PU^2+P'(U')^2=0.
\]
The determinant \(UU'(U+U')\) is nonzero. Since \(\F_2[t]\) has no
zero divisors, multiplication by the adjugate gives \(P=P'=0\).
For one nonzero input the equation \(PU=0\) already suffices.
The maps thus have full output rank. Each fiber is a coset of the
kernel, of size \(2^{|r|+|d|-s}\) for one input and
\(2^{|r|+|d|-2s}\) for two. It follows that the probabilities of
prescribed values are exactly \(\beta\) and \(\beta^2\), respectively.

We now consider a product of at most three entries of \(\Fm\) at
the same key and message. Each entry is a directed edge from its
row to its column. Conditional on \(L\) and assuming the indicators hold,
averaging over \(w\) forces the source prefixes and target prefixes
to have the same sum. The signs involving \(z\) then cancel.
By linearity of \(L\) the suffix sums agree as well. Hence the lists
of source and target polynomials have the same sum.

To pass from equality of sums to equality of multisets, we use the
polarization identity for the symmetric integer lift,
\[
 Q_b(y+y')=Q_b(y)+Q_b(y')+2b(YY')\pmod4.
\]
Indeed, the lift of a binary sum differs from the integer sum by
twice a vector. Symmetry makes the resulting cross terms multiples
of four, while the cross term between the two original strings is
twice their Hankel pairing. After padding both lists to length three
with zeros, we denote the elementary symmetric polynomials of either
triple by \(\sigma_1,\sigma_2,\sigma_3\) and its sum of cubes by
\(p_3\). Iteration gives the first identity below. The second is
Newton's identity in characteristic two and follows by expansion.
\[
 \sum_{h=1}^3Q_b(y_h)=Q_b(\sigma_1)-2b(\sigma_2)\pmod4,
 \qquad p_3=\sigma_1^3+\sigma_1\sigma_2+\sigma_3 .
\]
Since \(\sigma_1\) agrees on the two sides, averaging over \(b\)
forces equality of \(\sigma_2\), and averaging over \(c\) forces
equality of \(p_3\). Their degrees are at most \(2n-2\) and \(3n-3\),
so the two strings test every coefficient. The second identity now
gives equality of \(\sigma_3\) as well. Thus the two products
\(\prod_h(T+Y_h)\) coincide in \(\F_2[t][T]\). Substituting a root
on one side identifies a matching factor on the other because the
coefficient ring is a domain. Repeated cancellation proves equality
of the multisets, including multiplicities. Conversely, matching
multisets give phase product one.

In terms of edges, every vertex must have equal incoming and outgoing
degrees. Two edges without loops must therefore be opposite.
Conjugation reverses an edge, so the one-output calculation gives
\[
 \E_k \Fm_{ij}\overline{\Fm_{uv}}
       =\beta\,\one{(i,j)=(u,v),\,i_1\ne j_1}.
\]
Three edges without loops must form a directed triangle, since a
two-cycle would leave a loop. Its three prefixes are pairwise
distinct. Two consecutive prefix differences are therefore distinct
and nonzero, and adding their hash equations gives the third.
The two-output calculation shows that a product of three entries
without conjugation has expectation \(\beta^2\) precisely on these
triangles and zero otherwise. For \(m=1\) there are only two prefixes,
so both triangle sums vanish.

We will use the covariance on a fixed array \(d_{ij}\) of vectors
in a Hilbert space. Expanding the square gives
\begin{equation}\label{eq:jointcov}
     \E\left\|\sum_{ij}\Fm_{ij}d_{ij}\right\|^2
            \le\beta\sum_{ij}\norm{d_{ij}}^2 .
\end{equation}
\begin{transfer}
Let a finite key law give mixed ciphertexts with \(R=N\rho_{k,z}^{\tp}\succeq0\)
and \(\E_k R=I\) for each fixed \(z\). Suppose \(R-I\) has the entry
covariance and directed third moments just computed, including their
zeros. Then~\eqref{eq:jointbound} holds under the same independent
label law, per-key constraints~\eqref{eq:jointmean} and cross-site
commutation as above. For \(s\ge6\) one also has
\(p_{\rm joint}-a\le2\sqrt2\sqrt{a\beta}\).
The moment conditions on \(R-I\) may be replaced by~\eqref{eq:jointcov} and the weighted
bound~\eqref{eq:jointthird} for every fixed admissible row at each message.
\end{transfer}

We prove both assertions together. From now on \(\E\) includes the
independent label \(J\), with \(z=z(J)\). We use the moments only on
fixed inputs. Equality of these moments need not identify the scores
of tests chosen after release of the key.

\subsection{A common reference and a variational decomposition}\label{sec:jointrows}

The common reference keeps the joint test intact. The splitter
will enter only through the state evaluating it.

Our inner products are linear in the second argument. The vector
\(\Omega=N^{-1/2}\sum_i\ket{i,i}\) defines a state on \(M_N(\mathcal A)\)
by \(\omega(T)=\ip{\Omega}{(\id\otimes\Phi)(T)\Omega}\). Complete
positivity gives positivity and unitality gives mass one. Expanding
in matrix units yields \(\omega(Y\otimes A)=N^{-1}\Tr(Y^\tp\Phi(A))\).
This transpose explains the convention in~\eqref{eq:jointedge}.
Suppressing the indices of \(B=B_{k,J}\) and \(C=C_{k,J}\), we obtain
\begin{equation}\label{eq:jointstate}
     p_{\rm joint}=\omega(\mathcal W),\qquad
     \mathcal W=\E[R\otimes BC].
\end{equation}
Both tests now see the same \(R\). It suffices to bound
\(\ip v{\mathcal Wv}\) for every unit vector \(v\in\HH^N\).
Here \(v\) denotes a test vector. The private suffix in~\eqref{eq:jointenc}
has already been averaged out. The resulting order inequality passes
to \(\omega\), even for a singular state, because the positive square
root of the difference lies in the same concrete matrix algebra.

For completeness we justify this fact and the order properties used
below by norm-convergent series. For \(0\preceq A\preceq cI\),
\(c>0\), we substitute \(I-A/c\) into the binomial series
\(\sqrt{1-x}=1-\sum_{j\ge1}b_j x^j\) and multiply by \(\sqrt c\).
The coefficients \(b_j\) are positive and sum to one, as we see by
letting \(x\uparrow1\). Thus the series converges in norm with positive
partial sums after subtraction, and squaring the limit gives \(A\).
The root belongs to the same unital norm-closed algebra and commutes
with everything commuting with \(A\). In particular, a product of
commuting positive operators is positive, as we see by moving a
square root to either side. A strictly positive scalar lower bound
gives an inverse by a scaled geometric series.

For self-adjoint \(D\) let \(|D|=(D^2)^{1/2}\). Squaring shows that
\(D(|D|+\eta I)^{-1}\) is a self-adjoint contraction for every \(\eta>0\).
Multiplying the two order bounds by \(|D|+\eta I\) and letting
\(\eta\downarrow0\) yields \(|D|\pm D\succeq0\).
Consequently \(D_+=(|D|+D)/2\succeq D,0\) and
\(D_+^2\preceq D^2\), since \(D_+(-D)_+=0\).

\paragraph{A split that preserves the overlap.}
To count the guessing probability once we must represent the overlap
of two pieces at either site, with exactly the same normalization.

For a fixed unit vector \(v\), the closed span of words in the effects
applied to its components, including the empty word, is separable
and reducing since the family is finite and self-adjoint. We may
restrict to this span for the vector inequality. Let \(\B\) be the
commutant of all second-site effects there and \(\C=\B'\). These
weak-operator closed unital star algebras contain the first and second
families, respectively. We write \(\Delta(T)\) for the componentwise
action of \(T\) on a column and suppress it when clear. Scalar matrices
such as \(\Fm\) act on the coordinate index.

More precisely, we seek columns \(p,q,\xi,\zeta\in\HH^N\) and rows
\(X_i=(X_{ij})_j\) over \(\B\), \(Y_i=(Y_{il})_l\) over \(\C\),
all fixed before the key and label, such that
\begin{equation}\label{eq:jointsplit}
 \begin{gathered}
 v=p+q,\quad p_i=X_i\xi,\quad q_i=Y_i\zeta,\quad
 \sum_i X_iX_i^*\preceq I,\quad \sum_iY_iY_i^*\preceq I,\\
 \norm{\xi}^2=\norm{\zeta}^2=\ip q p=h^2,\qquad
 P^2+Q^2+2h^2=1,\quad P=\norm p,\quad Q=\norm q .
 \end{gathered}
\end{equation}
The horizontal concatenation \((u_i)_i\mapsto\sum_i X_i u_i\)
is contractive. We need both input costs to equal the overlap.

We obtain the first row by minimizing \(\ip v{(I+A)^{-1}v}\) over
\[
       A\in M_N(\B),\qquad A\succeq0,\qquad
                         \sum_i A_{ii}\preceq I .
\]
To see that a minimum exists, first note that every feasible \(A\)
has norm at most \(N\). Indeed, positivity bounds each block form by
the geometric mean of its diagonal forms, and
\((\sum_i\norm{u_i})^2\le N\norm u^2\). Diagonal extraction on pairs
from a countable dense set gives a weak-operator convergent subsequence
of a minimizing sequence. The uniform bound extends the limits to a
bounded sesquilinear form, hence a bounded operator by Hilbert space
duality. The constraints pass to the limit. For the objective,
completing the square at \(w=(I+A)^{-1}v\) gives the representation
\[
 \sup_w\big\{2\re\ip v w-\norm w^2-\ip w{Aw}\big\}.
\]
As a supremum of weak-operator continuous functions, the objective
is lower semicontinuous in that topology. The limit therefore attains
the minimum.

At a minimizer let \(q=(I+A)^{-1}v\), \(p=Aq\), \(X=A^{1/2}\)
and \(\xi=Xq\). This gives \(p_i=X_i\xi\),
\(\sum_iX_iX_i^*=\sum_iA_{ii}\) and \(\ip q p=\norm\xi^2=:h^2\).
\paragraph{A homogeneous variation.}
The following implication also works for arbitrary column length
and mutual commutants, without normalization or separability.
Given feasible \(A\), any \(q\), \(p=Aq\) and \(v=p+q\), suppose
\(\ip q{A'_0 q}\le0\) along each of the feasible curves below.
For \(T\in M_N(\B)_+\) and \(D=\sum_iT_{ii}\) take
\[
       A_\tau=\Delta((I+\tau D)^{-1/2})(A+\tau T)
                           \Delta((I+\tau D)^{-1/2}),\qquad \tau\ge0 .
\]
Conjugation reduces the diagonal sum from at most \(I+\tau D\)
to at most \(I\). At our minimizer the hypothesis follows because
the right derivative of the objective is \(-\ip q{A'_0q}\ge0\).
Expanding the inverse square root in norm gives
\(A'_0=T-(\Delta(D)A+A\Delta(D))/2\), so
\begin{equation}\label{eq:jointvariation}
 \ip q{Tq}\le \re\ip q{\Delta(D)p}
  =\tfrac14\big(\ip v{\Delta(D)v}
              -\ip{p-q}{\Delta(D)(p-q)}\big).
\end{equation}

We first use diagonal perturbations to find the second input column.
When \(T\) is supported on a single diagonal entry \(b^*b\),
\(b\in\B\), inequality~\eqref{eq:jointvariation} makes the map
\(\Delta(b)v\mapsto\Delta(b)(p-q)\) well defined and contractive.
Extending it by continuity to the domain closure and by zero on
the orthogonal complement gives a contraction \(U\).
The domain closure reduces \(\Delta(\B)\) by star closure, and
multiplication on the dense domain shows that \(U\) commutes with
\(\Delta(\B)\). The defect of this contraction gives the column
\(\zeta=\tfrac12(I-U^*U)^{1/2}v\), for which
\[
 \norm{\Delta(b)\zeta}^2
 =\tfrac14\big(\norm{\Delta(b)v}^2-\norm{\Delta(b)(p-q)}^2\big),
 \qquad \norm\zeta^2=h^2 .
\]
General perturbations now supply the row. In fact, applying
\eqref{eq:jointvariation} to the Gram matrix \(T_{ij}=b_i^*b_j\) gives
\[
            \left\|\sum_i b_i q_i\right\|^2
                       \le\sum_i\norm{\Delta(b_i)\zeta}^2 .
\]
Thus the maps \(Y_i:\Delta(b)\zeta\mapsto bq_i\), extended as
above, form a contractive horizontal row. Each intertwines
\(\Delta(b)\) with \(b\), so all its entries belong to \(\C\).
Taking \(b=I\) gives \(q_i=Y_i\zeta\). This proves the implication,
with \(\|\zeta\|^2=\ip q p\) even for unnormalized \(v\).
For our minimizer, expanding \(\norm{p+q}^2\) completes~\eqref{eq:jointsplit}.
Here \(h=0\) would force both inputs and hence \(v\) to vanish.

Cross-commutation lets us exchange the two input columns inside
a pairing. For any rows over the two algebras and any input columns,
even of different finite widths, we have
\begin{equation}\label{eq:jointarray}
      \sum_i\ip{Y_i\zeta}{X_i\xi}
         =\sum_{i,j,l}\ip{X_{ij}^*\zeta_l}{Y_{il}^*\xi_j}.
\end{equation}
For contractive horizontal concatenations the arrays on the right
have norms at most \(\norm\zeta,\norm\xi\). Our split makes their
inner product \(h^2\), attaining equality in Cauchy--Schwarz and
in both norm bounds. The arrays therefore agree entry by entry.
The positive deficits in the row bounds have zero total quadratic
form, so
\begin{equation}\label{eq:jointalign}
 X_{ij}^*\zeta_l=Y_{il}^*\xi_j,\qquad
 \Big(\sum_iX_iX_i^*\Big)\zeta_l=\zeta_l,\qquad
 \Big(\sum_iY_iY_i^*\Big)\xi_j=\xi_j .
\end{equation}
In particular, if we replace \(X_i\) by \(TX_i\) in~\eqref{eq:jointarray}
for \(T\in\B\), then~\eqref{eq:jointalign} turns the pairing into
\[
 \sum_l\ip{T^*\zeta_l}{(\sum_iX_iX_i^*)\zeta_l}
       =\sum_l\ip{\zeta_l}{T\zeta_l}.
\]
Together with the same calculation at the other site, this proves
\begin{equation}\label{eq:jointpairing}
 \ip q{Tp}=\sum_l\ip{\zeta_l}{T\zeta_l}\quad(T\in\B),\qquad
 \ip p{Tq}=\sum_j\ip{\xi_j}{T\xi_j}\quad(T\in\C).
\end{equation}
Thus each mixed functional is positive. Its input belongs to the
opposite row.

\subsection{Local tests and two ordered triangle sums}\label{sec:jointweight}

If \(a=0\), positivity forces both effects to vanish on the support
of \(J\), proving the bound. Otherwise we work at the scales
\begin{equation}\label{eq:jointscale}
 \delta=\sqrt{a\beta},\qquad u=\sqrt{a/\beta},\qquad
                     a/u=\beta u=\delta .
\end{equation}
The equality on the right balances the cost of enlarging the fixed
input column against the fluctuation of the row square.

\paragraph{Covariance and the order of the test.}
Let a random Hermitian matrix \(G\) satisfy~\eqref{eq:jointcov} in place of \(\Fm\)
with constant \(\gamma\) in place of \(\beta\). A scalar bound suffices,
by expanding the entries in a basis of their finite span. For any
bounded random operator \(D\), put \(S=\E[G\otimes D]\). Then
\begin{equation}\tag{Cov}\label{eq:adj}
 \sum_{ij}S_{ij}S_{ij}^*\preceq\gamma\,\E DD^*,\qquad
 \sum_{ij}S_{ij}^*S_{ij}\preceq\gamma\,\E D^*D .
\end{equation}
Indeed the coefficient map \(d\mapsto\sum G_{ij}d_{ij}\) into weighted
\(L_2\) has norm at most \(\sqrt\gamma\). Its adjoint sends \(D^*\psi\)
to \((S_{ij}^*\psi)_{ij}\). Apply the first bound to \(S^*\) for the second.
For \(D\in\B\), the array pairing~\eqref{eq:jointarray} with
\(y_i=Y_i\zeta\) over \(\C\) of row square at most \(I\) gives
\[
 |\ip y{Sw'}|\le\sqrt\gamma\,\norm{\E DD^*}^{1/2}\norm\zeta\,\norm{w'} .
\]
The same bound holds with the algebras exchanged. Multiplying \(D\)
by a scalar of modulus one at each outcome can make its scalar pairing
nonnegative without changing \(DD^*\). Thus for fixed vectors the
estimate also bounds the mean absolute pairing.
With \(G=\Fm\), \(\E DD^*\preceq aI\) and \(y=q\) we have
\begin{equation}\label{eq:jointlocal}
 \left|\E\ip q{\Fm D w'}\right|\le\delta h\norm{w'}
                \qquad(w'\in\HH^N\text{ fixed}).
\end{equation}
For \(D\in\C\) use \(p\) in place of \(q\). The test can depend on both
key and label.

\paragraph{Fluctuation of a row square.}
For fixed rows \(A_i\) of common width write \(L_0=\sum_i A_iA_i^*\),
\(V=\sum_i A_i^* A_i\). For any rectangular scalar \(W\) set \(G=W^*W-I\).
Then
\begin{equation}\label{eq:jointgram}
 Z_l=\sum_i W_{li}A_i,\qquad
 D_A=\sum_l Z_lZ_l^*-L_0=\sum_{ij}G_{ji}A_iA_j^* .
\end{equation}
The reversed indices follow from \(\sum_l W_{li}\overline{W_{lj}}=(W^*W)_{ji}\).
Covariance with constant \(\gamma\) on the array \(A_iA_j^*\psi\) gives
\begin{equation}\label{eq:jointsecond}
 \E D_A^2\preceq\gamma\sum_j A_j V A_j^*\preceq\gamma\norm V L_0 .
\end{equation}
Now let \(W=R^{1/2}\), \(L_0\preceq I,\ V\preceq uI\). Here \(G=\Fm\)
and \(\gamma=\beta\). The input itself carries \(W\), so we need
\begin{equation}\label{eq:jointthird}
 \E\sum_l Z_l^*D_A^2 Z_l
        \preceq[\beta u+\beta^2(4u^2+u)]V .
\end{equation}
Expanding gives \(\sum_{ik}A_i^*\E[R_{ik}D_A^2]A_k\).
The identity part costs \(\beta u V\). In the centered part the coefficient
of \(A_i^*A_aA_b^*A_cA_e^*A_k\) is
\(\E\Fm_{ik}\Fm_{ba}\Fm_{ec}\), equal to \(\beta^2\) on the two
orders of closing the edge \(i\to k\) via a third vertex \(l\).

\paragraph{Two orders of a directed triangle.}
Allow a different inside row \(B_i\), with \(\sum B_iB_i^*\preceq I\),
\(V_B=\sum B_i^*B_i\preceq uI\), and real signs \(s_i\).
For triples with pairwise distinct prefixes the two sums satisfy
\begin{equation}\label{eq:jointorders}
 \begin{aligned}
 \sum_{i,k,l}^{\triangle}s_i s_k A_i^*B_i B_l^*B_l B_k^* A_k&\preceq4u^2 V,\\
 \sum_{i,k,l}^{\triangle}s_i s_k A_i^*B_l B_k^*B_i B_l^* A_k&\preceq u V .
 \end{aligned}
\end{equation}
Group by prefix \(a\), setting \(V_{B,a}=\sum_{l_1=a}B_l^*B_l\),
\(K_a=\sum_{i_1=a}s_i B_i^*A_i\) and \(K=\sum_a K_a\).
In the first sum allowing the outside prefixes to coincide adds
positive terms \(K_b^*V_{B,a}K_b\) for \(b\ne a\). This gives the bound
\[
 \sum_a(K-K_a)^*V_{B,a}(K-K_a)
 \preceq 2K^*V_B K+2\sum_a K_a^*V_{B,a}K_a\preceq4u^2 V .
\]
Indeed column factorization gives \(K^*K\preceq uV\) and
\(K_a^*K_a\preceq u\sum_{i_1=a}A_i^*A_i\).
In the second sum interchange \(i,k\) to pair \(U^*U'\) with its adjoint,
where \(U=s_i B_kB_l^*A_i,\ U'=s_k B_iB_l^*A_k\).
Their sum is at most \(U^*U+(U')^*U'\). Removing restrictions from
the resulting positive sum costs at most
\(\sum_{i,l} A_i^*B_l V_B B_l^*A_i\preceq uV\).
Taking \(B_i=A_i,\ s_i=1\) proves~\eqref{eq:jointthird}.

\subsection{Normalizing a row on two different inputs}

\paragraph{Row adjustment.}
For \(p_i=X_i\xi\), put \(V_X=\sum_i X_i^* X_i\), \(L=\sum_i X_iX_i^*\).
For any \(c>0\), set \(T_X=(I+c V_X)^{-1/2}\),
\(\widehat X_i=X_iT_X\), \(\xi_c=T_X^{-1}\xi\). Then \(p_i=\widehat X_i\xi_c\).
Writing hats for the new squares gives
\begin{equation}\label{eq:jointinput}
 \begin{aligned}
 \widehat V_X&=c^{-1}(I-T_X^2)\preceq c^{-1}I,&
 \widehat L+c\sum_i\widehat X_i V_X\widehat X_i^*&=L,\\
 \norm{\xi_c}^2&=\norm\xi^2+c\norm p^2,&
 \norm{\xi_c-\xi}^2&\le c\norm p^2 .
 \end{aligned}
\end{equation}
These follow from \(T_X(I+cV_X)T_X=I\), \(\ip\xi{V_X\xi}=\norm p^2\)
and \((\sqrt{1+t}-1)^2\le t\) for \(t\ge0\). In particular any
bound \(L\preceq\ell I\) persists, and \(\widehat V_X\preceq V_X\).

In~\eqref{eq:jointsplit} take \(c=1/u\), \(A_i=\widehat X_i\),
\(\xi_0=\xi_c\). Thus \(\|\xi_0\|^2=h^2+P^2/u\).
Write \(D_X\) for the fluctuation~\eqref{eq:jointgram} of these adjusted rows.
Only the positive part of the fluctuation can violate the horizontal
row bound. This suggests the following correction for each key and label,
\begin{equation}\label{eq:jointnormalize}
 H_X=I-(I+(D_X)_+)^{-1/2},\qquad
 x=Wp,\qquad e=H_Xx,\qquad g_X=x-e .
\end{equation}
For \(S=(I+(D_X)_+)^{1/2}\) we have
\(S-I=(D_X)_+(I+S)^{-1}\succeq0\). Thus
\(H_X=(D_X)_+S^{-1}(I+S)^{-1}\) is a positive contraction satisfying
\(H_X^2\preceq D_X^2/4\). The vector \(g_X\) is obtained by applying
the rows \((I-H_X)Z_i\) to the fixed column \(\xi_0\). Their horizontal
concatenation is contractive because conjugating
\(L_0+D_X\preceq I+(D_X)_+\) by \(S^{-1}\) bounds the new row
square by \(I\).

On the weighted input \(x_i=Z_i\xi_0\), the third moment
in~\eqref{eq:jointthird} now gives
\begin{equation}\label{eq:jointloss}
 \E\norm e^2\le
   \tfrac14[\beta u+\beta^2(4u^2+u)]P^2
      =\tfrac{\delta}{4}(1+4\delta+\beta)P^2 .
\end{equation}
\paragraph{The opposite input.}
Suppose more generally that the original contractive rows have array
distance \(d_{\rm arr}=(\sum_{ijl}\|X_{ij}^*\zeta_l-Y_{il}^*\xi_j\|^2)^{1/2}\).
For covariance constant \(\gamma\), \(c=1/u\) and any fixed column
\(\zeta'\) of the same width as \(\zeta\),
\begin{equation}\tag{Opp}\label{eq:oppositetool}
 (\E\norm{D_X\zeta'}^2)^{1/2}
 \le\sqrt\gamma\big(\norm p+\sqrt u\,d_{\rm arr}+\sqrt u\,\norm{\zeta'-\zeta}\big).
\end{equation}
Indeed on \(\zeta\) covariance bounds the square by
\(\gamma\sum_{i,j,l}\|X_iT_X^2 X_j^*\zeta_l\|^2\).
Replacing \(X_j^*\zeta_l\) by \((Y_{jl}^*\xi_b)_b\) changes the array
norm by at most \(\sqrt u\,d_{\rm arr}\), since \(T_X^2 V_X T_X^2\preceq uI\).
The new squared norm is
\(\sum_{i,j,l}\|Y_{jl}^* X_iT_X^2\xi\|^2\le\sum_i\|X_iT_X^2\xi\|^2
\le\norm p^2\) by commutation, the row bound on \(Y\) and
\(T_X^2 V_X T_X^2\preceq V_X\). Finally~\eqref{eq:jointsecond} gives
\(\E D_X^2\preceq\gamma uI\) on the change \(\zeta'-\zeta\).
Here~\eqref{eq:jointpairing} uses \(\zeta'=\zeta\) itself and \(d_{\rm arr}=0\).
Thus \(4H_X^2\preceq D_X^2\) gives
\begin{equation}\label{eq:jointopposite}
 \E\norm{H_X\zeta}^2\le\tfrac14\beta P^2 .
\end{equation}

Interchanging the sites gives \(\zeta_0,H_Y\), \(y=Wq\), \(f=H_Y y\)
and \(g_Y=y-f\), with contractive rows over \(\C\) on \(\zeta_0\).
Here \(H_Y\) acts on \(y\) in the squared error and on the original
column \(\xi\) in the estimate for the linear term. We obtain
\begin{equation}\label{eq:jointother}
 \norm{\zeta_0}^2=h^2+Q^2/u,\qquad
 \E\norm f^2\le\tfrac{\delta}{4}(1+4\delta+\beta)Q^2,\qquad
 \E\norm{H_Y\xi}^2\le\tfrac14\beta Q^2 .
\end{equation}

\subsection{Completing the squares in the joint score}\label{sec:jointsquares}

The estimates in~\eqref{eq:jointloss} and~\eqref{eq:jointother}
control squared errors. Applying Cauchy--Schwarz directly to terms
linear in \(e\) or \(f\) would therefore introduce a square root of
\(\delta\). To avoid this loss we pair the errors with the two
events in which just one test accepts. For each \(k,J\)
their effects are
\[
              D_p=(I-B)C,\qquad D_q=B(I-C).
\]
Cross-commutation makes both operators positive. For positive \(T\)
we write \([w]_T=\ip w{Tw}\). Completing three squares gives the
exact identity
\begin{equation}\label{eq:jointsquares}
 \begin{aligned}
 \lbrack x+y\rbrack_{BC}
   ={}&[x]_C+[y]_B
       +2\re\big(\ip{g_Y}{BCg_X}+\ip y{Be}+\ip f{Cx}\big)\\
      &+[e]_B+[f]_C
           -[x+f]_{D_p}-[y+e]_{D_q}-[e+f]_{BC}.
 \end{aligned}
\end{equation}
To verify it, we expand \(\ip{g_Y}{BCg_X}\) as
\(\ip y{BCx}-\ip y{BCe}-\ip f{BCx}+\ip f{BCe}\).
The terms involving \(y,e\) and \(f,x\) cancel against the first
two negative squares because \(B-BC=D_q\) and \(C-BC=D_p\).
The last square cancels the mixed term in \(e,f\), and the pure
\(e,f\) terms vanish as well. This works for arbitrary effects,
without projectivity. All three subtracted forms are nonnegative,
so omitting them gives an upper bound.

We first account for the two marginal terms. Since \(W^2=I+\Fm\)
commutes with the receiver effects, the identity contributes at
most \(a(P^2+Q^2)\) by~\eqref{eq:jointmean}. For the fluctuation,
\eqref{eq:jointlocal} applies with \(C\) on \(p\) and \(B\) on \(q\)
because \(C^2\preceq C\) and \(B^2\preceq B\). We obtain
\begin{equation}\label{eq:jointmarginals}
       \E([x]_C+[y]_B)\le a(P^2+Q^2)+\delta h(P+Q).
\end{equation}

How much does the common term add? Writing
\(\ip{g_Y}{BCg_X}=\ip{Cg_Y}{Bg_X}\), we apply~\eqref{eq:jointarray}
to the contractive rows of \(g_X,g_Y\) multiplied on the left by
\(B,C\), respectively. In the first array the adjoints of the rows
for \(g_X\) act on the components of \(B\zeta_0\), so its squared norm
is at most \(\norm{B\zeta_0}^2\). The other squared norm is at most
\(\norm{C\xi_0}^2\). Their sum bounds twice the real part of the pairing.
Although the normalized rows depend on the key and label, the two
input columns are fixed. Averaging with~\eqref{eq:jointmean},
\eqref{eq:jointinput} and~\eqref{eq:jointother} therefore gives
\begin{equation}\label{eq:jointcommon}
 2\re\E\ip{g_Y}{BCg_X}
     \le a(\norm{\zeta_0}^2+\norm{\xi_0}^2)
     =2ah^2+(a/u)(P^2+Q^2).
\end{equation}
The first summand in~\eqref{eq:jointcommon} supplies exactly the
part of \(a\norm v^2\) missing from~\eqref{eq:jointmarginals}.
Indeed, the normalization in~\eqref{eq:jointsplit} gives
\(a(P^2+Q^2)+2ah^2=a\). The remaining term comes from enlarging the
input columns and has coefficient \(a/u=\delta\) by~\eqref{eq:jointscale}.

It remains to bound the linear corrections. Preserving the order
of \(B\) and \(H_X\) within the first site, we have
\[
            \ip y{Be}=\ip q{\Fm B H_X p}+\ip q{B H_X p}.
\]
The expectation of the first term has modulus at most \(\delta hP\)
by~\eqref{eq:jointlocal}, since
\((B H_X)(B H_X)^*=B H_X^2 B\preceq B^2\preceq B\).
In the second term the pairing~\eqref{eq:jointpairing} moves the
correction to the opposite input. Cauchy--Schwarz now combines
the local mean~\eqref{eq:jointmean} with~\eqref{eq:jointopposite}
to give
\[
 \left|\E\ip q{B H_X p}\right|
 =\left|\E\ip{B\zeta}{H_X\zeta}\right|
 \le \sqrt a\,h\,\sqrt\beta P/2 .
\]
In the conjugate of \(\ip f{Cx}\) the ordered product is \(C H_Y\).
Here \((C H_Y)(C H_Y)^*\preceq C\), and the second identity
in~\eqref{eq:jointpairing} lets us apply~\eqref{eq:jointother} on \(\xi\).
Combining the estimates yields
\begin{equation}\label{eq:jointlinear}
 2\re\E\big(\ip y{Be}+\ip f{Cx}\big)\le3\delta h(P+Q).
\end{equation}

\paragraph{Conclusion of the joint test bound.}
With the linear terms under control, the remaining positive errors
in~\eqref{eq:jointsquares} cost at most \(\E(\norm e^2+\norm f^2)\).
Writing \(z_0=P^2+Q^2=1-2h^2\) and recalling that \(x+y=Wv\), we
obtain from~\eqref{eq:jointloss}, \eqref{eq:jointother}
and~\eqref{eq:jointmarginals}--\eqref{eq:jointlinear} that
\[
 \begin{aligned}
 \ip v{\mathcal Wv}
  &=\E[x+y]_{BC}\\
  &\le a+\delta\left[
       \left(1+\frac{1+4\delta+\beta}{4}\right)z_0+4h(P+Q)\right].
 \end{aligned}
\]
The coefficient of \(z_0\) is at most \(5/2\) since
\(\delta,\beta\le1\). By Cauchy--Schwarz,
\(h(P+Q)\le\sqrt{z_0(1-z_0)}\), and the inequality
\(4\sqrt{z_0(1-z_0)}\le z_0+4(1-z_0)\) follows by squaring
\(\sqrt{z_0}-2\sqrt{1-z_0}\). The bracket is therefore at most
\(4-z_0/2\le4\). As \(v\) was arbitrary, the order bound passes
to the state in~\eqref{eq:jointstate}. Together with the probability
cap this proves~\eqref{eq:jointbound}.

For any finite \(t\ge2\), unanimous success implies success at the
first two sites. Indeed, deleting the
other effects from a commuting product of positive contractions can
only increase it. Restricting \(\Phi\) to the algebra generated by
the two remaining families preserves unitality and complete positivity,
so the two-site bound applies.

For a more precise estimate when \(a>0\), retain the coefficient
\(\gamma=5/4+\delta+\beta/4\) of \(z_0\). The bracket is at most
\(\gamma z_0+4\sqrt{z_0(1-z_0)}\), the quadratic form of
\(\left(\begin{smallmatrix}\gamma&2\\2&0\end{smallmatrix}\right)\)
on the unit vector \((\sqrt{z_0},\sqrt{1-z_0})\). The largest
eigenvalue is \((\gamma+\sqrt{\gamma^2+16})/2\). For \(s\ge6\),
\(\gamma\le5/4+1/8+1/256<\sqrt2\), so this eigenvalue is at most
\(2\sqrt2\). In that range \(p_{\rm joint}-a\le2\sqrt2\,\delta\).

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
The recovery target determines the suffix length. With
\(s=m+2\lambda+4\) the key length is \(9m+7s-6=16m+14\lambda+22\)
and the ciphertext length is \(m+s=2m+2\lambda+4\).
Section~\ref{sec:polyencoder} proves correctness, secrecy and
the circuit bound. In UE-STR the label \(J=z(J)\) is uniform on
\(\F_2^m\). In UE-IND the label \(J\) is a fair bit and \(z(0),z(1)\)
are the prescribed pair. The corresponding substitutions
in~\eqref{eq:jointbound} give
\[
 \begin{aligned}
   a=2^{-m}&:\qquad 4\sqrt{a\beta}=2^{-m-\lambda},\\
   a=1/2&:\qquad 4\sqrt{a\beta}=2^{-\lambda-(m+1)/2}.
 \end{aligned}
\]
Both estimates thus hold for the same encoder and key distribution.
\end{proof}

\subsection{Increasing the suffix length}

The joint bound holds at every suffix length. To see how extra key
bits improve the guarantee, we can compare the hash constraints
directly at two lengths. This comparison involves a single ciphertext
at each length, with no independence assumption on decoding events.

For fixed \(m\) we couple the lengths by using prefixes of five
independent streams of fair bits. Extending the suffix from \(s\)
to \(s+d'\) appends \(d'\) coordinates to~\eqref{eq:jointhash}.
For a fixed nonzero difference the new bits are uniform conditional
on its previous \(s\) outputs. For a fixed pair of distinct nonzero
differences the new \(2d'\) bits are uniform conditional on their
previous \(2s\) outputs. Both assertions follow by dividing the
fiber probabilities at the two lengths. The restriction to the
specified outputs is essential. For example, if \(m=2\) and \(u=(1,0)\),
the earlier key strings already determine the next bit \(r_s+d_s\).

At the enlarged length the phase calculation imposes the same
prefix restrictions in~\eqref{eq:jointorders}. With the suffix length
as a subscript, the edge and triangle weights and the scales become
\[
 \begin{gathered}
  (\beta_s,\beta_s^2)\longmapsto
              (2^{-d'}\beta_s,2^{-2d'}\beta_s^2),\\
  u_{s+d'}=2^{d'/2}u_s,\qquad
  \delta_{s+d'}=2^{-d'/2}\delta_s .
 \end{gathered}
\]
Thus \(7d'\) extra key bits, \(d'\) private bits and \(d'\) qubits
reduce the certified excess \(4\delta_s\) by the factor
\(2^{-d'/2}\). Each additional pair of coordinates halves the bound.
The splitter may still act jointly on the entire enlarged ciphertext.
The calculation uses no product rule for game values.

\section{Key length for distinguishing two messages}\label{sec:rates}

We now ask how short the key can be if we require only the
distinguishing guarantee. In Section~\ref{sec:joint}, setting
\(a=1/2\) gives advantage at most \(2\sqrt{2}\,2^{-s/2}\) for
\(9m+7s-6\) key bits. We first keep this order of advantage fixed.
The answer changes if we allow any positive exponent at a fixed
message rate.

For integers \(1\le m<n\) we use binary logarithms and write
\[
 M=2^m,\qquad N=2^n,\qquad s=n-m,\qquad r=N/M=2^s,\qquad
 w=s+1+\lceil\log_2(n+1)\rceil .
\]
Here \(\logp u=\max\{0,\log_2 u\}\). From now on \(r\) denotes the
rank of a message block in our constructions. In the binary proofs
\(\lambda\) is a real error scale, distinct from the integer parameter
of Theorem~\ref{thm:joint}. In the UE-IND experiment of
Section~\ref{sec:intro}, \(\win\) is the probability that all \(t\)
receivers return the challenge bit. Thus \(\eps=\sup(\win-1/2)\) over
pairs and strategies in the indicated model. Section~\ref{sec:game}
gives the operator formulation. Table~\ref{tab:rates} collects the key
lengths and advantage bounds.

Our first construction recovers the message a substring at a time
by successive Pauli measurements. Its key length approaches the
ciphertext length when the message occupies nearly the entire register.

\begin{theorem}[Successive Pauli measurements]\label{thm:successive}
For every \(1\le m<n\) there is a uniform polynomial-time scheme with
perfect recovery, average ciphertext \(2^{-n}I\) for every message,
\(s\) private preparation bits and \(\ell\) independent fair key bits.
Simultaneously for every finite \(t\ge2\) in \(\qc\) on arbitrary
Hilbert spaces,
\begin{equation}\label{eq:high}
 \ell\le n+O\!\left(w[1+\logp(n/w)]^3\right),
 \qquad \win-\tfrac12\le\eps\le\min\{\tfrac12,1000\,2^{-s/2}\}.
\end{equation}
The constants are absolute. In particular
\(\ell=(1+o(1))n\) if \(s=o(n)\) and \(s\to\infty\).
\end{theorem}

Uniformity here means that a single algorithm, given the integer
lengths and the key, runs in time polynomial in \(n\), including
circuit synthesis. It needs neither public advice nor rejection
sampling. The receiver algebras need no trace, tensor decomposition
or Connes embedding assumption.

The key overhead becomes sublinear because
\(u(1+\log_2(1/u))^3\to0\) as \(u\downarrow0\). For instance,
\(s=\lceil\sqrt n\rceil\) costs \(n+O(\sqrt n\log^3 n)\) bits.
The advantage bound is negligible in \(n\) whenever
\(s/\log n\to\infty\). To judge both the exponent and the leading
key length, we compare with what perfect decryption alone forces.

\begin{theorem}[Unconditional converses]\label{thm:lower}
Consider any perfectly correct scheme with \(M\) messages, ciphertext
dimension \(N\) and arbitrary probabilities on a finite positive-mass
support of \(K\) keys. In either the finite spatial model \(C_q\) or
\(\qc\), for every finite \(t\ge2\),
\begin{equation}\label{eq:lower}
 \eps\ge\frac{\sqrt2}{12}\,2^{-s/2},\qquad
 K\ge\frac{M}{512\eps^2}\quad\text{if }\eps\le1/32 .
\end{equation}
The ciphertext ranks and average ciphertexts may be arbitrary.
\end{theorem}

The first inequality matches the order of advantage in~\eqref{eq:high}.
The second turns this into a key-length requirement. With \(\ell\) fair bits
we have \(K\le2^\ell\), so \(\eps\le C_0\,2^{-s/2}\) for a
length-independent \(C_0>0\) and \(s\to\infty\) eventually requires
\begin{equation}\label{eq:bits}
                 \ell\ge n-9-2\log_2 C_0 .
\end{equation}
Thus successive measurements attain the optimal order of advantage
and, at high rate, the optimal leading coefficient of the key length.
The advantage lower bound also shows that exponential decay in \(n\)
requires \(s=\Omega(n)\). The proof of both converses in
Section~\ref{sec:converse} uses only measurements with a shared
classical outcome.

If we require only some exponential decay in \(n\), a fraction of
the redundancy suffices. We can run Theorem~\ref{thm:successive}
at a higher message rate and fill the unused qubits with an
independent maximally mixed state.

\begin{corollary}[Sub-\(n\) keys by maximally mixed padding]\label{cor:padding}
Fix \(0<\alpha<c\le1\) and put \(m=\lfloor\alpha n\rfloor\).
There is a fixed rational \(0<\delta<1-\alpha\) such that for all
sufficiently large \(n\) a uniform polynomial-time scheme has
\[
     \ell\le\lfloor cn\rfloor,\qquad
     \eps\le1000\,2^{-\lfloor\delta n\rfloor/2}
     \quad\text{for every finite }t\ge2\text{ in }\qc .
\]
It recovers perfectly, uses \(n-m\) private bits and has mean ciphertext
\(I/2^n\) for each message. The infimum leading key coefficient for
exponential decay in \(n\) at rate \(\alpha\) is \(\alpha\).
\end{corollary}
\begin{proof}
The active register must be long enough for exponential decay and
short enough to fit the key budget. We give it \(u=\lfloor\delta n\rfloor\)
qubits of redundancy, so \(d=m+u\) and
\(w_d=u+1+\lceil\log_2(d+1)\rceil\).
For fixed \(\delta>0\), \(w_d/n\to\delta\). Applying
Theorem~\ref{thm:successive} at length \(d\) gives, for an absolute \(C\),
\[
  \limsup_{n\to\infty}\frac{\ell_d}{n}
  \le \alpha+\delta+
    C\delta\left(1+\log_2\frac{\alpha+\delta}{\delta}\right)^3 .
\]
The right side tends to \(\alpha\) as \(\delta\downarrow0\).
We can therefore fix a positive rational \(\delta\) for which the
bound lies strictly below \(c\) and \(\alpha+\delta<1\).
Then \(m<d\le n\) and \(\ell_d\le\lfloor cn\rfloor\) for all
sufficiently large lengths.

The remaining \(n-d\) qubits are independent and maximally mixed.
Writing \(D=2^{n-d}\), the ciphertext is
\(\rho^{(d)}_{kx}\otimes I_D/D\). Its decoder ignores the suffix.
The mean is \(I/2^n\), the rank at each key is \(2^uD=2^{n-m}\),
and the private cost is \(u+(n-d)=n-m\).

The splitter may act jointly on both registers. For any padded
splitter \(\Phi\), the map defined by
\[
  \Phi_d=(\id\otimes(\Tr_D/D))\circ\Phi,\qquad
  \Tr\bigl(\rho^{(d)}_{kx}\Phi_d(E)\bigr)
   =\Tr\bigl((\rho^{(d)}_{kx}\otimes I_D/D)\Phi(E)\bigr)
\]
is unital and completely positive. As the trace identity shows,
it preserves every joint test \(E\) with the same commuting effects.
Conversely a splitter on the active register can ignore the suffix.
Thus the two game values agree.

To implement this choice uniformly, the algorithm receives \(n,m\)
and the integer budget \(\lfloor cn\rfloor\). It evaluates the exact
count~\eqref{eq:count} for each length from \(m+1\) to \(n\) and
selects the largest length within budget. This polynomial-time search
needs no value of \(C\) and eventually uses at least \(d\) qubits.
If no length fits for a small instance, the algorithm masks the
computational prefix with \(m\) fair bits and appends a maximally
mixed suffix.

For the converse, suppose \(\eps\le C_0 2^{-\rho n}\) with fixed
\(C_0,\rho>0\). By Theorem~\ref{thm:lower} we eventually have
\(\ell\ge m+2\log_2(1/\eps)-9\ge m+2\rho n-9-2\log_2 C_0\).
Thus the leading coefficient can approach \(\alpha\) only as the
guaranteed exponent tends to zero.
\end{proof}

The price of padding is visible in the exponent. At active length
\(d\) the scale is \(2^{-(d-m)/2}=2^{(n-d)/2}2^{-(n-m)/2}\).
Since the game values agree, Theorem~\ref{thm:lower} on the active
register precludes a constant prefactor at the full-register scale
when the padding length is unbounded.

\subsection{Explicit key lengths at fixed rates}\label{sec:explicit}

The next four theorems share the following guarantees for \(1\le m<n\).
One uniform polynomial-time algorithm per construction includes circuit
synthesis without advice or rejection sampling. Each uses \(\ell\)
independent fair key bits including the mask, \(s\) private bits, perfect
recovery and mean \(I/N\) for each message. All advantage bounds hold
simultaneously for every finite \(t\ge2\) in \(\qc\) on arbitrary Hilbert
spaces and may be capped at \(1/2\). The first two retain the full
exponent at fixed rates.

\begin{theorem}[Shared trace form]\label{thm:main}
For every \(1\le m<n\) one can take
\begin{equation}\label{eq:main}
 \ell=2n-1,\qquad
 \eps\le\min\left\{\tfrac12,\ \frac{\sqrt{1+6/r}}4,\ 374\sqrt{2/r}\right\}.
\end{equation}
For \(m=1\) the same scheme satisfies \(\eps\le1/\sqrt{2r}\).
\end{theorem}

The shared trace form gives a single key count for all message
lengths at a given ciphertext length. Arranging commuting Paulis
on a quadric makes the saving depend on the rate.

\begin{theorem}[Commuting Paulis on a quadric]\label{thm:quadric}
Given \(n,m\), set
\(d=\lceil n/s\rceil,\ a=\lceil n/d\rceil,\ j=da-n,\ b=s-a,\ m'=m+j\).
One can take
\begin{equation}\label{eq:finite}
 \ell=2n-a+j,\qquad \eps\le\min\{1/2,374\sqrt{\kappa/r}\},\qquad
 \kappa=\begin{cases}1& b=0,\\
 \min\{2^b,\lceil m'/b\rceil\}& b>0 .
 \end{cases}
\end{equation}
For \(m=\lfloor\alpha n\rfloor\ge1\), \(0<\alpha<1\) fixed, and
\(d_\alpha=\lceil1/(1-\alpha)\rceil\), this gives
\begin{equation}\label{eq:rate}
 \ell=(2-1/d_\alpha)n+O_\alpha(1),\qquad
 \eps=O_\alpha(2^{-s/2}).
\end{equation}
Thus \(\ell=3n/2+O(1)\) through rate one half and
\(\ell=(1+\alpha)n+O_\alpha(1)\) at \(\alpha=1-1/d_\alpha\).
\end{theorem}

For example, at \(n=120\), the three message lengths \(m=60,80,90\)
give key lengths \(180,200,210\), respectively. At small redundancy
the prefactor matters. Proposition~\ref{prop:six} spends additional
key bits to obtain \(\eps\le\sqrt{5/2}/4<1/2\) even at \(s=1\).

\subsection{One frame with a short key}

One way to meet a shorter key budget is to run Theorem~\ref{thm:main}
on \(d=\lfloor(\lfloor cn\rfloor+1)/2\rfloor\) qubits and pad the
rest. This gives exponential decay for \(\alpha<c/2\), since
\(2d-1\le\lfloor cn\rfloor\). Can a single measurement on the whole
register give an explicit exponent at a short key length?

The next two constructions use \(O(n^2)\)-gate Clifford circuits
without setting aside a linear fraction of the register. In each,
a \emph{frame} is an ordered family of \(m\) commuting Pauli checks.
The key selects the frame and masks the entire syndrome. The common
guarantees in Section~\ref{sec:explicit} apply to both.

\begin{theorem}[Cubic Pauli frame]\label{thm:cubic}
For \(n=2h\), \(1\le m\le h\) and \(0\le b\le h\), one can take
\begin{equation}\label{eq:curve}
 \ell=h+b+m,\qquad \eps\le 3\cdot 2^{-(b-2m)/4}.
\end{equation}
For every \(n\) and \(1\le m\le\lfloor n/2\rfloor\) one can take
\begin{equation}\label{eq:exactkey}
 \ell=n,\qquad \eps\le 3\cdot 2^{-(\lceil n/2\rceil-3m)/4}.
\end{equation}
Thus for \(m=\lfloor\alpha n\rfloor\) and every fixed
\(0<\alpha<1/6\) the advantage is exponentially small for all
sufficiently large \(n\). In particular, for every \(m\ge1\),
\begin{equation}\label{eq:examples}
 \begin{aligned}
 n=8m,\quad s=7m,\quad \ell=n
     &\qquad\Longrightarrow\qquad \eps\le 3\cdot 2^{-n/32},\\
 n=10m,\quad s=9m,\quad \ell=9m=9n/10
     &\qquad\Longrightarrow\qquad \eps\le 3\cdot 2^{-m/4}
 \end{aligned}
\end{equation}
for frames constructed on all \(n\) qubits without an appended register.
\end{theorem}

The cubic construction gives short keys at low rates. A second
construction allows the key length to vary one bit at a time by
assigning disjoint sets of nonzero Pauli labels to different frames.

\begin{theorem}[Packed Pauli frames]\label{thm:packed}
For \(1\le m<n/2\) and every integer \(n+2m<\ell\le 2n\)
there is a scheme with \(\ell\) independent fair key bits and
\begin{equation}\label{eq:packed}
                    \eps\le 2\cdot 2^{-(\ell-n-2m)/3}.
\end{equation}
At \(\ell=2n\) this covers every fixed rate below \(1/2\).
\end{theorem}

Table~\ref{tab:rates} compares the bounds. The two global estimates
come from applying the comparison principle of Section~\ref{sec:cost}
to the same frames (Section~\ref{sec:frameglobal}). For example, at
rate \(1/10\) and key length \(9n/10\), the direct and global bounds
give exponents \(n/40\) and \(n/10\), respectively. Both fall short
of the optimal \(9n/20\). This gap explains why the short keys
in~\eqref{eq:examples} are consistent with~\eqref{eq:bits}.

\begin{table}[tbp]
\centering
\caption{Key lengths and joint distinguishing advantage for one ciphertext.}\label{tab:rates}
\small
\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hline
Construction and range & Fair key bits \(\ell\) & Upper bound on \(\eps\) \\
\hline
Polynomial encoder, Section~\ref{sec:joint} & \(9m+7s-6\) & \(2\sqrt{2/r}\) \\
\hline
Cubic, \(n=2h\), \(m,b\le h\) & \(h+b+m\) & \(3\cdot 2^{-(b-2m)/4}\) \\
\quad Exact length, \(m\le n/2\) & \(n\) & \(3\cdot 2^{-(\lceil n/2\rceil-3m)/4}\) \\
\quad \(n=8m\) & \(n\) & \(3\cdot 2^{-n/32}\) \\
\quad \(n=10m\) & \(9n/10\) & \(3\cdot 2^{-n/40}\) \\
\quad Global bound, \(m\le n/2\) & \(n\) & \(374\sqrt{3/2}\cdot 2^{-(\lceil n/2\rceil-2m)/2}\) \\
Packed, \(m<n/2\) & \(n+2m<\ell\le2n\) & \(2\cdot 2^{-(\ell-n-2m)/3}\) \\
 \quad Global, \(s\ge m\) & \(n+m\le\ell\le2n\) & \(374\cdot 2^{-(\ell-n-m)/2}\) \\
\hline
Mixed padding, \(0<\alpha<c\le1\) & \(\le\lfloor cn\rfloor\) & \(1000\cdot 2^{-\lfloor\delta n\rfloor/2}\) \\
\hline
Successive measurements & \(n+O(w[1+\logp(n/w)]^3)\) & \(1000/\sqrt r\) \\
Shared trace form & \(2n-1\) & \(\min\{\sqrt{1+6/r}/4,374\sqrt{2/r}\}\) \\
Elliptic quadric & \(2n-a+j\) & \(374\sqrt{\kappa/r}\) \\
\quad Fixed rate \(\alpha\) & \((2-1/d_\alpha)n+O_\alpha(1)\) & \(O_\alpha(1/\sqrt r)\) \\
Compressed phase & \(2n+m+2\max\{m,s\}\) & \(\min\{\sqrt{1+3/r}/4,5/(2\sqrt r)\}\) \\
\hline
Public list, \(t\ge N/2\) & \(n\) & \(\sqrt{11/r}\) \\
Public list, \(s\ge3,\ t\ge N/16\) & \(n-3\) & \(9/\sqrt r\) \\
\hline
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}
\footnotesize
Every row includes all secret masks, uses \(s\) private coins and
assumes \(t\ge2\). Cap all bounds at \(1/2\). The first row takes
\(a=1/2\) in~\eqref{eq:jointbound}, with \(r=2^s\) denoting the
block rank. The padding row uses
\(m=\lfloor\alpha n\rfloor\) and \(\delta\) from Corollary~\ref{cor:padding}
for sufficiently large \(n\). See Theorem~\ref{thm:main} for the sharper
one-bit bound and Theorem~\ref{thm:quadric} for \(a,j,\kappa,d_\alpha\).
Proposition~\ref{prop:six} also permits \(5n-s\) and \(6n-s\) bits.
The public lists (Proposition~\ref{prop:list}) have an additional
receiver threshold and no polynomial efficiency guarantee.
\end{minipage}
\end{table}

The \(m-1\) common parity checks contain no information about the
challenge bit, yet the receivers can adapt to their values. Separating
that contribution can lose exactly \(1/4\) (Section~\ref{sec:quarter}).
For the cubic frame we separate the identity and the other Pauli
coordinates in Appendix~\ref{sec:positive}. For the packed frame we use
disjoint labels. Section~\ref{sec:framecircuit} implements both.

\subsection{Why successive measurements save key bits}

At each key a message occupies a rank-\(r\) block. For one bit
the pair fills the space. For three bits it occupies a quarter,
whose position and the receiver tests both depend on the key.

Two global comparisons illustrate the cost of tracking this moving
support. A scalar Frobenius covariance bound at scale \(1/r\) requires
\(2n-O(1)\) bits. A weaker comparison retains the signs of the
Fourier coefficients and suffices for~\eqref{eq:finite}. Even this
condition requires \(\max\{3/2,1+m/n\}n-O(1)\) bits at a fixed
comparison constant, by~\eqref{eq:obstruction}.
Proposition~\ref{prop:barrier} concerns these comparison hypotheses
alone. It leaves open the possibility of following the support a
few measurements at a time.

This is how Theorem~\ref{thm:successive} saves key bits. We follow
the \emph{two possible decoding paths} of a test vector, starting
with a split that attains equality in the duality between rows over
mutual commutants. A short Clifford measurement makes the next
substring nearly uniform against the appropriate side algebra.
After each outcome we repair the two row bounds, controlling the mean
squared change on the input vector alone. A Haagerup \(L_p\) estimate
allows the test to depend on the outcome even when the side algebra
has no trace. The repair is part of the proof and costs no circuit
gates.

At the last block the remaining message strings may coincide.
A common normalization across both paths preserves the cancellation
needed in that case. Only this last block requires a higher moment.
Sections~\ref{sec:scheme}--\ref{sec:score} give the construction
and proof, starting from the binary game and row duality developed
next.

\section{The binary game and the two row norms}\label{sec:game}

For a fixed key, each candidate message specifies a path through
the decoder. The receivers can adapt their tests to the key, but
they must use the same tests on both paths. We express this
constraint in the agreement operator and then split each test
vector according to the two observation algebras.

Let \((\mu_k)\) be any finite key law, restricted to its positive-mass
support, and let \(\rho_{kx}\) on \(\CC^N\) be the ciphertext of
\(x\) at key \(k\).
Correctness is equivalent to pairwise orthogonality of the supports at
each key. Indeed, a perfect decoder effect is the identity on the
corresponding support and zero on the others. Conversely the support
projections extend to a decoder. Secrecy means that the averages
\(\bar\rho_x=\sum_k\mu_k\rho_{kx}\) coincide.

Use the splitter of Section~\ref{sec:joint} for a pair \(x_0\ne x_1\)
fixed before key generation. The fresh fair bit \(b\) is independent of
the key. On one Hilbert space let \(E^a_{k,0}+E^a_{k,1}=I\) be the
binary effects at site \(a\), commuting across sites for all keys. Then
\[
 \win=\frac12\sum_{b=0}^1\E_k
 \Tr\left(\rho_{kx_b}\Phi\left(\prod_{a=1}^t E^a_{k,b}\right)\right).
\]
Finite-dimensional separate tensor factors give \(C_q\).
A prior randomized pair with side information is handled by conditioning
before the fresh challenge. By the commuting product bound in
Section~\ref{sec:jointsquares}, \(\win\le\win^{(12)}\), the success
probability of sites 1 and 2 alone, with equality for \(t=2\).

For the converses we can give all \(t\) receivers the same
classical record and have them apply the same decision rule
after key release.

\subsection{The agreement operator}

In our constructions the ciphertexts at key \(k\) are \(Q_{kx}/r\),
where the \(Q_{kx}\) are mutually orthogonal rank-\(r\) projections.
For two distinct messages \(x_0,x_1\), we define the following
operators in the computational basis,
\begin{equation}\label{eq:blocks}
 P_k=\tfrac M2(Q_{kx_0}+Q_{kx_1})^\tp,\qquad
 A_k=\tfrac M2(Q_{kx_0}-Q_{kx_1})^\tp,\qquad F_k=P_k-I .
\end{equation}
The weight \(P_k\) records the joint support and \(A_k\) assigns
opposite signs to its two blocks. Perfect secrecy with mean \(I/N\) gives \(\E P=I\) and \(\E A=0\).

For one bit \(P=I\). In general \(P\) is \(M/2\) times a projection of
rank \(2r\). Let \(B_k,C_k\) be the two self-adjoint contractions
whose effects at \(b\) are \((I+(-1)^b B_k)/2\) and
\((I+(-1)^b C_k)/2\). On \(\CC^N\otimes\HH\) define
\[
 S=\E[A_k\otimes B_k],\qquad T=\E[A_k\otimes C_k],\qquad
 \K=\E[P_k\otimes B_k C_k],\qquad R=I-\K .
\]
The first three operators are self-adjoint contractions by
\(P\ge\pm A\), cross-commutation and \(\E P=I\).
In the common reference state of Section~\ref{sec:jointrows}, expanding
the two effects gives
\begin{equation}\label{eq:game}
 4(\win^{(12)}-1/2)=\omega(\G),\qquad
 \G=S+T-R,\qquad R\ge\pm(S-T).
\end{equation}
Here \(P+(-1)^b A=N\rho_{kx_b}^{\tp}\). The two order inequalities
follow by averaging
\((P+eA)\otimes(I\mp e B)(I\pm e C)\) over a fair sign \(e\)
and the key. An order bound on the represented algebra passes to every
state, including a singular one. We may therefore test arbitrary unit
vectors, without assuming that a spectral supremum is attained.

For the successive measurements we also need to see how each
candidate message contributes to the score. With
\(R_{kb}=M Q_{kx_b}^{\tp}\), the two terms in the average give
\begin{equation}\label{eq:paths}
 \G=\E_{k,b} R_{kb}\otimes
   \big[(-1)^b(B_k+C_k)+B_k C_k-I\big].
\end{equation}

For any split \(v=p+q\), define
\[
 d_p=\ip p{(R-S+T)p},\qquad d_q=\ip q{(R+S-T)q}.
\]
Both are nonnegative. With inner products linear in the second entry,
expansion gives the following identity for the binary game,
\begin{equation}\label{eq:split}
 \tfrac12\ip v{\G v}
 =\re\ip v{Tp+Sq}+\re\ip q{(\K-I)p}-\tfrac12(d_p+d_q).
\end{equation}
Thus only one occurrence of \(P_k\) between the pieces remains.

\paragraph{Disagreement and the two corrections.}
Let \(B,C\) be commuting self-adjoint contractions and let \(\Sigma\)
be a commuting coordinate sign with spectrum in \(\{-1,0,1\}\).
Set \(\mathcal A=\Sigma(B+C)+BC-I\), \(M_p=I-BC-\Sigma(B-C)\), \(M_q=I-BC+\Sigma(B-C)\).
On the two sign spaces \(M_{p,q}=(I\mp \Sigma B)(I\pm \Sigma C)\), and on
the kernel they equal \(I-BC\). Hence \(0\le M_p,M_q\le4I\).
Writing \(\Gamma=\E\ip{x+y}{\mathcal A(x+y)}\),
\(d_p=\E\ip x{M_p x},\ d_q=\E\ip y{M_q y}\), expansion gives
\begin{equation}\label{eq:pairedsplit}
 \tfrac12\Gamma
 =\re\E\langle x+y,\Sigma(Cx+By)\rangle
  +\re\E\langle y,(BC-I)x\rangle-\tfrac12(d_p+d_q).
\end{equation}
For \(x=g+e,\ y=f+e'\), put \(E^2=\E\norm e^2,\ (E')^2=\E\norm{e'}^2\).
Expand the \(BC\) term as
\[
 \ip y{BCx}=\ip f{BCg}+\ip y{BCe}+\ip{e'}{BCx}-\ip{e'}{BCe}.
\]
The last term costs \(EE'\) in mean. In the second insert
\(BC=I-\Sigma C+\Sigma B-M_q\), and in the conjugate of the third insert
\(BC=I-\Sigma B+\Sigma C-M_p\). Since \(M_q^2\le4M_q\), its cost is
\(2\sqrt{d_q}E\le d_q/2+2E^2\), and \(M_p\) costs at most
\(d_p/2+2(E')^2\). Thus the sum of the \(BC\) pairing and the
term \(-(d_p+d_q)/2\) in~\eqref{eq:pairedsplit} is bounded by
\begin{equation}\label{eq:residual}
\begin{aligned}
 &\re\E\big[\ip f{BCg}+\ip y{(I-\Sigma C+\Sigma B)e}+\ip x{(I-\Sigma B+\Sigma C)e'}\big]\\
 &\hspace{3em}{}+EE'+2(E^2+(E')^2).
\end{aligned}
\end{equation}
Keeping the signs of \(\Sigma B,\Sigma C\) will allow the two subtractions
in Appendix~\ref{sec:finish}.

\subsection{Duality and alignment}\label{sec:duality}

Measurements change the vectors. We quantify the loss of equality
in~\eqref{eq:jointarray} by using the least possible input costs.

Set \(\B=\{B_k\}''\) and \(\C=\B'\). These are mutual commutants
containing the respective observations. For any coordinate count \(D\) and \(w\in\HH^D\), define
\begin{equation}\label{eq:row}
 \bn(w)=\inf\left\{\norm\xi:\ w_i=X_i\xi,\
 X_i\in M_{1,e}(\B),\quad \xi\in\HH^e,\quad
 \sum_i X_iX_i^*\le I\right\},
\end{equation}
where \(e\) ranges over positive integers. Define \(\cn\) using \(\C\).
A common contraction in \(\B\) on every component cannot increase
\(\bn\), by left multiplication on the rows. A contraction in
\(\C\) passes through the rows and contracts \(\xi\).
The exchanged assertions hold for \(\cn\).
A scalar contraction between coordinate spaces preserves either
row bound. Indeed it acts on the horizontal concatenation by right
multiplication by its transpose tensored with an identity.

\begin{lemma}[Mutual commutants]\label{lem:duality}
The functions \(\bn,\cn\) are dual norms equivalent to Hilbert norm,
and both infima are attained.
\end{lemma}
\begin{proof}
For arbitrary widths~\eqref{eq:jointarray} gives
\(\abs{\ip q p}\le\cn(q)\bn(p)\). Each cost lies between
\(\norm w/\sqrt D\) and \(\sqrt D\norm w\), by the individual row
bounds and scaled coordinate selection. For fixed \(q\), maximize
\[
 h^2=\ip q{Aq},\qquad A\in M_D(\B)_+,\quad\sum_i A_{ii}\le I .
\]
The feasible set is weak-operator closed and lies in the ball of
radius \(D\) by Section~\ref{sec:jointrows}. This ball is compact
even without separability, by compactness of the product of the
closed disks for all matrix coefficients and the closed conditions
of sesquilinearity and boundedness. The objective is continuous.
At a maximizer put \(p=Aq,\ v=p+q\). Then \(\ip q{A'_0 q}\le0\)
for every perturbation of~\eqref{eq:jointvariation}. The homogeneous
variation supplies an admissible row for \(q\) on \(\zeta\) of norm
\(h\), and \(A^{1/2}\) represents \(p\) on \(A^{1/2}q\) of norm \(h\).
If \(h>0\), testing on \(p/h\) gives
\[
 h\le\sup_{\bn(z)\le1}\abs{\ip q z}\le\cn(q)\le h .
\]
If \(h=0\), feasibility of \(I/D\) forces \(q=0\). This proves
attainment for \(\cn\). Exchanging the mutual commutants gives
attainment for \(\bn\) and the other dual formula. Both triangle
inequalities follow from the supremum formulas.
\end{proof}

\begin{lemma}[Aligned rows]\label{lem:aligned}
For every unit vector \(v\) there is a split \(v=p+q\) with
\begin{equation}\label{eq:align}
 \bn(p)=\cn(q)=h,\qquad \ip q p=h^2,\qquad
 \norm p^2+\norm q^2=1-2h^2,\qquad 0\le h\le\tfrac12 .
\end{equation}
In any attaining representations \(p_i=X_i\xi,\ q_i=Y_i\zeta\),
\begin{equation}\label{eq:entryalign}
                  X_{ij}^*\zeta_l=Y_{il}^*\xi_j\quad\text{for all }i,j,l .
\end{equation}
\end{lemma}
\begin{proof}
Perform the minimization of Section~\ref{sec:jointrows} in the given
algebras, using weak-operator compactness from Lemma~\ref{lem:duality}.
It gives~\eqref{eq:jointsplit}, so \(h^2=\ip q p\le\cn(q)\bn(p)\le h^2\)
with both costs at most \(h\). The bound on \(h\) follows from
\(2h^2\le\norm p^2+\norm q^2\). In any attaining representations
the two arrays in~\eqref{eq:jointarray} have norms at most \(h\)
and inner product \(h^2\), forcing~\eqref{eq:entryalign}.
\end{proof}

After a measurement the two arrays need no longer coincide.
For \emph{arbitrary} \(p,q\) and attaining rows, expanding the
squared distance between them gives the defect bound
\begin{equation}\label{eq:defect}
 \sum_{ijl}\norm{X_{ij}^*\zeta_l-Y_{il}^*\xi_j}^2
 \le \bn(p)^2+\cn(q)^2-2\re\ip q p=:\Delta^2 .
\end{equation}

We will also need to condition on measurement outcomes in the
presence of quantum side information. The attaining rows give
a normal functional on the opposite algebra for this purpose.
The vector functional of \(z\) on \(M_D\bar\otimes\C\) is bounded by
\(I_D\otimes\sigma\), with \(I_D\) representing ordinary trace and
\(\sigma\) a normal positive functional of mass \(\bn(z)^2\).
Indeed, in an attaining representation \(z_i=X_i\xi\) take
\(\sigma(A)=\sum_j\ip{\xi_j}{A\xi_j}\). For \(A_i\in\C\),
\begin{equation}\label{eq:normal}
 \left\|\sum_i A_i z_i\right\|^2
 =\left\|\sum_i X_i A_i\xi\right\|^2\le\sum_i\sigma(A_i^*A_i).
\end{equation}
Since every positive matrix is a sum of row squares, this proves
the claimed domination. Interchanging the algebras gives the bound
in terms of \(\cn(z)\) against \(\B\). In particular, the auxiliary
functionals are normal even when the score state is singular.

To work with these functionals on a von Neumann algebra \(\mathcal D\)
we use Haagerup
\(L_p(\mathcal D)\). We also write \(\Tr\) for the canonical
functional on \(L_1(\mathcal D)=\mathcal D_*\), given by evaluation at \(I\).
In matrix algebras this is the unnormalized trace. We use polar
decomposition with partial isometry in the algebra, H\"older's
inequality, cyclicity of products with total reciprocal exponent one,
and the standard form on \(L_2\). See Hiai~\cite[Chapters 2, 3 and 9]{Hiai}.
In the lecture notes cited there, see in particular Proposition~11.20,
Theorem~11.22, Remark~11.23 and Theorem~11.30.
These conventions include matrix amplifications and rectangular
corners. They impose no tracial hypothesis on \(\mathcal D\).

\section{The successive-measurement scheme}\label{sec:scheme}

The path representation~\eqref{eq:paths} suggests specifying the
circuit in decoding order. Each prefix measurement reveals a substring
at a cost of one mask bit per message bit, in addition to the
seed for the Clifford. As the register shrinks we can control
the total seed length and still reserve a separate key for
the last block.

Let \(v=2^{\lceil\log_2(32w)\rceil}\). The decoder starts with
\(d=n\) qubits. At each step with \(d\ge128v\) the parameters are
\[
 \tau=\lfloor d/128\rfloor,\qquad
 L=1+\lceil\log_2(d/v)\rceil .
\]
The key supplies \(4vL^2\) fresh bits to select the \(d\)-qubit
Clifford \(U\) of Lemma~\ref{lem:measure}. The decoder applies \(U\),
measures the first \(\tau\) bits and adds an independent uniform
\(\tau\)-bit key mask modulo two. This gives the next message
substring and leaves \(d-\tau\) qubits for the rest of the decoding.
At the stopping length \(d_*\), let \(m_*=d_*-s\) and let \(f\)
be the least power of two at least \(d_*\). A step leaves at least
\(127v\) qubits. Thus \(m_*\ge1\) and \(f\ge d_*\ge2\), including
when there are no steps. The last block uses \(8f\) fresh key bits.

The field degrees here are powers of two, so a single quadratic
tower suffices. Starting in \(\F_2\) with \(c=1\), we adjoin a
root \(z\) of \(z^2+z=c\) and replace \(c\) by \(cz\) at each step.
The absolute trace of \(c\) stays one because the relative trace of
\(z\) is one. The quadratic is irreducible since \(x^2+x\) always
has trace zero. The tower thus constructs all the required fields
deterministically. Section~\ref{sec:fields} treats arbitrary degrees.

\subsection{The terminal encoder}\label{sec:lastencoder}

For the last block we set \(d=d_*\) and work over \(\F_{2^f}\).
We identify binary strings of length at most \(f\) with zero-padded
field vectors, using an injection \(\iota\) and a surjective
coordinate projection \(\pi_s\).
Two independent uniform field elements \(\alpha,\gamma\) give the
binary linear map
\[
       L(u)=\pi_s(\alpha\,\iota(u)+\gamma\,\iota(u)^2)
                     \quad (u\in\F_2^{m_*}).
\]
For every nonzero \(u\), \(L(u)\) is uniform. The images at two
distinct nonzero inputs are independent since the determinant at
\(x,y\) is \(xy(x+y)\).

The third moment involves at most six positions. To randomize
their phases we draw six further independent uniform field
coefficients for a polynomial of degree at most five. For each
\(i\in\F_2^d\), let \(b_0,b_1\) be the first two bits of its
evaluation at \(\iota(i)\) and set \(\theta_i=\ii^{b_0+2b_1}\).
By Vandermonde
interpolation the phases on any set of at most six distinct positions
are independent uniform fourth roots of unity.
For the last substring \(x\) the encoder prepares
\begin{equation}\label{eq:prepare}
 \diag(\theta_i)\,
                 H^{\otimes d}|x+L^{\tp}z,z\rangle ,
               \qquad z\ \text{uniform on }s\text{ bits}.
\end{equation}
Here \(H\) is the Hadamard gate. Polynomial evaluation into ancillas,
a phase gate and a sign gate followed by uncomputation implement the
diagonal exactly. Decryption inverts the diagonal and Hadamards
and removes \(L^{\tp}z\). Here \(L\) denotes the binary hash,
local to the terminal block.

For the last substring \(x_j\) on path \(j=0,1\), splitting \(i=(i_1,i_2)\) and \(k=(k_1,k_2)\) with lengths \(m_*\) and \(s\),
\eqref{eq:jointedge} with \(w=0\) gives the transposed support
projection times \(2^{m_*}\),
\begin{equation}\label{eq:terminal}
 R_j(i,k)=\overline{\theta_i}\theta_k
    (-1)^{(i_1+k_1)\cdot x_j}\,
        \one{L(i_1+k_1)=i_2+k_2}.
\end{equation}
It has diagonal one and mean \(I\) by the independent centered phases
at distinct positions. The mean ciphertext is \(I/2^d\). Both paths
use the same hash and phases, including when \(x_0=x_1\) here.

\subsection{Reversing the circuit and counting the key}

Encryption starts with~\eqref{eq:prepare} and reverses the
preceding steps. At each step the encoder prepends the masked
message substring in the computational basis and applies \(U^*\)
to the enlarged register. For fixed key the inputs
indexed by the message and private suffix form a basis up to
permutation. The circuit is unitary, giving orthogonal rank-\(r\)
blocks and exact recovery. Conditional on each prefix Clifford,
its independent mask extends a maximally mixed suffix to a maximally
mixed register. Induction gives perfect secrecy for every full message.
All choices of seeds, masks and private suffix bits are independent.

The mask lengths telescope to \(n-d_*\). Hence
\begin{equation}\label{eq:count}
 \ell=n-d_*+8f+\sum_{\text{steps}}4vL^2 .
\end{equation}
Each step removes at least \(d/256\) qubits. Thus there are
\(O(1+\logp(n/v))\) steps, each with
\(L=O(1+\logp(n/v))\), and \(f<256v\). Since \(32w\le v<64w\), this proves the key bound in~\eqref{eq:high}.
For a finite example, \(n=2^{36},\,s=128\) gives \(v=8192\),
\(1\,415\) steps, \(d_*=1\,040\,556\), and \(\ell=82\,337\,210\,196<1.2n\).
The large lengths reflect the slack in the sampling estimates.
The count concerns random bits. The preparation and decoding circuits
use polynomially many binary operations, their reversible versions
and exact Clifford gates. No exponentially large matrix is formed.

\section{A short Pauli measurement with quantum side information}\label{sec:sampler}

For either candidate message the fresh mask prescribes a uniform
outcome at the next measurement. The receiver's test, however,
may depend on both the Clifford and this outcome. To allow such
tests we bound, on average over the Clifford, the distance between
the joint state of the outcome and side information and the
product of a uniform outcome with the side marginal.

Write \(D=2^d\). With \(X,Z\) the single-qubit bit and phase flips,
the Hermitian Paulis are
\(P_{x,z}=\ii^{\sum_j x_j z_j}X^x Z^z\) with integer sum in the
exponent. The binary commutation pairing is
\([(x,z),(x',z')]=x\cdot z'+z\cdot x'\). Thus \(P_uP_zP_u=(-1)^{[u,z]}P_z\), and the \(P_u/\sqrt D\)
form an orthonormal basis for the Frobenius inner product.

\begin{lemma}[Short measurement]\label{lem:measure}
For the step parameters of Section~\ref{sec:scheme} there is a uniform
polynomial-time algorithm choosing a Clifford \(U\) using \(4vL^2\) fair bits. For uniform \(a\)
on \(\tau\) bits, independent of the seed, set
\begin{equation}\label{eq:bra}
 W=2^{\tau/2}(\langle a|\otimes I)\overline U,\qquad F=W^*W-I .
\end{equation}
Then \(\E_a W^*W=I\). For any von Neumann algebra
\(\mathcal D\) and positive normal functional \(J\) on
\(M_D\bar\otimes\mathcal D\) of mass at most one with
\(J\le 2^{d/4} I_D\otimes\sigma\) for a normal state \(\sigma\),
\begin{equation}\label{eq:measure}
 \E_{U,a}\|\Tr_D(FJ)\|_1\le
               \delta,\qquad \delta=2^{-v/2}.
\end{equation}
The norm is the predual norm, so the side contraction testing the
difference can depend on both \(U\) and \(a\). Complex conjugation in
\eqref{eq:bra} implements the transpose in~\eqref{eq:paths}.
\end{lemma}

To keep the seed short we reuse random symbols across the Pauli
labels. We arrange the symbols on a grid so that we can still
bound the bias of a new Pauli. A Fourier estimate converts this
bias into a bound with side information. To apply it, we retain
a coherent index for the entire product of earlier Paulis.

\subsection{A polynomial mask on a grid}\label{sec:grid}

Let \(T=2\tau\) and \(g=\lceil T/v\rceil\). The seed fills an
\(L\)-by-\(L\) array with independent uniform symbols of
\(\F_{2^{4v}}\). Each graph selects one cell in each of the \(L\)
columns. To limit how much of the seed has already been read,
we require each successive graph \(G\) to satisfy
\begin{equation}\label{eq:grid}
 \sum_{G'\ {\rm earlier}} 2^{|G\cap G'|}
                        \le 3\,\#\{G'\ {\rm earlier}\}.
\end{equation}
This is a weak design in the sense of Raz, Reingold and
Vadhan~\cite{RRV}, with the bound imposed at each prefix
(see also~\cite[Definition~4.1]{DPVR}). We give the count here
and then use it to control the span of earlier Pauli labels after
conditioning on the cells outside \(G\).
For independent uniform choices in each column, the expected
contribution of each earlier graph is \((1+1/L)^L<3\).
We can therefore choose the cells deterministically, minimizing the
conditional expectation at each step and breaking ties in order.
This uses only the current intersection counts and a common factor
for the unchosen columns. The graphs are distinct since
\(2^L>3(g-1)\).

For \(z\in\F_2^{2d}\), zero padding gives \(2^{L-1}\) field
coefficients \(c_S(z)\), ordered by the binary indicators of
\(S\subseteq\{2,\ldots,L\}\). There is space since \(4v2^{L-1}\ge2d\).
The graph \(G\) reading \(a_1,\ldots,a_L\) contributes the block
\begin{equation}\label{eq:mask}
 \pi_v\left(a_1\sum_{S\subseteq\{2,\ldots,L\}}
               c_S(z)\prod_{j\in S}a_j\right),
\end{equation}
where \(\pi_v\) retains the first \(v\) binary coordinates.
Concatenating the \(g\) blocks and truncating to \(T\) bits gives
a binary linear map in \(z\). Its values on the standard basis
determine the \(T\) row labels.

\begin{lemma}[Conditional bias and earlier rows]\label{lem:grid}
After fixing all cells outside a current graph \(G\), each nonempty
sum \(u\) of its retained rows has
\(\abs{\E(-1)^{[u,z]}}\le L2^{-4v}\) for every nonzero \(z\).
All preceding rows are formally independent combinations of one
fixed list of at most \(d/4\) labels. The combinations may depend
on the symbols on \(G\).
\end{lemma}
\begin{proof}
Once the symbols outside the graph are fixed, we can still average
over its first column. For a nonzero input the polynomial in
parentheses before multiplication by \(a_1\) is nonzero. Its
probability of vanishing is at most \((L-1)2^{-4v}\).
Indeed, for a multilinear polynomial we can condition on all but
one variable whose coefficient polynomial is nonzero. By induction
this coefficient vanishes with probability at most its degree
divided by the field size. Otherwise just one value is a root.
On a nonzero evaluation the independent multiplier gives a uniform
field element, so every nontrivial parity of the retained bits balances.
Symplectic tests differ from ordinary binary characters only by a
coordinate permutation. Put \(\beta=L2^{-4v}\).

For an earlier graph \(G'\), the field product in~\eqref{eq:mask}
is multilinear in the \(j=|G\cap G'|\) unfixed variables. All its rows lie in the span of at most
\(4v\,2^j\) fixed binary linear forms, the bits of its coefficients as functions
of \(z\). By~\eqref{eq:grid}, with an extra formal zero label for each preceding
row, this gives a list of length
\begin{equation}\label{eq:forms}
 l\le 12v(g-1)+T\le13T\le d/4 .
\end{equation}
Here \(v(g-1)<T=2\tau\le d/64\).
The list is fixed after conditioning outside \(G\). Each actual preceding row can be
expressed by adding its own zero slot to a combination of the fixed
forms. The combinations are therefore independent in the \emph{formal}
index space even when the physical labels have dependencies.
\end{proof}

\subsection{A biased Pauli in the predual}\label{sec:predual}

\begin{lemma}\label{lem:bias}
Let \(K\) be a positive normal functional on
\(M_D\bar\otimes\mathcal D\) of mass at most one, with
\(K\le A I_D\otimes\sigma'\) and \(\Tr_D K\le2\sigma'\) for a
normal state \(\sigma'\). For a random label with every nontrivial
character bias at most \(\beta\),
\begin{equation}\label{eq:bias}
 \E\|\Tr_D(P_u K)\|_1^2\le A/D+2\beta .
\end{equation}
\end{lemma}
\begin{proof}
The domination hypothesis lets us pass to a Hilbert space estimate
without inverting the side state. Writing \(K_E=\Tr_D K\) and
working on the support of \(\sigma'\), we first find \(0\le H\le A I\)
such that
\(K=(I\otimes{\sigma'}^{1/2})H(I\otimes{\sigma'}^{1/2})\).
Indeed the functional dominated by \(A(I\otimes\sigma')\) defines a
positive form of norm at most \(A\) on the cyclic vectors
\(x(I\otimes{\sigma'}^{1/2})\), with form values \(K(x^*y)\).
In the support corner the vector \(I\otimes{\sigma'}^{1/2}\) is
cyclic and separating. The form's operator commutes with left
multiplication since \(K((a^*x)^*y)=K(x^*ay)\). In standard
form it therefore acts by right multiplication by \(H\), which
proves the factorization.

Put \(Z={\sigma'}^{1/4}H{\sigma'}^{1/4}\), suppressing identity
factors. Then \(\Tr Z^2=\Tr(KH)\le A\).
Also \(\|\Tr_D Z\|_2^2\le2\), by the same computation
on \(K_E\) with \(\Tr_D H\le2I\). The latter follows by testing
\(K_E\le2\sigma'\) on \(x^*x\) and using density of
\(x{\sigma'}^{1/2}\) in the support corner.
Let \(Z_u=\Tr_D(P_u Z)\) and \(b_u=\|Z_u\|_2^2\).
By H\"older,
\(\|\Tr_D(P_u K)\|_1^2=\|{\sigma'}^{1/4} Z_u{\sigma'}^{1/4}\|_1^2\le b_u\).
The Fourier coefficients of \(u\mapsto b_u=\|Z_u\|_2^2\) are nonnegative.
Indeed, expanding \(Z=D^{-1}\sum_u P_u\otimes Z_u\) and
conjugating one copy by \(P_z\) gives
\begin{equation}\label{eq:fourierbias}
 \sum_u(-1)^{[u,z]} b_u=D\Tr(ZP_z ZP_z)\ge0 .
\end{equation}
Nonnegativity follows from positivity of both \(Z\) and \(P_z ZP_z\).
The constant Fourier coefficient is \(\Tr Z^2/D\),
and the normalized coefficients sum to \(b_0\le2\). Fourier
inversion therefore bounds the expected square by
\(A/D+2\beta\). The bias term is independent of \(A\).
\end{proof}

\subsection{Coherent Pauli histories}\label{sec:hist}

The earlier rows may themselves depend on the fresh symbols.
We first record all products from a fixed list and only later
select the combinations that describe those rows. For \(J,\sigma\)
as in Lemma~\ref{lem:measure} and a list of \(l\) labels
\(u_1,\ldots,u_l\), the recording map is the isometry
\[
 V\psi=2^{-l/2}\sum_{y\in\F_2^l}\ket y\otimes V_y\psi,\qquad
 V_y=P_{u_l}^{y_l}\cdots P_{u_1}^{y_1}.
\]
Put \(J_l^+=VJV^*\) with identity on the side algebra.
The \emph{history} is \(J_l=\Tr_D J_l^+\).
The error is \(\|J_l-2^{-l}I\otimes J_E\|_1\),
\(J_E=\Tr_D J\). For a Pauli \(P\) also write
\(c_l(P)=\|\Tr_D(PJ_l^+)\|_1\).

\begin{lemma}[Selection of histories]\label{lem:selection}
Passing to any formally independent binary combinations of the list
can only decrease the history error and \(c_l(P)\), even if the
physical labels are dependent.
\end{lemma}
\begin{proof}
Formal independence allows us to extend the combinations to an
invertible binary change of basis. Since Pauli words multiply up
to phases, this change permutes and rephases the index. We order
the generators so that the unused ones occur on the left in each
word. Tracing out their indices then deletes their conjugations
in \(J_l\). For \(c_l(P)\) we pinch on those indices instead.
The diagonal blocks are copies of the shorter expression with
uniform weights and possible signs from conjugating \(P\).
Pinching contracts the norm and the block norms add.
The transformations permuting and rephasing the indices preserve the
uniform reference and both norms. This reasoning holds for every
realization of the symbols.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:measure}]
We condition on the cells outside a graph \(G\). This fixes the
enlarged list of Lemma~\ref{lem:grid} before we average over the
new symbols. For this list let
\(\sigma'=(J_l+2^{-l}I\otimes\sigma)/2\), filled to mass one by a
positive summand if necessary. Then \(J_l\le2\sigma'\) and
\[
 J_l^+\le 2^{d/4} I_D\otimes I_{2^l}\otimes\sigma
            \le 2^{d/4+l+1} I_D\otimes\sigma',
\]
with factors ordered as needed. The first inequality uses only
the isometry. For each nonzero difference \(y\) of new indices let
\(U_y\) denote the corresponding new word. We can now apply
Lemma~\ref{lem:bias} to \(K=J_l^+\) with the index register included
in the side algebra and \(A=2^{d/4+l+1}\).
Equations~\eqref{eq:forms} and~\eqref{eq:bias} give
\(\E c_l(U_y)^2\le 2^{1-d/2}+2L2^{-4v}\). Word phases have no
effect on the norm. By Lemma~\ref{lem:selection},
\(c_{\rm old}(U_y)\le c_l(U_y)\) even for combinations depending
on the new symbols.

On appending \(\tau'\le v\) rows, the diagonal blocks in the new indices
are \(2^{-\tau'}J_{\rm old}\). For fixed \(y\ne0\), the blocks
indexed by \((a,a+y)\) form a block permutation. Each equals
\[
 2^{-\tau'}\Tr_D(U_a J_{\rm old}^+ U_{a+y}^*)
 =2^{-\tau'}\gamma_{a,y}\Tr_D(U_y J_{\rm old}^+),
 \qquad |\gamma_{a,y}|=1,
\]
by cyclicity on the physical register and the Pauli product rule.
Their norms add to \(c_{\rm old}(U_y)\). The diagonal contribution to
the error is the previous error. Each block adds fewer than
\(2^v\) nonzero differences. Starting with the empty list and
applying Cauchy--Schwarz to each new difference, we obtain the
following upper bound on the mean error for the full list,
\begin{equation}\label{eq:history}
 E_0=g\,2^v\sqrt{2^{1-d/2}+2L2^{-4v}} .
\end{equation}
For the tracial input with trivial side, rank failure of the labels
implies history rank at most \(2^{T-1}\), since the history is the
Gram matrix of words up to scale and transpose. Testing its support
and complement gives distance at least one from uniform. Thus
\eqref{eq:history} bounds the probability of rank failure by \(E_0\).

\smallskip
\noindent\emph{Clifford rotation and readout.}
At full rank, alternating-form elimination gives \(\tau\)
independent isotropic combinations of the \(2\tau\) labels, one
per symplectic pair and the rest from the radical. For the
Hermitian Paulis on these labels we compute a Clifford \(\overline U\)
taking them to the first \(\tau\) standard \(Z\)'s. For instance,
one-qubit Cliffords, controlled additions and a swap reduce the first
nonidentity Pauli on the unused qubits to a single \(Z\).
Commutation leaves only \(I,Z\) at that position in the other
generators. We clear those \(Z\)'s by multiplying generators,
record the invertible basis change and continue on the unused
positions. If the new generator list is the combination
matrix \(M_0\) applied to the original one, the measured bits at
this point are \(M_0a+c\) for original eigenvalue bits \(a\) and
known signs \(c\). Controlled additions, swaps and bit flips
implement the affine inverse coherently on those bits. Choosing
the first available pivot throughout makes the procedure
deterministic. Entrywise conjugation of the gates gives the
required decoder \(U\).

On rank failure we set \(U=I\). On success
Lemma~\ref{lem:selection} applies to the chosen commuting
generators. Their history, after Hadamards on
the indices, has precisely the classical outcome and side state
as its marginal after discarding the physical register. Indeed the
word Fourier sums
\(2^{-\tau}\sum_y(-1)^{a\cdot y}V_y\) for this list are the orthogonal
joint spectral projections \(Q_a\). Off-diagonal outcome blocks
vanish after the physical trace since \(Q_aQ_b=0\) for \(a\ne b\).
The distance of the marginal from uniform times the side marginal is
\[
 \sum_a\|\Tr_D(Q_aJ)-2^{-\tau}J_E\|_1
 =\E_a\|\Tr_D((2^\tau Q_a-I)J)\|_1 .
\]
This is exactly the quantity in~\eqref{eq:measure} for fixed \(U\).
The successful seeds contribute at most \(E_0\) with their original
weights. On rank failure the distance is at most two by the mass bound.
Using \(g\le n,\ L\le n+1,\ d\ge128v,\ v\ge32w\), the total
mean distance is at most \(E_0+2E_0\le3n\sqrt{2+2(n+1)}\,2^{-v}\le\delta\).
The grid uses \(2^{L-1}<2d/v\) monomials. All selections are
deterministic polynomial-time operations on the sampled bits.
\end{proof}

\section{One row bound for both decoding paths}\label{sec:repair}

Each step needs one row bound on the direct sum of both paths.
Use \(a_0=2^{-v/4}\), \(\delta=a_0^2\), and the augmented norms
\[
 \bn_+(z)^2=\norm z^2+\bn(z)^2,\qquad
 \cn_+(z)^2=\norm z^2+\cn(z)^2 .
\]
A two-valued coordinate records which challenge message we follow.
Both paths use the same Clifford and the same mask at each step.
The outcome on each path is its message substring added to this
mask modulo two. Let \(W\) be the block diagonal sum of the two
maps~\eqref{eq:bra}, denoted \(W_0,W_1\).
The outcomes are individually uniform, possibly identical, and
\(\E W^*W=I\). Write \(\Sigma=\diag(I,-I)\) for the
sign on the path coordinate in either dimension. Throughout a step
\(p,q\) are vectors on \emph{both paths together}. A row in~\eqref{eq:row} has one
input and one row bound over all the coordinates of both paths.

A separate repair on each path could lose a factor of two in
squared row cost. For example, let the algebra consist of scalars
on \(\CC^2\) and let \(p_0,p_1\) be orthonormal. Each has cost one
as a single coordinate. Stacking them with weights \(1/\sqrt2\)
as columns gives a matrix \(Z\). A scalar row representation gives
\(Z=\Xi X^\tp\), where \(\Xi\) has the input vectors as columns and
\(\norm X_{\rm F}\le1\). Then
\(\sqrt2=\norm Z_1\le\norm\Xi_{\rm F}\), with equality for
\(\Xi=I,\ X=I/\sqrt2\) in the indicated basis. We will duplicate
the \emph{same} initial vector isometrically and keep a single bound.

\subsection{The one-step estimates}

The following consequence of~\eqref{eq:measure} will be used repeatedly. Suppose
\(\|y\|\le1,\ \cn(y)\le 2^{d/8}\). For either \(L_0=I\) or \(\Sigma\) and
any outcome-dependent contraction \(B\in\B\),
\begin{equation}\label{eq:testone}
 \E|\langle Wy,L_0 B Wy\rangle-\langle y,L_0 B y\rangle|
       \le 2\delta .
\end{equation}
Restricting to one path contracts \(\cn\), so the dominating
functional in~\eqref{eq:normal} has mass at most \(2^{d/4}\).
Dividing by this number and filling to a normal state lets us
apply~\eqref{eq:measure} to each path separately and add the
two bounds. Interchanging \(\bn,\cn\) gives the estimate for
tests in \(\C\).
\paragraph{Cost of a positive majorant.}
For a positive bounded functional \(\theta\) on a unital \(C^*\)-algebra
and \(H=H^*\), we have
\begin{equation}\label{eq:framehb}
 g(H):=\inf_{D'\ge0,\ D'\ge H}\theta(D')
                   =\max_{0\le\psi\le\theta}\psi(H).
\end{equation}
The infimum is sublinear on the real self-adjoint part, at most
\(\|\theta\|\|H\|\), with \(g(T)=\theta(T)\) and \(g(-T)=0\) for \(T\ge0\).
A Hahn--Banach supporting functional at \(H\) thus extends complex
linearly to \(0\le\psi\le\theta\). Conversely every such \(\psi\)
has \(\psi(H)\le\theta(D')\) for each feasible \(D'\).
If \(\theta(a)=\ip\eta{a\eta}\), the form \(\psi(a^*b)\) on \(a\eta,b\eta\)
is represented on the closed cyclic subspace by \(0\le Z\le I\).
The identity \(\psi((c^*a)^*b)=\psi(a^*cb)\) gives commutation.
Extend by zero on the reducing complement to get \(\psi(a)=\ip\eta{aZ\eta}\)
on the whole space, also for a nonseparating vector.
\begin{lemma}[Row repair]\label{lem:repair}
There are vectors \(p^+,q^+\) determined by
the step and the respective input, independent of future steps, with
\begin{equation}\label{eq:repair}
 \begin{aligned}
 \bn(p^+)&\le \bn(p)+2\delta \bn_+(p),&
 \E\|p^+-Wp\|^2&\le 5\delta \bn_+(p)^2,\\
 \cn(q^+)&\le \cn(q)+2\delta \cn_+(q),&
 \E\|q^+-Wq\|^2&\le 5\delta \cn_+(q)^2 .
 \end{aligned}
\end{equation}
For any contractions \(B\in\B,C\in\C\), allowed to
depend on the outcomes and the seed, and \(L_0=I,\Sigma\), one has
\begin{equation}\label{eq:tests}
 \begin{aligned}
 \E|\langle Wp,L_0 CWp\rangle-\langle p,L_0 Cp\rangle|&\le2\delta \bn_+(p)^2,\\
 \E|\langle Wq,L_0 BWq\rangle-\langle q,L_0 Bq\rangle|&\le2\delta \cn_+(q)^2,\\
 \E|\langle Wq,L_0 D_1 Wp\rangle-\langle q,L_0 D_1p\rangle|
    &\le 10\delta \bn_+(p)\cn_+(q)\quad(D_1=B\ \text{or}\ C).
 \end{aligned}
\end{equation}
For each fixed choice of test algebra, the supremum over its unit
ball can be taken inside the expectation, since the key space is finite.
\end{lemma}
\begin{proof}
The first two inequalities of~\eqref{eq:tests} follow by rescaling
\eqref{eq:testone}. For the remaining estimates we normalize
each nonzero \(\bn_+(p),\cn_+(q)\) to one. Zero inputs have zero repairs.

\smallskip
\noindent\emph{A cutoff before measurement.}
The mixed test requires control in the opposite row norm. With
\(R=2^{2\tau}\), we project \(p\) in Hilbert norm onto the closed
convex ball \(\cn\le R\) and write \(p=z+z'\), with \(z\) the
projection. Then
\begin{equation}\label{eq:cutoff}
 \|z\|\le1,\qquad \cn(z)\le R,\qquad
           R \bn(z')=\re\langle z',z\rangle\le1/2 .
\end{equation}
Indeed \(z\) maximizes the real pairing with the residual over the
ball, and expanding \(\|p\|^2\) proves the bounds. In particular
\(\bn(z)\le \bn(p)+1/(2R)\).

For the \(B\) cross term in~\eqref{eq:tests}, we can now
apply~\eqref{eq:testone} to the vectors
\(z+\ii^j q\), \(0\le j<4\), divided by two. Their \(\cn\)-norms are
at most \((R+1)/2\), whose square is at most \(2^{d/4}\).
By~\eqref{eq:normal}, polarization bounds the contribution involving \(z\) by
\(8\delta\), including for non-Hermitian \(B\). For \(z'\), duality
and~\eqref{eq:cutoff} bound the change by
\((\|W\|^2+1)\cn(q)\bn(z')\le(2^\tau+1)/(2R)\le\delta\),
since \(\tau\ge v\). Interchanging the vectors and algebras and
taking the adjoint gives the estimate for \(C\), completing
the proof of~\eqref{eq:tests}.

\smallskip
\noindent\emph{An allowance on the actual vector.}
Apply~\eqref{eq:jointinput} to an attaining representation of \(z\)
with \(c=2^{-v}\). Retain \(X,\xi\) for the adjusted rows and input, so
\begin{equation}\label{eq:regular}
 \sum X_iX_i^*\le I,\quad \sum X_i^*X_i\le 2^v I,\quad
              \|\xi\|^2=\bn(z)^2+2^{-v}\|z\|^2 .
\end{equation}
Write \(Z=WX\), with \(D_X\) the fluctuation~\eqref{eq:jointgram}
on both paths.
For \(\rho(D)=\langle z,D z\rangle\) on \(\B\), we claim
\begin{equation}\label{eq:allowance}
 \E\inf\{\rho(S):S\in\B,\ S\ge0,\ S\ge D_X\}
       \le2\delta .
\end{equation}
By~\eqref{eq:framehb} this infimum is the maximum of
\(\phi(D_X)=\ip z{E D_X z}\) over \(0\le E\le I\) in the commutant
\(\mathcal D\) of the diagonal representation of \(\B\).

We amplify \(X_i\) diagonally over the coordinates of \(z\).
For each path \(j\), the vector with entries \(X_i^* z\) for
\(i\) on that path, retaining \emph{all} of \(z\) inside each
entry, defines a functional \(\Psi_j\) on
\(M_D\bar\otimes\mathcal D\), where \(\mathcal D\) acts identically
on each of the \(e\) auxiliary copies. Its mass is at most one by
\eqref{eq:regular}. For \(E_i\in\mathcal D\),
\[
 \left\|\sum_i E_i X_i^* z\right\|^2
       \le 2^v\sum_i\|E_i z\|^2 ,
\]
by moving \(E_i\) past the entries and using the column bound of
\eqref{eq:regular}. Since \(v\le d/4\), \eqref{eq:measure} applies with the vector functional of \(z\) on
\(\mathcal D\), filled to mass one. Now
\[
 \phi(D_X)=\sum_{j=0,1}
    \Psi_j\big((W_j^*W_j-I)^{\tp}\otimes E\big).
\]
For each fixed Clifford, transposition merely permutes the outcomes
of these joint Pauli projections, since every generator transposes
to itself up to sign. The failure choice has this property too.
Consequently~\eqref{eq:measure} for the transposed test proves~\eqref{eq:allowance}.

Since the outcome space is finite, we can select \(S_W\) at
each outcome with cost within \(\delta\) of the corresponding
infimum in~\eqref{eq:allowance}. With
\(T_W=(I+S_W)^{-1/2}\) the rows \(T_W Z_a\) have total row square at
most \(I\). Scalar functional calculus gives \(H_W=(I-T_W)^2\le I\)
and \(H_W\le S_W\), so
\[
 \E\|(I-T_W)Wz\|^2
   =\E\langle Wz,H_W Wz\rangle
   \le\E\rho(H_W)+2\delta\le5\delta .
\]
Here we use the cutoff on the \emph{other side}. The bound
\(\cn(z)\le R\) allows us to apply~\eqref{eq:testone}
against \(\B\) with this outcome-dependent test. We set
\(p^+=T_W Wz+Wz'\). Its \(\bn\)-norm is bounded by
\[
                \bn(p)+(1+2^{\tau/2})/(2R)+2^{-v/2}\le \bn(p)+2\delta .
\]
This gives~\eqref{eq:repair}, with the other assertion by exchange. The repair
is an analysis of vectors and is never performed by the encoder.
\end{proof}

\subsection{Accumulation of the errors}\label{sec:carry}

For a unit test vector in~\eqref{eq:paths}, we first form the
aligned split \(p_{\rm in},q_{\rm in}\) of~\eqref{eq:align}.
We apply the scalar isometry \(z\mapsto (z,z)/\sqrt2\) to each
piece \emph{before any measurement}. Both row norms are preserved,
since the adjoint is also a contraction. In particular, the two
paths agree initially and all signed tests~\eqref{eq:tests}
vanish. Successive applications of~\eqref{eq:repair} to the paired
vectors give \(p,q\) when we reach the last block.
Write \(p^\circ,q^\circ\) for the corresponding unrepaired products of
the block diagonal \(W\)'s on the same initial vectors. In particular
the two components already include the factor \(1/\sqrt2\).
This initial duplication is just the two summands in the score~\eqref{eq:paths}.

\begin{propagation}
Set \(\theta=n a_0\), so \(1000\theta\le2^{-s}\) by the choice of \(v\).
Average over prefix keys only. For the above duplication and the repairs
of Lemma~\ref{lem:repair} depending only on past and current steps,
both augmented norms have mean square at most four throughout. At the
last block, including an empty prefix, we have
\begin{equation}\label{eq:carry}
 \E\bn(p)^2,\ \E\cn(q)^2\le h^2+32n\delta,\qquad
 \|p-p^\circ\|_{\rms},\ \|q-q^\circ\|_{\rms}\le5\theta ,
\end{equation}
where \(\|\cdot\|_{\rms}=(\E\|\cdot\|^2)^{1/2}\).
Write \(\B_1,\C_1\) for the respective unit balls.
We have
\begin{equation}\label{eq:signed}
 \begin{split}
 \E\sup_{C\in\C_1}|\langle p,\Sigma Cp\rangle|&\le100\theta,\\
 \E\sup_{B\in\B_1}|\langle q,\Sigma Bq\rangle|&\le100\theta,\\
 \E\sup_{D_1\in\B_1\cup\C_1}
                  |\langle q,\Sigma D_1p\rangle|&\le100\theta,\\
 \E|\langle q,p\rangle-h^2|&\le100\theta .
 \end{split}
\end{equation}
The common test may be selected after the last key is known. The
defect in~\eqref{eq:defect} satisfies
\begin{equation}\label{eq:drift}
 \E\Delta^2\le 300\theta .
\end{equation}
\end{propagation}
\begin{proof}
Conditional on the past, \eqref{eq:repair} gives
\[
 \begin{aligned}
 (\E\|p^+\|^2)^{1/2}&\le\|p\|+3a_0\bn_+(p),&
 \E\bn(p^+)^2&\le\bn(p)^2+8\delta \bn_+(p)^2,\\
 \E \bn_+(p^+)^2&\le(1+24a_0)\bn_+(p)^2 .
 \end{aligned}
\]
The exchanged estimates hold for \(q\). Each initial squared augmented
norm is at most one by~\eqref{eq:align}. Iterating at most \(n\) times
gives the bound \(\exp(24\theta)\le4\). Thus the squared row costs
increase by at most \(32\delta\) per step in expectation.
A past error propagated by fresh \(W\) preserves its rms norm because
\(\E[W^*W\mid\text{past}]=I\). Each repair adds at most \(\sqrt{20}a_0\),
proving~\eqref{eq:carry}.
For~\eqref{eq:signed}, in either algebra the unrepaired step in~\eqref{eq:tests} costs at most
\(40\delta\) in mean by Cauchy--Schwarz. Even summing over both
algebras costs at most \(80\delta\). Changing the two vectors to the
repairs costs at most \(20a_0\) using rms error at most \(5a_0\)
and rms vector norms at most two, uniformly over both algebras.
For each realized key we telescope with the same test at every
step, taking \(L_0=\Sigma\) in the first three cases and the identity
test in the last. The one-step estimates bound the supremum inside
the expectation. We may therefore select this common test after
learning the last key, even though each repair uses only information
available at its own step.
Finally~\eqref{eq:defect}, \eqref{eq:carry} and~\eqref{eq:signed}
give \(\E\Delta^2\le64n\delta+200\theta\le300\theta\).
\end{proof}

\section{The terminal moment and joint success}\label{sec:score}

The last substrings may coincide. We normalize both paths together
using~\eqref{eq:terminal}. Write
\(d=d_*,\ D=2^d,\ \lambda=2^{-s/2},\ \beta=\lambda^2=1/r\).
Both paths use the same hash \(L\) and the same phases
\((\theta_i)_i\). For this section, on their direct sum put
\[
 R=\diag(R_0,R_1),\quad \Ft=R-I,\quad W=R^{1/2}.
\]
Write \(\E_*\) for the fresh last-key expectation, conditioning
on all previous steps. The entries of \(\Ft_j=R_j-I\) have mean zero.
For \(G=\Ft\) or \(\Sigma\Ft\) and scalar arrays \(z_{ab}\),
\begin{equation}\label{eq:localcov}
 \E_*\left|\sum_{ab}G_{ab}z_{ab}\right|^2
       \le 2\beta\sum_{ab}|z_{ab}|^2 .
\end{equation}
Indeed within a path the phase average with conjugation requires the
same ordered pair of distinct coordinates. Its hash test has probability
\(\beta\) if the prefixes differ and zero otherwise. Between paths
we use the squared triangle inequality, which accounts for the
factor two without any independence assumption.
Fix \(y,z\) given the past. For a contraction \(B'\in\B\) that may depend
on the last key, the pairing after~\eqref{eq:adj} on an attaining row gives
\begin{equation}\label{eq:dualtest}
 \big|\E_*\langle y,G B' z\rangle\big|
                  \le\sqrt2\,\lambda\, \cn(y)\|z\| .
\end{equation}
For a test in \(\C\) replace \(\cn(y)\) by \(\bn(y)\).
Adjoints put the row cost on the ket since \(G\) is Hermitian.

\subsection{Triangles across two paths}\label{sec:triangles}

Weighting the squared error by the terminal block introduces a
third copy of the key-dependent matrix. That copy may come from
either path. Let \(X_i^j\) be arbitrary rows in one receiver algebra,
indexed by coordinate \(i\) on path \(j\), and suppose
\[
 \sum_{j,i}X_i^j(X_i^j)^*\le I,\qquad
 V=\sum_j V_j\le uI,\qquad V_j=\sum_i(X_i^j)^*X_i^j .
\]
Form \(Z=WX\). By~\eqref{eq:jointgram} the total fluctuation is
\(D_X=D_0+D_1\), where \(D_j=\sum_{a,b}\Ft_j(b,a)X_a^j(X_b^j)^*\).

\begin{lemma}[Weighted third moment]\label{lem:triangle}
For these rows, the ordinary and weighted second moments of
the row fluctuation satisfy
\begin{equation}\label{eq:rowvar}
 \E_* D_X^2\le 2\beta\sum_{j,i} X_i^j V (X_i^j)^*
                 \le 2\beta u I,\qquad
 \E_*D_j^2\le\beta u I .
\end{equation}
\begin{equation}\label{eq:triangles}
 \E_*\sum_{h,i} (Z_i^h)^*D_X^2 Z_i^h
           \ \le\ 4\big[\beta u+\beta^2(4u^2+u)\big] V .
\end{equation}
\end{lemma}
\begin{proof}
Apply~\eqref{eq:jointsecond} with~\eqref{eq:localcov} on both paths,
and with constant \(\beta\) on one path. Since \(V_j\le V\), this
gives~\eqref{eq:rowvar}.

For the weighted moment~\eqref{eq:triangles}, the inequality
\(D_X^2\le2(D_0^2+D_1^2)\) lets us fix an outside path \(h\)
and an inside path \(j\). For these rows alone we abbreviate
\(A_i=X_i^h\), \(B_i=X_i^j\). The outside coefficient from
\(W^*W\) is \(R_h(i,k)\). Its identity part costs \(\beta u V_h\)
by~\eqref{eq:rowvar}. In the centered part the coefficient of
\[
                    A_i^* B_a B_b^* B_c B_e^* A_k
\]
is \(\E_* \Ft_h(i,k) \Ft_j(b,a) \Ft_j(e,c)\).
Each directed edge has two distinct endpoints because the diagonal
of \(\Ft_j\) vanishes on either path.
Fourth-root averaging forces equal in- and out-degree at every
vertex since the difference is between \(-3\) and \(3\).
The three edges therefore form a directed triangle on \(i,k,l\).
Their three prefixes must be pairwise distinct because a nonzero
entry between distinct coordinates with equal prefixes would require
\(L(0)\ne0\). Two independent
hash conditions imply the third, so the coefficient is
\(\beta^2 s_i s_k\), where \(s_i=(-1)^{i_1\cdot(x_h+x_j)}\).
This reasoning also covers \(x_h=x_j\).

Apply~\eqref{eq:jointorders} with these signs and outside column
square \(V_h\). The two orders cost \(4u^2 V_h\) and \(u V_h\)
before multiplication by \(\beta^2\). Summing first over the two
inside paths and then over \(h\) gives~\eqref{eq:triangles}, since
\(\sum_h V_h=V\). The factor four comes from the two inside paths
and the initial square inequality.
\end{proof}

\subsection{A common normalization}

Conditional on the prefix, choose attaining rows \(p_i=X_i\xi\)
and \(q_i=Y_i\zeta\) on the direct sum. Adjust both by~\eqref{eq:jointinput}
with \(c=\lambda\), denoting the adjusted inputs by \(\xi_0,\zeta_0\).
The column cap is \(1/\lambda\), with
\begin{equation}\label{eq:inputs}
 a^2:=\|\xi_0\|^2=\bn(p)^2+\lambda\|p\|^2,\qquad
       b_*^2:=\|\zeta_0\|^2=\cn(q)^2+\lambda\|q\|^2 .
\end{equation}
Write \(D_X,D_Y\) for the fluctuations of \(\widehat X,\widehat Y\).
In~\eqref{eq:oppositetool} take \(\gamma=2\lambda^2,\ u=1/\lambda\),
\(d_{\rm arr}\le\Delta\) by~\eqref{eq:defect} and
\(\|\zeta_0-\zeta\|\le\sqrt\lambda\|q\|\). This yields
\begin{equation}\label{eq:oppositepaired}
 (\E_*\|D_X\zeta_0\|^2)^{1/2}
 \le \sqrt2\,\lambda(\|p\|+\|q\|)+\sqrt{2\lambda}\,\Delta .
\end{equation}
Exchanging both rows and inputs gives the same bound on \(D_Y\xi_0\).

Let \(x=Wp,\ y=Wq\). For the positive part \((D_X)_+\), set
\[
 \begin{aligned}
 U_X&=(I+(D_X)_+)^{1/2}-I,& H_X&=I-(I+U_X)^{-1},\\
 g&=(I+U_X)^{-1}x,& e&=x-g=U_Xg=H_Xx .
 \end{aligned}
\]
The corresponding construction for \(Y\) gives
\(f_0=(I+U_Y)^{-1}y\) and \(e'=y-f_0\).
The rows of \(W\widehat X\) have total row square
at most \(I+(D_X)_+\), so \(\bn(g)\le a\) on the fixed input
\(\xi_0\). Similarly \(\cn(f_0)\le b_*\) on \(\zeta_0\).
In particular \(\cn(U_X f_0)\le\|U_X\zeta_0\|\) by commutation.
Both \(U_X,H_X\) are functions of \(D_X\) bounded between zero
and \(|D_X|/2\), and \(H_X\) is a contraction.

With \(u=1/\lambda\), write \(Z=W\widehat X\).
Since \(4H_X^2\le D_X^2\), we have
\(4\|e\|^2\le\sum_i\|D_XZ_i\xi_0\|^2\), where \(i\) includes the
path. Lemma~\ref{lem:triangle} therefore yields
\begin{equation}\label{eq:pairedres}
 \E_*\|e\|^2\le(\lambda+4\lambda^2+\lambda^3)\|p\|^2
                  \le6\lambda\|p\|^2 .
\end{equation}
Here the column square of \(\widehat X\) has quadratic form
\(\|p\|^2\) on \(\xi_0\). The same proof gives
\(\E_*\|e'\|^2\le6\lambda\|q\|^2\).

For the rest of the proof let \(\E\) include all keys.
Putting \(E=\|e\|_{\rms}, E'=\|e'\|_{\rms}\), we deduce
from~\eqref{eq:carry}, \eqref{eq:drift} and~\eqref{eq:inputs}--\eqref{eq:pairedres} that
\begin{equation}\label{eq:finalcost}
 \begin{gathered}
 \E(a^2+b_*^2)/2\le h^2+5\lambda,\qquad
 \|a\|_{\rms},\ \|b_*\|_{\rms}\le 3,\\
 E^2,\ (E')^2\le24\lambda,\\
 \|U_X\zeta_0\|_{\rms},\ \|U_Y\xi_0\|_{\rms}\le5\lambda .
\end{gathered}
\end{equation}
The last line follows from \(U_X\le |D_X|/2\) by commuting
functional calculus, since the rms norm of \(\|p\|+\|q\|\)
is at most four and \(\E\Delta^2\le300\theta\le\lambda\).

\subsection{The score on the two paths}

\begin{proof}[Conclusion of Theorem~\ref{thm:successive}]
We first identify the score before any of the row repairs.
For the actual observations \(B=B_k,\ C=C_k\), let
\[
              \mathcal A=\Sigma(B+C)+BC-I .
\]
This operator has norm at most four. The quadratic form of the
operator in~\eqref{eq:paths} at the initial unit vector is exactly
\begin{equation}\label{eq:score}
 \E\langle W(p^\circ+q^\circ),\mathcal A W(p^\circ+q^\circ)\rangle .
\end{equation}
Indeed path \(j\) compresses by the masked computational bras in
decoding order with conjugated unitaries. Each bra has scaling
\(2^{\tau/2}\) and the remaining square is~\eqref{eq:terminal}. The product of all
squared scalings including that last projection is \(2^m\). The
path weights \(1/2\) are the squared amplitudes of the initial
duplication. This verifies~\eqref{eq:score} even for two paths that coincide
on some steps.

The rms norm of \(W(p^\circ+q^\circ)\) is one. Since
\(\E_* W^*W=I\), \eqref{eq:carry} changes it by a vector of rms norm
at most \(10\theta\) on replacing the two inputs by \(p,q\).
Thus~\eqref{eq:score} differs from
\(\Gamma=\E\langle x+y,\mathcal A(x+y)\rangle\) by at most
\(40\theta(2+10\theta)\le100\theta\).

Apply~\eqref{eq:pairedsplit} with the path sign \(\Sigma\).
In the first term \(W\Sigma W=\Sigma+\Sigma\Ft\). The contribution of \(\Sigma\) is at
most \(400\theta\) in absolute value by~\eqref{eq:signed}, using adjoints for
reversed pairings. The \(\Sigma\Ft\) part costs at most
\(\sqrt2\,\lambda\,\E[(\bn(p)+\cn(q))\|p+q\|]\)
by~\eqref{eq:dualtest} with adjoints. Each of \(\bn(p),\cn(q),\|p\|,\|q\|\) has root mean
square at most two. Thus the two bounds sum to at most
\(400\theta+16\sqrt2\,\lambda\le25\lambda\).
Also \(|\E\langle y,x\rangle-h^2|\le100\theta\) by~\eqref{eq:signed}
and \(\E_* R=I\).

Use~\eqref{eq:residual} with \(f=f_0\).
The main pairing costs at most \(a b_*\) by duality on \(Cf_0,Bg\),
hence \(h^2+5\lambda\) in mean. The crossed error costs \(EE'\le24\lambda\)
and each disagreement costs at most \(48\lambda\) after absorption.
For the two remaining parts of the \(e\) term,
\begin{itemize}
\item In \(I-\Sigma C\), writing \(y=f_0+e'\) and \(e=U_Xg\)
  allows us to move \(U_X\) past \(I-\Sigma C\) to the first vector.
  The mean absolute cost is bounded by
  \(2EE'+2\E[a\|U_X\zeta_0\|]\le78\lambda\)
  by duality and~\eqref{eq:finalcost}.
\item In \(\Sigma B\), the representation \(e=H_Xx\) gives
  \begin{equation}\label{eq:common}
 \E\langle y,\Sigma B e\rangle
      =\E\langle q,\Sigma\Ft B H_X p\rangle
           +\E\langle q,\Sigma B H_X p\rangle .
\end{equation}
  The first term has modulus at most
  \(\sqrt2\,\lambda\,\E[\cn(q)\|p\|]\) by~\eqref{eq:dualtest}.
  The second costs at most \(100\theta\) by~\eqref{eq:signed} because
  \(BH_X\) is one contraction in \(\B\) on \emph{both}
  paths. It is allowed to depend on the entire key. In particular
  the two costs total at most \(7\lambda\). This is where the
  common input and common normalization matter.
\end{itemize}
For \(e'\), use \(x=g+e,\ e'=U_Y f_0\) in \(I-\Sigma B\) and the common
\(CH_Y\in\C\) in \(\Sigma C\). The costs are
\(2EE'+2\E[b_*\|U_Y\xi_0\|]\le78\lambda\) and
\(\sqrt2\lambda\E[\bn(p)\|q\|]+100\theta\le7\lambda\).
The two copies of \(h^2\) cancel.
We obtain
\[
 \Gamma/2\le [25+1+5+24+2(78+7+48)]\lambda=321\lambda .
\]

By~\eqref{eq:score}, every unit vector thus has score at most
\(642\lambda+100\theta\). Dividing by four in~\eqref{eq:game}
and using \(1000\theta\le\lambda^2\) gives~\eqref{eq:high}.
All estimates hold in the given representation.
\end{proof}

The cancellation in~\eqref{eq:common} requires a common \(BH_X\).
Even identical paths, which cancel for every common test, give signed
expectation one on a duplicated unit vector if tested separately with
\(I\) and \(-I\). This is why the row normalization takes place on
the direct sum.

\section{Necessary key support and redundancy}\label{sec:converse}

The successive measurements give a distinguishing bound in
terms of the redundancy. To see what perfect correctness alone
forces, we allow the splitter to make a single measurement and
give every receiver the same classical record. The resulting
necessary condition yields both lower bounds in
Theorem~\ref{thm:lower}.

We impose no other assumption on the encoder. In particular the
states may have unequal ranks, the key need not be uniform, and
there need be no common average ciphertext. Write \(K\) for the
number of positive key probabilities.

For distinct \(x,y\), let \(D_k=\rho_{kx}-\rho_{ky}\).
For any finite positive operator-valued measure (POVM) \((E_i)\) the record of its outcome can be shared by
all the receivers, already in \(C_q\). Conditional on the key, the optimal
common answer is a binary decision between the two outcome laws.
Their total variation distance therefore gives
\begin{equation}\label{eq:record}
 \sum_{i,k}\mu_k\abs{\Tr(E_iD_k)}\le4\eps .
\end{equation}
In particular the two effects \((I\pm H)/2\) give
\begin{equation}\label{eq:binary}
 \sum_k\mu_k\abs{\Tr(H D_k)}\le4\eps\quad(-I\le H\le I),\qquad
 \norm{\bar\rho_x-\bar\rho_y}_1\le4\eps .
\end{equation}
The second conclusion follows by trace-norm duality. It will let us
average over pairs even though our operators depend on the pair.

\subsection{From one contraction to a family}

For the fixed pair define
\[
 \mathcal L=\sup\left\{\sum_k\mu_k\Tr(Z_kD_k):
          Z_k=Z_k^*,\quad\sum_k Z_k^2\le I\right\}.
\]
In~\eqref{eq:binary} one contraction must serve all keys.
In \(\mathcal L\) the contraction may vary with the key, subject
to the common square bound. To pass from the former estimate to
the latter with a dimension-free constant, we use a self-adjoint
form of noncommutative Khintchine truncation. The proof follows
the Rademacher argument of Haagerup and
Musat~\cite[Proposition~2.12 and Lemmas 2.13--2.14]{HM}.
We include the estimate to track the constant for the key count.

\begin{lemma}\label{lem:clip}
For every distinct pair, \(\mathcal L\le4\eps/(1-\sqrt3/4)\).
\end{lemma}
\begin{proof}
Random signs combine the family into one operator, which we
will clip to a contraction. For an admissible family and
independent fair signs \(e_k\), let
\(H_e=\sum_k e_kZ_k\) and \(V=\sum_k Z_k^2\). In the fourth moment,
the three pairings count each fourth power three times, giving
\[
 \E H_e^4=V^2+\sum_i Z_i V Z_i+
          \sum_{i,j}(Z_i Z_j)^2-2\sum_i Z_i^4\le3I .
\]
Indeed \(D^2+(D^*)^2\le DD^*+D^*D\) for \(D=Z_i Z_j\), so the
crossing sum is at most \(\sum_i Z_i V Z_i\).

Let \(C_e\) be the spectral clipping of \(H_e\) to \([-1,1]\), and set
\(R_k=\E e_k(H_e-C_e)\). Applying Bessel's inequality to each vector
and using \((|v|-1)_+^2\le v^4/16\) gives
\[
 \sum_k R_k^2\le\E(H_e-C_e)^2\le\tfrac1{16}\E H_e^4\le3I/16 .
\]
In \(Z_k=\E e_k C_e+R_k\), the first part contributes at most
\(4\eps\) by~\eqref{eq:binary}. The second contributes at most
\((\sqrt3/4)\mathcal L\) by rescaling. Taking the supremum proves
\(\mathcal L\le4\eps+(\sqrt3/4)\mathcal L\).
\end{proof}

\subsection{Counting keys without a secrecy hypothesis}

Here \(K\) counts distinct positive-probability keys, regardless
of sampler multiplicity. The argument uses only correctness
and~\eqref{eq:binary}.

Let \(Q_{kx}\) now be the support projection of \(\rho_{kx}\), of
arbitrary rank. For a pair \(x,y\) write
\[
 E_k=Q_{kx}+Q_{ky},\qquad J_k=Q_{kx}-Q_{ky},\qquad
 u=\frac{M}{16K},\qquad R_*=\left(I+u\sum_k E_k\right)^{-1/2}.
\]
The unweighted sum in \(R_*\) counts keys. The probabilities remain
in \(\mathcal L\). Correctness gives \(J_k^2=E_k\), so
\(Z_k=\sqrt u\,R_* J_k R_*\) satisfies
\[
 \sum_k Z_k^2\le uR_*\Big(\sum_k E_k\Big)R_*\le I .
\]
The point of this normalization is that the loss on the two states
can be estimated by the same positive contraction \(h=I-R_*\).
If \(\rho\) is supported on the \(+1\) eigenspace of a self-adjoint
contraction \(J\), expansion gives
\[
 \Tr(\rho R_*JR_*)\ge1-2\Tr(\rho h)-\Tr(\rho h^2)
                   \ge1-3\Tr(\rho h).
\]
Applying this to \(J_k\) and \(-J_k\) on their respective supports
gives, for each pair,
\begin{equation}\label{eq:lowerL}
 \mathcal L\ge\sqrt u\left[2-3\Tr((\bar\rho_x+\bar\rho_y)h)\right].
\end{equation}

The contraction depends on the pair, so before averaging we
compare both states with the same reference
\(\sigma=M^{-1}\sum_x\bar\rho_x\). By~\eqref{eq:binary},
replacing \(\bar\rho_x\) or \(\bar\rho_y\) by \(\sigma\) in the trace
costs at most \(2\eps\). The factor \(1/2\) uses trace zero of the
difference and \(0\le h\le I\). On averaging over distinct ordered
pairs, orthogonality gives \(\E_{x,y}E_k\le2I/M\). Since
\(h\le (u/2)\sum_k E_k\) by scalar functional calculus, some pair
satisfies
\[
 \Tr((\bar\rho_x+\bar\rho_y)h)\le 2uK/M+4\eps=1/8+4\eps .
\]

For \(\eps\le1/32\), the bracket in~\eqref{eq:lowerL} is at least
\(5/4\) for that pair. Lemma~\ref{lem:clip} gives
\[
 \frac54\sqrt{\frac M{16K}}\le\frac{4\eps}{1-\sqrt3/4},
 \qquad K\ge\frac{25(1-\sqrt3/4)^2}{4096}\frac M{\eps^2}
              \ge\frac M{512\eps^2}.
\]
The last inequality follows from \(347^2>3\cdot200^2\).
Thus \(\ell\ge m+2\log_2(1/\eps)-9\) for fair-bit sampling.
This is a bound on log support. A nonuniform law may have smaller
Shannon entropy.

\subsection{Why the redundancy sets the exponent}

For the relation to classical records see Broadbent, Culf and
Rochette~\cite{BCR25}. We retain the ratio \(N/M\) by averaging
ranks over distinct pairs.

The constant comes from the uniform or projective four-design
measurement inequality of Matthews, Wehner and Winter
\cite[equation~(15) and Lemma~11]{MWW}, following Ambainis and
Emerson~\cite[Theorem~4 and \S5]{AE}. Its lower bound \(\norm{D_k}_2/3\) on the
measurement norm, with \(\norm{\cdot}_2\) the Hilbert--Schmidt norm,
gives \(\sqrt2/12\) after the factor \(1/4\) in~\eqref{eq:record}
and the rank estimate below. We include the short Gaussian proof.

Averaging~\eqref{eq:record} over orthonormal bases gives
\[
 4\eps\ge\sum_k\mu_k N\E_v\abs{v^*D_k v}
        =\sum_k\mu_k\E_g\abs{g^*D_k g},
\]
where \(v\) is a uniform unit vector and \(g\) is standard complex
Gaussian. The equality uses radial independence and \(\E\norm g^2=N\).
For fixed \(k\), diagonalizing \(D_k\) writes \(X=g^*D_k g\)
as a sum of its eigenvalues times independent centered exponential
variables of variance one, since \(\Tr D_k=0\). Their fourth central
moment is nine. Thus for \(v_2=\Tr D_k^2\),
\[
 \E X^2=v_2,\qquad \E X^4=3v_2^2+6\Tr D_k^4\le9v_2^2,\qquad
 \E|X|\ge\frac{(\E X^2)^{3/2}}{(\E X^4)^{1/2}}\ge\frac{\sqrt{v_2}}3 .
\]
The penultimate inequality is H\"older's inequality. If
\(d_{kx}=\rank\rho_{kx}\), orthogonality and trace one give
\[
 v_2\ge 1/d_{kx}+1/d_{ky}\ge 4/(d_{kx}+d_{ky}) .
\]
Since the preceding bound holds for each pair, we may now average
over distinct pairs and keys. The average of \(d_{kx}+d_{ky}\)
is at most \(2N/M=2r\). Jensen's inequality gives
\(4\eps\ge 2/(3\sqrt{2r})\), proving the remaining lower bound
in~\eqref{eq:lower}. The record inequality held for every \(t\), so
the same is true of both conclusions.

\section{Global second moments and their key cost}\label{sec:cost}

The converse bounds apply to every correct encoder. For the finite
key lengths in Theorems~\ref{thm:main} and~\ref{thm:quadric}
we return to the rank-\(r\) blocks~\eqref{eq:blocks} with \(\E P=I\).
Where Theorem~\ref{thm:successive} uses fresh randomness on
shrinking registers, these constructions rely on a single
comparison on the original register.

How much randomness does that comparison require? We consider
two sufficient conditions and bound the key support required by
each. These additional lower bounds concern the conditions
themselves.

For \(G=A,F\), the scalar condition with constant \(\gamma\) is
\begin{equation}\label{eq:cov}
 \E_k\left|\sum_{i,j}(G_k)_{ij}z_{ij}\right|^2
          \le\gamma\sum_{i,j}|z_{ij}|^2\qquad (z\in M_N(\CC)).
\end{equation}
At \(\gamma=2/r\) this costs exactly \(2n-1\) fair bits when \(A\)
is centered (Proposition~\ref{prop:atom}).

To describe the weaker test, regard \(M_N(\CC)\) as a Hilbert space
with inner product \(\Tr X^*Y\). Write \(\ket{X}\langle X\rvert\)
for the rank-one map \(Y\mapsto X\Tr(X^*Y)\), and put
\[
 J_G=\E\ket{G_k}\langle G_k\rvert,\qquad
 \Pi(X)=\frac{\Tr X}{N}I .
\]
We say that \(G\) admits a \emph{positive comparison} with parameter
\(\lambda>0\) if there are Hermitian matrices \(H_i\), with weights
absorbed, such that
\begin{equation}\tag{A}\label{eq:axiom}
 J_G\preceq J_H:=\sum_i\ket{H_i}\langle H_i\rvert,\qquad
 T_H\preceq\lambda^2(N\Pi+\id),\qquad
 T_H(X)=\sum_i H_i X H_i .
\end{equation}
Both inequalities use Hilbert-space order on operators on \(M_N\).
In particular the eigenvalues of \(T_H\) may be negative.
The name refers to the positive inputs in Appendix~\ref{sec:positive}.
A finite list always suffices since \(J_H\) determines \(T_H\)
by rearranging entries.

\begin{criterion}
Suppose \(\E P=I\) and \(A,F\) each satisfy~\eqref{eq:axiom},
possibly with different lists. For this pair and all \(t\ge2\)
in \(\qc\),
\begin{equation}\label{eq:criterion}
                    \win-\tfrac12\le374\lambda .
\end{equation}
If both satisfy~\eqref{eq:cov}, one may take \(\lambda=\sqrt\gamma\).
With \(\E P=I\), the scalar condition just on \(A\) also gives
\(\win-1/2\le\sqrt{1+3\gamma}/4\).
\end{criterion}

Indeed, the scalar condition~\eqref{eq:cov} means
\(J_G\preceq\gamma\id\). Scaling a Hilbert--Schmidt orthonormal
Hermitian basis by \(\sqrt\gamma\) gives a suitable list, since
completeness gives \(J_H=\gamma\id\) and \(T_H(X)=\gamma(\Tr X)I\).
This proves the implication between the two conditions.
Lemma~\ref{lem:overlap} gives the last estimate.
We prove~\eqref{eq:criterion} in Appendices~\ref{sec:positive}--\ref{sec:finish}.

\subsection{Scalar covariance and a bound for small redundancy}\label{sec:cov}

Write \(\beta_G\) for an admissible constant in~\eqref{eq:cov}.
Equation~\eqref{eq:adj} applies with \(\gamma=\beta_G\), also to
key-dependent tests. The next bound requires covariance only for \(A\).

\begin{lemma}\label{lem:overlap}
For~\eqref{eq:blocks} with \(\E P=I\), assume~\eqref{eq:cov} for \(A\). Then
\(\norm{ST}\le\beta_A\) and
\(\win-1/2\le\sqrt{1+3\beta_A}/4\).
\end{lemma}
\begin{proof}
By cross-commutation the \(i\)-th component of \(STv\) is
\(\sum_{j,l} T_{jl} S_{ij}v_l\). The row of all \(T_{jl}\) has norm
at most \(\sqrt{\beta_A}\) by~\eqref{eq:adj}. Squaring and summing
over \(i\), the column bound for \(S\) gives
\(\norm{STv}^2\le\beta_A^2\norm v^2\).
For \(U=[S\ T]\), the identity \(\norm{UU^*}=\norm{U^*U}\) gives
\[
 \norm{S^2+T^2}
 =\left\|\begin{pmatrix}S^2&ST\\ TS&T^2\end{pmatrix}\right\|
 \le 1+\beta_A .
\]
Indeed the diagonal part has norm at most one and the off-diagonal
part has norm \(\norm{ST}\). Adding \(ST+TS\le2\beta_A I\) now gives
\((S+T)^2\le(1+3\beta_A)I\). The asserted probability bound follows
from \(R\ge0\) in~\eqref{eq:game} and \(\win\le\win^{(12)}\).
\end{proof}

For \(G\) satisfying~\eqref{eq:cov} with \(\gamma=\lambda^2\)
and \(D=\E[G_k\otimes H_k]\), the pairing after~\eqref{eq:adj}
on an attaining row gives, for \(H_k\in\B\),
\begin{equation}\label{eq:endall}
 \abs{\ip y{Dz}}\le\lambda\,\cn(y)\,
       \norm{\E H_kH_k^*}^{1/2}\norm z .
\end{equation}
Use \(\bn(y)\) for \(H_k\in\C\). For \(G=A\), self-adjointness gives
\begin{equation}\label{eq:end}
 \norm{Tp}\le\lambda\bn(p),\qquad \norm{Sq}\le\lambda\cn(q).
\end{equation}
With the split of Lemma~\ref{lem:aligned}, the first term
of~\eqref{eq:split} is at most \(2h\lambda\le\lambda\).

For \(m=1\) we have \(P=I\), hence
\(\re\ip q{\K p}=\E\re\ip{C_kq}{B_kp}\le h^2\) by duality.
Equations~\eqref{eq:game} and~\eqref{eq:split} now give
\(\win-1/2\le\sqrt{\beta_A}/2\). Taking \(\beta_A=2/r\)
proves the additional one-bit claim of Theorem~\ref{thm:main}.

\subsection{The Frobenius covariance barrier}

Let \(K\) count the keys of positive mass. If \(\E A=0\), the vectors
\(A_k\) satisfy a nontrivial linear relation, so \(\rank J_A\le K-1\).
With \(\Tr_{\rm HS}\) denoting trace on endomorphisms of \(M_N\),
\[
 \Tr_{\rm HS}J_A=\E\norm{A_k}_{\rm F}^2=NM/2,\qquad
 J_A\preceq(C/r)\id\ \Longrightarrow\ K\ge1+\frac{N^2}{2C}.
\]
The extra one changes fair-bit rounding. In fact the same estimate
controls the largest atom of the key law.

\begin{proposition}[Cost of the scalar criterion]\label{prop:atom}
For the rank-\(r\) blocks in~\eqref{eq:blocks}, assume
\(\E A=0\) and~\eqref{eq:cov} for \(A\). If \(\mu\) is the largest
key probability and the sampler uses \(\ell\) independent fair bits,
then
\begin{equation}\label{eq:rigid}
 2^\ell\ge\mu^{-1}\ge1+\frac{N^2}{2r\beta_A}.
\end{equation}
In particular \(\beta_A\le2/r\) forces \(\ell\ge 2n-1\).
\end{proposition}
\begin{proof}
The covariance test can detect a single heavy atom. Indeed,
for a key \(k_*\) of mass \(\mu\) we test~\eqref{eq:cov} with
the array \(\overline{A_{k_*}}/\norm{A_{k_*}}_{\rm F}\),
where \(\norm{\cdot}_{\rm F}\) is the Frobenius norm.
The tested variable is centered and equals \(N/\sqrt{2r}\) at that
key. Its conditional mean on the complement is
\(-\mu N/((1-\mu)\sqrt{2r})\). Thus
\[
 \beta_A\ge\left(\mu+\frac{\mu^2}{1-\mu}\right)\frac{N^2}{2r}.
\]
The largest mass is at least \(2^{-\ell}\), including for samplers
with repeated outputs. At \(2/r\) the right side of~\eqref{eq:rigid}
is \(1+2^{2n-2}\), strictly above the previous power of two.
\end{proof}

\subsection{The cost of a one-sided comparison}

The second inequality in~\eqref{eq:axiom} is an upper bound and does not
directly control the negative eigenvalues. We can nevertheless control their
contribution to the second moment by computing the traces of
the comparison map and its cube.

\begin{proposition}[Positive comparison barrier]\label{prop:barrier}
Fix \(C>0\) and take \(\lambda^2=C M/N\) in~\eqref{eq:axiom}.
For \(m\ge2\), if \(F=P-I\) satisfies that comparison for one pair,
with \(\E P=I,\ P\ge0,\ \Tr P=N,\ P^2=(M/2)P\), then
\begin{equation}\tag{B}\label{eq:obstruction}
 K\ge\max\left\{\frac{N^{3/2}}{160 C^2},\frac{NM}{64 C}\right\}.
\end{equation}
For the signed array \(A\) in~\eqref{eq:blocks}, comparison for \(A\)
alone forces \(K\ge N^{3/2}/(40C^2)\) for all \(m\ge1\).
The lists may be arbitrary Hermitian lists.
\end{proposition}
\begin{proof}
We relate the rank of the covariance to the spectrum of the
comparison map. Write \(T=T_H,\ J=J_H\) in~\eqref{eq:axiom} and
\(T_F(X)=\E F_k X F_k\). For two Hermitian lists the Hilbert--Schmidt
pairing of their covariance operators equals the pairing of their
maps. Indeed for single terms the trace of
\(X\mapsto H_i H'_j X H'_j H_i\) is \(|\Tr(H_i H'_j)|^2\),
by evaluating on matrix units. In particular
\[
 \Tr_{\rm HS} T^2=\Tr_{\rm HS} J^2,\qquad
 \Tr_{\rm HS}(T T_F)=\Tr_{\rm HS}(J J_F).
\]
The same matrix-unit identity gives
\begin{equation}\label{eq:oddtraces}
 \Tr_{\rm HS}T=\sum_i|\Tr H_i|^2\ge0,\qquad
 \Tr_{\rm HS}T^3=\sum_{i,j,l}|\Tr(H_i H_j H_l)|^2\ge0 .
\end{equation}

Write \(T=T_+-T_-\) for its spectral parts. By min--max at most one
positive eigenvalue exceeds \(CM/N\) and all are at most \(2CM\).
Thus
\[
 \Tr_{\rm HS}T_+\le2CNM,\quad
 \Tr_{\rm HS}T_+^2\le5C^2M^2,\quad
 \Tr_{\rm HS}T_+^3\le9C^3M^3 .
\]
By~\eqref{eq:oddtraces} the first and third bounds apply to \(T_-\).
Cauchy--Schwarz on its eigenvalues yields
\[
 \Tr_{\rm HS}J^2=\Tr_{\rm HS}T^2
 \le(5+\sqrt{18N})C^2M^2\le10\sqrt N\,C^2M^2 .
\]
For \(0\preceq J_G\preceq J\) the trace of each product of two
positive operators is nonnegative. Consequently
\[
 \frac{(\Tr_{\rm HS}J_G)^2}{K}
 \le\Tr_{\rm HS}J_G^2\le\Tr_{\rm HS}(JJ_G)\le\Tr_{\rm HS}J^2 .
\]
For \(A\) we have \(\Tr_{\rm HS}J_A=NM/2\).
For \(F\), since \(M\ge4\),
\begin{equation}\label{eq:rankcost}
 \Tr_{\rm HS}J_F=N(M/2-1)\ge NM/4 .
\end{equation}
These give the two \(N^{3/2}\) bounds. For the \(NM\) bound we keep
the mixed trace.

Centering gives
\[
 T_F(X)=\E P_k X P_k-X,\qquad
       -\id\preceq T_F\preceq(M/2-1)\id .
\]
The lower bound follows from
\(\Tr(X^*PXP)=\norm{P^{1/2}XP^{1/2}}_2^2\ge0\).
For the upper bound we estimate the same trace by
\((\norm{PX}_2^2+\norm{XP}_2^2)/2\) and use \(\E P^2=(M/2)I\).
Write \(T_F=U-V\) for its spectral parts. Each \(F_k\) has trace zero,
so \(\Tr_{\rm HS}T_F=0\). Hence
\(\Tr_{\rm HS}U=\Tr_{\rm HS}V\le N^2\) since \(0\preceq V\preceq\id\).
We obtain
\[
 \begin{aligned}
 \Tr_{\rm HS}J_F^2
 &\le\Tr_{\rm HS}(T T_F)
 \le\Tr_{\rm HS}(T_+U)+\Tr_{\rm HS}(T_-V)\\
 &\le 2CM\,(M/2)+(CM/N)N^2+2CNM\le4CNM .
 \end{aligned}
\]
The exceptional direction costs at most \(2CM\norm U\), and
\(\Tr_{\rm HS}(T_-V)\le\Tr_{\rm HS}T_-\).
Together with~\eqref{eq:rankcost} this proves~\eqref{eq:obstruction}.
\end{proof}

For bounded \(C\), the full comparison therefore requires
\(\ell\ge\max\{3n/2,n+m\}-O_C(1)\), including \(m=1\), where \(F=0\).
Theorem~\ref{thm:quadric} matches the leading cost through rate one
half and at the endpoints \(\alpha=1-1/d\). The successive
measurements avoid this cost because~\eqref{eq:localcov} applies
only after the prefix steps and uses a fresh last key.
The predual estimate~\eqref{eq:measure} and the
allowance~\eqref{eq:allowance} take the place of a global comparison
in the proof of Theorem~\ref{thm:successive}.

\section{A shared trace form for the phase and the blocks}\label{sec:keys}

We now attain the fair-bit lower bound for scalar covariance by
using one trace form both to select the message blocks and to
determine their phases. The difficulty is to average the phases
on precisely those entries that survive the block selection.
For a fixed nonzero difference the two calculations use
complementary coordinates of a random functional.

\subsection{Uniform construction of the fields}\label{sec:fields}

We need fields in a polynomial basis of prescribed binary degree
\(k\), including degrees that are not powers of two. This is an instance
of deterministic finite-field construction~\cite{Shoup}. We give
the details to specify uniformity. All costs below are polynomial in
\(k\).

First, over any represented binary extension one can factor a
square-free polynomial by solving \(z^2=z\) in the quotient ring by
binary linear algebra. In the product of fields given by the Chinese
remainder theorem, each component of a solution is either zero or
one. Thus the dimension of the solution space counts the factors.
If it exceeds one, a solution other than \(0,1\) gives a proper
factor by a gcd, and we recurse on the factors.

Trial division factors \(k\). It suffices first to construct a
field generator of degree \(p^e\) for each exact prime power
divisor. For \(p=2\) the quadratic tower of
Section~\ref{sec:scheme} suffices. For odd \(p\), a factor
of \(1+X+\cdots+X^{p-1}\) over \(\F_2\) supplies a primitive
\(p\)-th root of unity in degree \(d_0\le p-1\). Starting with that
root, we extract \(p\)-th roots in the current field as long as
possible. Factoring \(X^p-c\) for the current nonzero element
\(c\) tests existence and gives a root whenever one exists.
All polynomials factored here are square-free. Each extraction
multiplies the order by \(p\), so the binary degree bounds the
number of extractions. When no further extraction is possible,
we adjoin a root of \(X^p-c\). Relative Frobenius multiplies
the root by a nontrivial \(p\)-th root of unity fixed by
Frobenius, so the orbit has length \(p\). We repeat this
extension process \(e\) times, starting each root search at
the primitive root of unity.

In degree \(d_0p^e\) we seek a vector fixed by the \(p^e\)-th
power of binary Frobenius but outside the fixed space of its
\(p^{e-1}\)-st power. These spaces have dimensions \(p^e,p^{e-1}\)
by the subfield theorem, so elimination finds such a vector.
It has degree \(p^e\).
The same selection works in the quadratic tower with \(d_0=1\).
Linear dependence of powers gives the minimal polynomials.
We combine the coprime-degree fields by successively adjoining
their generators. The degree of each is unchanged over the
compositum of the others by coprimality. The sum of the generators
has degree \(k\). Indeed, if Frobenius to power \(j\) fixes the
sum, so does its iterate by the product of all degrees except
\(p^e\). This iterate fixes every other summand and hence the
degree-\(p^e\) generator. Thus \(p^e\mid j\) for each prime power.
For \(k=1\) we simply use \(\F_2\).
The intermediate degrees are at most \(k^2\). Maintaining binary
multiplication tables keeps each gcd, linear system and extension
step polynomial in size and time.

\subsection{Graph encodings}

Use~\eqref{eq:jointenc} with any binary linear hash \(L\), unit
phases \(\theta_y\) and translation mask \(w\). For a uniform private
suffix \(z\in\F_2^s\) the input and its inverse rule are
\begin{equation}\label{eq:encoder}
 \diag(\theta_y)H^{\otimes n}\ket{x+w+L^\tp z,z},
 \qquad (v,z)\longmapsto v+w+L^\tp z
 \quad\text{after inversion}.
\end{equation}
These basis blocks give~\eqref{eq:blocks}. For \(y+y'=(u,v)\)
with block lengths \(m,s\), the Walsh identity~\eqref{eq:jointedge} reads
\begin{equation}\label{eq:walsh}
 \frac Nr(Q_{kx}^\tp)_{yy'}=
 \overline{\theta_y}\theta_{y'}(-1)^{u\cdot(x+w)}\one{L(u)=v}.
\end{equation}
Both \(A\) and \(F\) have zero diagonal. Off the diagonal, \(u=0\)
forces the entry to vanish. For \(u\ne0\), writing
\(\Delta=x_0+x_1\), the right side at \(x=x_0\) contributes to \(A\)
when \(u\cdot\Delta=1\) and to \(F\) when \(u\cdot\Delta=0\).

\subsection{A trace form with a prescribed restriction}

We want translating a row by a fixed difference to produce a random
character. At the same time the difference must pass the graph test
in~\eqref{eq:walsh}. We use complementary coordinates of one random
functional for these two tasks.

Set \(D=n+s=m+2s\). In a polynomial basis generated by \(\alpha\)
of \(E=\F_{2^D}\), write
\[
 \mathsf S=\langle1,\ldots,\alpha^{s-1}\rangle,\quad
 \mathsf J=\langle\alpha^s,\ldots,\alpha^{2s-1}\rangle,\quad
 \mathsf U=\langle\alpha^{2s},\ldots,\alpha^{D-1}\rangle .
\]
Identify the computational coordinates with
\(\mathsf H=\mathsf U\oplus\mathsf S\), in that order, with basis
\(e_1,\dots,e_n\). Thus \(E=\mathsf H\oplus\mathsf J\) as a binary
space. Write \(\tr\) for the absolute trace. For \(b\in E\) put
\[
 \begin{gathered}
 T_b(v,w)=\tr(bvw),\qquad D_b(h)=
   \big(T_b(h,\alpha^{s+j})\big)_{0\le j<s},\\
 q_b(y)=\sum_{i,j} y^{[i]}y^{[j]}T_b(e_i,e_j)\pmod4 ,
 \end{gathered}
\]
where \(y^{[i]}\) denotes a coordinate bit and the final sum uses
integer lifts. The diagonal carries have coefficient \(-2\equiv2\)
and the off-diagonal terms occur twice. Hence
\begin{equation}\label{eq:polar}
 q_b(y+h)=q_b(y)+q_b(h)+2T_b(y,h)\pmod4 .
\end{equation}
This quadratic lift is the field shear of Cleve, Leung, Liu and
Wang~\cite[\S4.3, (36)--(37)]{CLLW}, following
Chau~\cite{Chau}, restricted here to \(\mathsf H\).

Call \(b\) admissible when \(D_b|_{\mathsf S}\) is invertible. Its
matrix is Hankel,
\begin{equation}\label{eq:hankel}
 H_s(c)=(c_{i+j})_{0\le i,j<s},\qquad
 c_j=\tr(b\alpha^{s+j})\quad(0\le j\le 2s-2).
\end{equation}
The trace pairing is nondegenerate. Its trace polynomial is nonzero of
degree \(2^{D-1}<2^D\), and multiplication by a nonzero element is
bijective. The \(2s-1\) powers in~\eqref{eq:hankel} are independent
because they are \(\alpha^s\) times the first \(2s-1\) basis vectors.
Thus the map \(b\mapsto c\) is onto.

\subsection{Sampling an invertible Hankel matrix}

The map from reduced rational functions to nonsingular Hankel matrices
has two-element fibers over \(\F_2\). See Garc\'ia-Armas, Ghorpade and
Ram~\cite[proof of Theorem~3.5]{GGR} for the general finite-field correspondence. We
describe a bit encoding in which the two preimages differ in one
specified coefficient.

\begin{lemma}[Continued-fraction sampler]\label{lem:hankel}
There is a polynomial-time bijection from \(\{0,1\}^{2s-2}\) onto
the strings \(c\) for which \(H_s(c)\) is invertible.
\end{lemma}
\begin{proof}
We first allow \(2s-1\) bits and show how to remove the one
bit that distinguishes the two preimages. The first \(s-1\)
bits place cuts among \(s\) consecutive units. If the resulting
lengths are \(d_1,\ldots,d_k\), then \(d_i\) bits specify the
nonleading coefficients of a monic binary polynomial \(a_i\)
of degree \(d_i\). These polynomials define the continued fraction
\[
 \frac{p}{q}=[0;a_1,\ldots,a_k]
          =\sum_{j\ge0} c_j X^{-j-1}.
\]
Starting at \((0,1)\), we replace \((p,q)\) by \((q,a_iq+p)\)
for \(i=k,\ldots,1\). This preserves coprimality and gives
\(\deg p<\deg q=s\). Euclidean division recovers the quotients and cuts.

A kernel vector of \(H_s(c)\) would give a polynomial \(g\) of degree
below \(s\) with the first \(s\) negative coefficients of \(gp/q\)
zero. Its proper part has numerator of degree below \(s\), so it
vanishes. Hence \(q\mid g\) and \(g=0\).

Conversely, a nonsingular string admits either extension bit \(c_{2s-1}\).
The coefficients of \(q=X^s+\sum_{j<s}q_jX^j\) are determined by
\[
 H_s(c)(q_0,\ldots,q_{s-1})^\tp=(c_s,\ldots,c_{2s-1})^\tp .
\]
Let \(p\) be the polynomial part of
\(q\sum_{j<2s}c_jX^{-j-1}\). The equations make the next \(s\)
coefficients vanish, so \(p/q\) has the prescribed \(2s\) initial
coefficients.
A reduced denominator of degree below \(s\) would itself supply a
nonzero kernel vector. Thus every extension comes from exactly one
unrestricted seed.

Toggling the constant term of \(a_k\) preserves the first \(2s-1\)
coefficients. Indeed \(1/a_k\) and \(1/(a_k+1)\) have cross determinant
one, preserved by every outer step in characteristic two. The final
difference \(1/(qq')\) starts at \(X^{-2s}\). Fixing that constant to
zero therefore selects exactly one seed in every fiber. For \(s=1\)
this gives \(1/X\) and the matrix \((1)\) without using any bits.
\end{proof}

\subsection{Encoding and covariance}

A fixed linear right inverse of~\eqref{eq:hankel} lifts the
sampled string. Adding a uniform kernel element gives a uniform
admissible \(b\) using \((2s-2)+(D-2s+1)=D-1\) bits. Its density
relative to the uniform law on \(E\) is bounded by two.
Admissibility lets us solve \(D_b(u,Lu)=0\) for
\(L:\mathsf U\to\mathsf S\), so that \(\ker(D_b|_{\mathsf H})\)
is its graph. The encoder~\eqref{eq:encoder} now uses
\(\theta_y=\ii^{q_b(y)}\) and an independent uniform \(m\)-bit \(w\).
For each \(b,x\), varying \(w,z\) traverses the full input basis.
This proves perfect secrecy and gives the key count
\[
             (2s-2)+(m+1)+m=2n-1 .
\]

All steps use polynomial arithmetic, Laurent division and binary
elimination. The diagonal in~\eqref{eq:encoder} uses phase gates on the
diagonal ones of the binary matrix and controlled \(Z\)'s on its
upper-triangular off-diagonal ones~\cite[\S4.3, (36)--(37)]{CLLW}.

\begin{proof}[Proof of Theorem~\ref{thm:main} from the comparison principle]
For the covariance calculation alone it is convenient to realize
the mask \(w\) as \(w'_1+L^\tp w'_2\) with \(w'\) uniform on
\(\mathsf H\). This gives a uniform mask even conditional on \(b\).
On the graph \(h=(u,Lu)\) it
satisfies \(w\cdot u=w'\cdot h\). Equations~\eqref{eq:walsh}
and~\eqref{eq:polar} give the entries of \(B_x=NQ_{kx}^\tp/r\) as
\begin{equation}\label{eq:aux}
 B_x(i,i+h)=\ii^{q_b(h)}(-1)^{T_b(i,h)+w'\cdot h+x\cdot u}
                    \one{D_b(h)=0},\qquad h=(u,v).
\end{equation}
Although the encoder requires an admissible seed, the right
side defines an auxiliary array for \emph{every} \(b\).
We first give \(w'\) its independent uniform law and let \(b\)
range uniformly over \(E\). The half-difference gives \(A\),
and the half-sum minus \(I\) gives \(F\). Both diagonals vanish.

In a covariance with conjugation the mask forces the same nonzero
\(h\) on both entries. The fourth roots then cancel. For fixed
\(h\ne0\) the functional \(T_b(h,\cdot)\) is uniform on the binary
dual of \(E\). Its \(\mathsf H\) coordinates are uniform independently
of the \(\mathsf J\) coordinates used in the test \(D_b(h)=0\).
Thus different starting points are orthogonal, and the diagonal
variance is at most the test probability \(1/r\). This proves
\eqref{eq:cov} with \(1/r\) for the auxiliary arrays.

The squared modulus in~\eqref{eq:cov} is nonnegative. Restriction to
admissible \(b\) therefore raises the bound by at most a factor two.
No cancellation after conditioning is needed. The means follow from
the mask alone. The comparison principle and the probability
cap give~\eqref{eq:main}.
\end{proof}

One seed already witnesses equality at \(2/r\) for \(A\).
Indeed, for an admissible \(b_*\) and a difference \(h=(u,Lu)\)
on its graph with \(u\cdot\Delta=1\), we test~\eqref{eq:cov} with
\(z_{i,i+h}=(-1)^{T_{b_*}(i,h)}/\sqrt N\), zero elsewhere.
For \(b=b_*\) the squared modulus is \(N\) for every mask.
This event alone contributes \(N/2^{D-1}=2/r\).

\section{Commuting Pauli families on a quadric}\label{sec:quadric}

The preceding construction attains the key cost of scalar
covariance. To save bits we now exploit the sign allowed by the
one-sided comparison, using a quadric whose large nontrivial
character sums are negative. We first construct the labels at
a length divisible by \(d\), then pass to a quotient of the
label space to keep the redundancy unchanged at every length,
including at the boundary of the rate interval.

\subsection{A partition and its signed character sums}

For now assume \(n=da\), \(q=2^a\), \(a\ge1\), \(d\ge2\), and
\(m\le n-a\). Thus \(N=q^d\) and \(b=n-a-m\).
In the tower
\(\F_q\subset L=\F_N\subset E=\F_{N^2}\)
write \(\bar u=u^N\), \(\nu(u)=u\bar u\),
\(\tau_q=\Tr_{L/\F_q}\) and \(\tr=\Tr_{L/\F_2}\).
The binary form we need is
\[
             [u,v]=\tr(u\bar v+\bar u v).
\]
It is alternating and nondegenerate. Indeed, for \(v\ne0\) we
can write \(u=vt\) and vary \(t\mapsto t+\bar t\) over all of \(L\).
Use a symplectic basis to identify \(E\) with the Pauli labels of
Section~\ref{sec:sampler}. Denote their Hermitian representatives
by \(D_u\), so \(\Tr D_uD_v=N\one{u=v}\) and
\(D_uD_vD_u=(-1)^{[u,v]}D_v\).

Consider the sets
\[
 V=\ker\tau_q,\qquad
 \mathcal S=\{u\in E\setminus\{0\}:\tau_q(\nu(u))=0\},\qquad
 \Theta=\{\theta\in E:\nu(\theta)=1\}.
\]
Every \(u\ne0\) has a unique decomposition \(u=\theta v\) with
\(v=\sqrt{\nu(u)}\in L\) and \(\theta\in\Theta\). The trace commutes
with squaring, so the spaces \(\theta V\) partition \(\mathcal S\)
off zero. Each lies in the totally isotropic space \(\theta L\).
The norm on \(E^\times\) has fibers of size \(N+1\), by cyclicity,
and the relative trace is onto. Thus
\[
       |\Theta|=N+1,\qquad |V|=N/q,\qquad
       |\mathcal S|=(N+1)(N/q-1).
\]
This is the nonzero cone of an elliptic quadric over \(\F_q\).
Indeed the polar form of \(\tau_q\circ\nu\) is nondegenerate by the
binary calculation, and the zero count including zero is
\(q^{2d-1}-(q-1)q^{d-1}\). In the language of partial difference
sets these are the negative Latin square type parameters
\((N,N/q-1)\) of Jedwab and Li~\cite[Definition~2.4 and Lemma~2.5]{JL}.

Davis and Xiang~\cite[Theorem~1.5]{DX} record the two nontrivial
character values \(N/q-1\) and \(N/q-1-N\). We identify the labels
giving the negative value under our symplectic pairing. For \(v\ne0\),
\begin{equation}\label{eq:characters}
       \sum_{u\in\mathcal S}(-1)^{[u,v]}
         =N/q-1-N\one{v\in\mathcal S}.
\end{equation}
To see this, we include zero and impose the trace equation by
averaging \((-1)^{\tr(c\nu(u))}\) over \(c\in\F_q\).
The term \(c=0\) sums to
zero. For \(c\ne0\), translation by \(v/c\) absorbs the linear term
and contributes \((-1)^{\tr(\nu(v)/c)}\). The remaining sum is
\(1+(N+1)(-1)=-N\) by the norm fibers. Inversion permutes
\(\F_q^\times\). Averaging and removing zero gives~\eqref{eq:characters}.

\subsection{Sampling the space and the syndrome}

Omitting one rotation leaves exactly a power of two choices.
We sample \(\theta\) uniformly from \(\Theta\setminus\{1\}\) with
\(n\) bits. For fixed \(\tau\in E\setminus L\), this is achieved
by setting \(\theta=(t+\tau)/(t+\bar\tau)\) for uniform \(t\in L\).
The ratio has norm one, cannot equal one and determines \(t\) by
cross multiplication.

A fixed binary basis identifies \(V\) with
\(\F_2^m\oplus\F_2^b\). For \(b=0\) we set \(U=V\).
Otherwise we divide \(h\in\F_2^m\) into \(c=\lceil m/b\rceil\)
blocks in \(\F_{2^b}\), padding the last block with zeros.
A uniform \(z\in\F_{2^b}\) specifies the space
\[
 U=\{(h,L_z h):h\in\F_2^m\},\qquad L_z h=\sum_{i=1}^c h_i z^i .
\]
This is a binary linear graph. For \(h\ne0\), a prescribed value
of \(L_z h\) occurs for at most \(\kappa=\min\{2^b,c\}\) choices
of \(z\), by the polynomial root bound. For \(b=0\) take \(\kappa=1\).

The images of the coordinate vectors of \(h\) give an ordered basis
of \(\theta U\). We also use this syndrome rule for the two
frames below. For any seed \(\nu\) specifying commuting Paulis with
independent binary labels \(z_1,\ldots,z_m\), put
\begin{equation}\label{eq:syndrome}
\begin{aligned}
 z(\nu,a)&=\sum_j a_j z_j,\qquad W_{\nu,a}=\prod_j D_{z_j}^{a_j},\\
 Q_{\nu,y}&=\prod_j\frac{I+(-1)^{y_j}D_{z_j}}2
           =\frac1M\sum_a(-1)^{a\cdot y} W_{\nu,a}.
\end{aligned}
\end{equation}
The products retain their signs. These joint spectral projections
partition \(I\) and have rank \(r\), since only the empty word has
nonzero trace. Encrypt \(x\) as \(Q_{\nu,x+e}/r\) with an independent
uniform \(m\)-bit mask \(e\). Reading the syndrome and adding \(e\)
recovers \(x\), and averaging over \(e\) alone gives \(I/N\).
For the quadric we suppress \(\nu\) in \(Q_{\nu,y}\). The key costs \(n+b+m=2n-a\) bits.
Different rotations give spaces disjoint off
zero, and the first block of \(h\) distinguishes the graphs within a
rotation. The Pauli support of a projector recovers the space, and
different masks permute orthogonal blocks. Thus these labels even
give distinct encryption maps.

The Clifford elimination in the proof of Lemma~\ref{lem:measure}
maps these commuting generators to standard \(Z\)'s with a known
affine syndrome change. Its inverse and \(s\) private uniform suffix
bits prepare the required ciphertext. Section~\ref{sec:fields}
provides the fields. Fixed spaces of Frobenius give the
subfields, and binary elimination gives the symplectic bases.

\subsection{Comparison on the Pauli basis}

For the challenge pair we substitute \(Q_{kx_i}=Q_{x_i+e}\)
in~\eqref{eq:blocks} and expand \(G=\sum_u g_uD_u\) for
either \(A\) or \(F\).
In \(MQ_{x+e}\), the coefficient at the label of \(h\) equals
\((-1)^{h\cdot(x+e)}\) up to a fixed sign from multiplying the generators.
Transposition only changes signs. Both \(A,F\) omit zero, and
the mask kills products at different labels. A nonzero \(u\in\mathcal S\)
requires its unique rotation and at most \(\kappa\) graph seeds.
Consequently
\begin{equation}\label{eq:weights}
 \E g_u g_v=\one{u=v} w_G(u),\qquad
 0\le w_G(u)\le w(u):=\frac{\kappa}{N2^b}\one{u\in\mathcal S}.
\end{equation}
Thus the single list \(H_u=\sqrt{w(u)}D_u\) gives
\(J_G\preceq J_H\) for either array.
The eigenvalue of \(T_H\) on \(D_v\) is
\(f(v)=\sum_u w(u)(-1)^{[u,v]}\). Put
\[
 \lambda^2=\frac{\kappa(N/q-1)}{N2^b}
          =\frac{\kappa(M-2^{-b})}{N}\le\frac{\kappa}{r}.
\]
The cone size and~\eqref{eq:characters} give precisely the allowances
in~\eqref{eq:axiom},
\begin{equation}\label{eq:fourier}
 f(0)=(N+1)\lambda^2,\qquad f(v)\le\lambda^2\quad(v\ne0).
\end{equation}
It is the Fourier transform of the dominating weights \(w\) that
matters here. At \(n=2m,\ q=2^m\), for example, the nontrivial
unscaled character sums are \(q-1\) and \(q-1-q^2\). Keeping their
sign is essential.

\subsection{A symplectic quotient for all lengths}\label{sec:quotient}

For general lengths we return to
\(a=\lceil n/d\rceil,\ j=da-n\le a,\ b=s-a\ge0\).
We enlarge only the labels, working in the preceding space
at \(n'=n+j=da,\ m'=m+j\). Writing \(N'=2^{n'}\),
\(M'=2^{m'}\), we still have \(N'/M'=r\).

To remove the extra dimensions we need a binary \(j\)-space
\(H\) inside \(L=\F_{N'}\) on which \(\tau_q\) is injective.
A complement of its kernel contains such a space.
Then \(H\) is totally isotropic and disjoint from \(\mathcal S\),
since \(\nu(h)=h^2\) on \(L\). The symplectic quotient
\(H^\perp/H\) is nondegenerate of binary dimension \(2n\). Indeed
\((H^\perp)^\perp=H\), so \(H\) is exactly the radical of \(H^\perp\).
A symplectic basis on the quotient labels the transmitted qubits.

For a space \(\theta U\) of dimension \(m'\) sampled as above,
the intersection with \(H^\perp\) has dimension at least \(m'-j=m\).
Deterministic elimination gives an ordered basis of an
\(m\)-subspace of the intersection. Projection is injective
there because \(\theta U\cap H=\{0\}\), and the image remains
isotropic. Applying the syndrome construction directly to this
basis with an \(m\)-bit mask uses \(n'+b+m\) key bits and \(s\)
private bits.

For the enlarged space use the comparison \(w',f'\) above with
parameters \(M',N'\). On the quotient set
\[
 \widetilde w([u])=\sum_{h\in H}w'(u+h),\qquad
 \widetilde f([v])=\frac1{|H|}\sum_{h\in H}f'(v+h)
 \quad (u,v\in H^\perp).
\]
There is no mass at the zero class by~\eqref{eq:weights} and
\(H\cap\mathcal S=\varnothing\). For a fixed sampled space a
nonzero image label has a unique selected lift. Summing the incidence
bound over possible lifts gives domination by \(\widetilde w\), and
the mask still diagonalizes the covariance. The second formula is
its comparison Fourier transform, since averaging the characters
over \(H\) inserts the indicator of \(H^\perp\).

Set \(\lambda^2=\kappa(M'-2^{-b})/N'\le\kappa/r\).
Every nonzero class retains the upper bound \(\lambda^2\).
In the zero class only the zero lift uses the exceptional bound
in~\eqref{eq:fourier}. Thus
\[
 \widetilde f([0])\le
 \frac{(N'+1)+(|H|-1)}{|H|}\lambda^2=(N+1)\lambda^2 .
\]
This proves~\eqref{eq:axiom} on the quotient with no change of scale.

\begin{proof}[Proof of Theorem~\ref{thm:quadric}]
For the integer choice \(d=\lceil n/s\rceil\),
\((d-1)s<n\le ds\). Hence \(a\le s\), \(b\ge0\), and
\((d-1)a<n\) gives \(0\le j<a\). In particular
\(n+j+b+m=2n-a+j\le2n-1\) at every length.
The comparison~\eqref{eq:criterion} with the quotient weights
gives~\eqref{eq:finite}. For \(m=1\) we
have \(d=2,\ m'\le2,\ \kappa\le2\).

For fixed \(\alpha\) put \(c=1-\alpha\). As \(c\le s/n<c+1/n\),
we have \(d=d_\alpha\) once \(1/n<1/(d_\alpha-1)-c\).
Then \(0\le j<d_\alpha\). If \(c=1/d_\alpha\), then \(s=a\)
and \(\kappa=1\). Otherwise \(g=c-1/d_\alpha>0\) and \(b\ge gn-1\).
For \(n\ge2/g\) this gives \(b\ge gn/2\) and
\(\kappa\le\lceil4/g\rceil\) since \(m'\le2n\). This proves
\eqref{eq:rate}. The algorithm uses only \(n,m\).
\end{proof}

The prefactor in this estimate can grow as the rate varies.
At \(n=2k\) and
\(s=k+\lceil\log_2 k\rceil\) we have \(d=2,\ j=0\) and
\(\kappa=\Theta(k/\log k)\). This is a loss in the bound.
Theorem~\ref{thm:main} gives a length-independent prefactor for
every pair of lengths.

\section{One shared frame and the common syndrome}\label{sec:frame}

Theorems~\ref{thm:cubic} and~\ref{thm:packed} use the same syndrome
rule as the quadric. To estimate the score on a single vector we
keep the common support inside the pairing.

\subsection{The signed words and the score}

Use the signed syndrome expansion~\eqref{eq:syndrome} with seed
\(\nu\) and mask \(e\). For a fixed pair \(x,x+d\) with
\(d\ne0\), write \(y=x+e\), \(R_0=M/2\). Suppressing the seed in
the words, we obtain in the notation of~\eqref{eq:blocks}
\begin{equation}\label{eq:framewords}
 \begin{aligned}
 P&=R_0(Q_{\nu,y}+Q_{\nu,y+d})^\tp,\qquad 0\le P\le R_0 I,\qquad \E P=I,\\
 A&=\sum_{a\cdot d=1}(-1)^{a\cdot y}W_a^\tp,\qquad
 F=P-I=\sum_{\substack{a\ne0\\a\cdot d=0}}(-1)^{a\cdot y}W_a^\tp .
 \end{aligned}
\end{equation}
There are \(j_A=R_0\) odd words and \(j_F=R_0-1\) nonzero even
words. Each even word tests a parity common to the two messages.
From now on \(\E\) includes the seed and mask unless subscripted.

Write \(B,C\) for the two key-dependent contractions of
Section~\ref{sec:game}, acting in the mutual commutants \(\B,\C\).
With identity ampliations implicit, the operator in~\eqref{eq:game}
is \(\G=\E D\) for
\begin{equation}\label{eq:framescore}
 D=P(BC-I)+A(B+C),\qquad D\le2AC,\qquad D\le2AB .
\end{equation}
Indeed \(\E P=I\), and
\[
 2AC-D=\tfrac12\big[(P+A)(I-B)(I+C)+(P-A)(I+B)(I-C)\big]\ge0
\]
by commutation and \(P\pm A\ge0\). Exchanging the receivers gives
the other inequality. The splitter enters only through the state
in~\eqref{eq:game}.

\subsection{An isolated residual of one quarter}\label{sec:quarter}

For one bit \(P=I\), and the aligned split of Lemma~\ref{lem:aligned}
makes \(\re\ip q{(BC-I)p}\le0\) by duality. For \(m\ge2\) dropping
that term would leave \(\re\E\ip q{FBCp}\). The following example
gives exactly \(1/4\) for every frame distribution on an even number
of qubits.

To realize this residual, write \(N=L^2\) and route the two halves
of the input to two \(L\)-dimensional registers. The state
in~\eqref{eq:game} is represented by
\[
 v=\frac1L\sum_{i,j=1}^L\ket{i,j}\otimes\ket i_B\otimes\ket j_C .
\]
For the row norms we may take the full matrix algebra on the first
receiver and its commutant on the second. They contain all the
respective decisions. In~\eqref{eq:row} take width one,
\(\xi=L^{-1/2}\sum_j\ket{j,j}\) and
\(X_{ij}=L^{-1/2}\ket i\langle j\rvert\otimes I\).
Then \(\sum_{i,j}X_{ij}X_{ij}^*=I\) and \(X_{ij}\xi=\ket{i,j}/L\).
The other half gives the corresponding representation over \(\C\).
Duality and \(\norm v=1\) force \(\bn(v)=\cn(v)=1\).
In particular \(p=q=v/2\) is the minimizing split, since
\[
 \norm{v-z}^2+\bn(z)^2\ge
       |1-\ip v z|^2+|\ip v z|^2\ge\tfrac12 .
\]

Since the two syndromes share a parity, we can fix a nonzero
\(a\) with \(a\cdot d=0\). At each key the local Hermitian Pauli
factors of \((-1)^{a\cdot y}W_a\) serve as \(B,C\), with the
overall sign on one factor. We have
\(\ip v{(Y\otimes T)v}=N^{-1}\Tr(Y^\tp T)\). Exactly one word in
\(F\) matches \(BC\), and both \(F\) and \(BC\) are traceless. Hence,
at every key,
\begin{equation}\label{eq:quarter}
 \ip q{FBCp}=\tfrac14,\qquad
 \ip q{(BC-I)p}=-\tfrac14,\qquad
 \ip q{P(BC-I)p}=0 .
\end{equation}
Multiplying both decisions by the same independent fair sign
preserves the product and cancels both linear terms on average.
The resulting success probability is \(1/2\). The quarter measures
the cancellation lost by separating two terms in the proof.

\subsection{Row bounds with an adjustable column bound}\label{sec:framefactor}

Fix a unit vector \(v\) before sampling the key. Use the attaining
split of Lemma~\ref{lem:aligned}, writing \(h_0=\bn(p)=\cn(q)\).
Thus \(\ip q p=h_0^2\) and \(\bn_+(p)^2+\cn_+(q)^2=1\).
For \(\kappa\ge1\) adjust both rows by~\eqref{eq:jointinput} with
\(c=1/\kappa\). Keeping \(X,\xi\) for the adjusted representation of \(p\),
\begin{equation}\label{eq:framebounds}
 \sum_iX_iX_i^*\le I,\qquad
 \sum_iX_i^*X_i\le\kappa I,\qquad
 \norm\xi^2=h_0^2+\norm p^2/\kappa .
\end{equation}
Use \(Y,\zeta\) for \(q\). Both representations depend only on
\(v,\kappa\). Set \(\widetilde p=P^{1/2}p\), \(\widetilde X=P^{1/2}X\).
Equation~\eqref{eq:jointgram} gives
\begin{equation}\label{eq:frameexcess}
 D_X=\sum_i\widetilde X_i\widetilde X_i^*-\sum_i X_iX_i^*
     =\sum_{jl} F_{lj}X_jX_l^* .
\end{equation}

For any \(D'\in\B\) with \(D'\ge0,\ D'\ge D_X\), set
\(E_X=(I+D')^{-1/2}\) and \(p^\circ=E_X\widetilde p\).
Then \(\sum_i E_X\widetilde X_i\widetilde X_i^* E_X\le I\).
By \(0\le E_X\le I\) and \((I-E_X)^2\le D'\),
\begin{equation}\label{eq:framerepair}
 \bn(p^\circ)\le\norm\xi,\qquad \norm{p^\circ}\le\norm{\widetilde p},
 \qquad \norm{\widetilde p-p^\circ}^2\le\ip{\widetilde p}{D'\widetilde p}.
\end{equation}
Use the same formula over \(\C\) for \(\widetilde q=P^{1/2}q\).
The costs are measured on the projected vectors. At \(m=2\),
\(F\) is a single signed Pauli and a unit row can have squared norm
two after weighting.

\subsection{Combining the linear and joint estimates}\label{sec:framecombine}

\begin{directframe}
Fix \(\kappa\ge1\). For every pair, strategy and unit vector as above, suppose
\begin{equation}\label{eq:framelin}
 \E|\ip p{ACp}|\le a_{\rm d} \bn_+(p)^2,\qquad
 \E|\ip q{ABp}|\le a_{\rm o} \bn_+(p) \cn_+(q)
\end{equation}
and the exchanged bounds with \(p,q\) and \(B,C\) interchanged.
For the product suppose that for every \(\epsilon_0>0\) the two
repairs satisfy~\eqref{eq:framerepair} and
\begin{equation}\label{eq:framerisk}
 \E\norm{\widetilde p-p^\circ}^2\le\delta_\kappa^2\norm p^2+\epsilon_0,
 \qquad
 \E\norm{\widetilde q-q^\circ}^2\le\delta_\kappa^2\norm q^2+\epsilon_0 .
\end{equation}
For nonnegative constants uniform in the pair, strategy and \(v\), this gives
\begin{equation}\label{eq:framecombine}
             \eps\le\tfrac12(a_{\rm d}+a_{\rm o}+\delta_\kappa)
                                      +\frac1{4\kappa}.
\end{equation}
\end{directframe}
\begin{proof}
Since \(\E P=I\), \(\E\norm{\widetilde p}^2=\norm p^2\) and likewise for \(q\).
Cauchy--Schwarz bounds the expected absolute change in
\(\ip{\widetilde q}{BC\widetilde p}\) on replacing both vectors by
\[
 2\delta_\kappa\norm p\norm q+\sqrt{\epsilon_0}(\norm p+\norm q)
                 \le\delta_\kappa+\sqrt{2\epsilon_0}.
\]
Pointwise, using row duality and~\eqref{eq:framebounds},
\[
 \begin{aligned}
 |\ip{q^\circ}{BCp^\circ}|
 &\le \cn(Cq^\circ)\bn(Bp^\circ)\\
 &\le\sqrt{(h_0^2+\norm p^2/\kappa)(h_0^2+\norm q^2/\kappa)}
 \le h_0^2+\frac1{2\kappa}.
 \end{aligned}
\]
The negative term contributes
\(-\re\E\ip{\widetilde q}{\widetilde p}=-h_0^2\).
It follows that
\begin{equation}\label{eq:framejoint}
 \re\E\ip q{P(BC-I)p}
       \le\delta_\kappa+\frac1{2\kappa}+\sqrt{2\epsilon_0}.
\end{equation}
This is the cancellation seen in~\eqref{eq:quarter}.

Applying \(D\le2AC\) on \(p\) and \(D\le2AB\) on \(q\), we see
that the diagonal and mixed linear terms in the expansion on
\(p+q\) cost at most
\(2a_{\rm d}(\bn_+(p)^2+\cn_+(q)^2)+4a_{\rm o}\bn_+(p)\cn_+(q)
\le2(a_{\rm d}+a_{\rm o})\).
Adding twice~\eqref{eq:framejoint} gives a scalar bound on
\(\ip v{\G v}\). For this fixed vector take \(\epsilon_0\downarrow0\).
The resulting bound is uniform, so
\(\G\le[2(a_{\rm d}+a_{\rm o}+\delta_\kappa)+1/\kappa]I\).
By~\eqref{eq:game} this proves~\eqref{eq:framecombine} for every
finite \(t\ge2\), even when the score state is singular.
\end{proof}

\section{A one-sided estimate for the cubic frame}\label{sec:curveproof}

Suppose that for each \(a\ne0\) the random label of \(W_{\nu,a}\)
satisfies the one-sided character bound
\begin{equation}\label{eq:framebias}
       \E_\nu(-1)^{[u,z(\nu,a)]}\le\beta\quad (u\ne0),\qquad \beta\ge0 .
\end{equation}
We will show that the following constants work in
\eqref{eq:framelin} and~\eqref{eq:framerisk}.
\begin{equation}\label{eq:frametarget}
 a_{\rm d}=\sqrt{R_0(\beta+1/N)},\quad a_{\rm o}=\sqrt2\,a_{\rm d},\quad
 \delta_\kappa=[R_0(R_0-1)(\beta+\kappa/N)]^{1/4}.
\end{equation}
\subsection{One comparison for both linear terms}\label{sec:framelinear}
We use the positive-input estimates of Appendix~\ref{sec:positive},
which are independent of the frame construction. For \(L=A,F\), take
the actual list \(H_k=\sqrt{\mu_k}L_k\), so \(J_H=J_L\).
For the set \(S_L\) of words in~\eqref{eq:framewords} the uniform
mask kills all cross terms. The signs from products and transposes
occur twice. Hence, with all seed multiplicities,
\begin{equation}\label{eq:framepauli}
 T_H(D_u)=\left(\sum_{a\in S_L}\E_\nu(-1)^{[u,z(\nu,a)]}\right)D_u,
 \qquad T_H\preceq j_L(\Pi+\beta\,\id).
\end{equation}
Indeed the identity eigenvalue is \(j_L\), and each other eigenvalue
is at most \(j_L\beta\) by~\eqref{eq:framebias}. A negative eigenvalue
can only reduce the quadratic form. Lemma~\ref{lem:positive} therefore
applies with trace and bulk coefficients \(c_0=j_L/N,\ c_1=j_L\beta\),
also for \(L^\tp\).

For \(L=A\) we have \(c_0+c_1=a_{\rm d}^2\). Apply~\eqref{eq:diag}
to \(p,C\) over the exchanged algebras and~\eqref{eq:mixed} to
\(q,p,B\). At each key first multiply the test by a scalar phase
making its pairing nonnegative. The tests remain contractions and
the ordered square \(BB^*\) is unchanged. This gives~\eqref{eq:framelin}
with \(a_{\rm o}=\sqrt2\,a_{\rm d}\). Reversing the roles of
\((p,B,\B)\) and \((q,C,\C)\) gives the other two bounds.

\subsection{Repair on a projected vector}\label{sec:dualrepair}
For \(L=F\) take \(X=[X_1\ \cdots\ X_N]\) from~\eqref{eq:framebounds}.
For \(R\in L_2(\B)_+\) the two estimates on \(X^*RX\) in
Appendix~\ref{sec:positive} bound the squared norms of the partial
trace and the whole block by \(\kappa\Tr R^2\) and \(\Tr R^2\),
respectively. Hence~\eqref{eq:weighted} gives
\[
 \E\Tr(RD_X RD_X)\le\eta^2\Tr R^2,\qquad
 \eta^2=j_F(\beta+\kappa/N).
\]
Lemma~\ref{lem:excess} with \(G=I\) supplies a majorant
\(D'_k=uI+\Delta_k\) in~\eqref{eq:framerepair}. On the diagonal
representation let \(\phi(a)=\ip p{ap}\),
\(\theta_k(a)=\ip{\widetilde p}{a\widetilde p}\).
Since the coordinate weight commutes with this action,
\(0\le\theta_k\le R_0\phi\) and \(\E\theta_k=\phi\). Thus
\begin{equation}\label{eq:framecost}
 \E\theta_k(D'_k)\le u\phi(I)+R_0\phi(\E\Delta_k)
   \le\left(u+\frac{R_0\eta^2}{4u}\right)\norm p^2 .
\end{equation}
For \(\eta>0\) choose \(u=\sqrt{R_0}\eta/2\). The coefficient is
\(\sqrt{R_0}\eta=\delta_\kappa^2\). For \(m=1\), \(F=0\) and the
unchanged row costs zero to repair. Applying the same domination
to the vector functional of \(q\) on \(\C\) proves~\eqref{eq:framerisk}
with zero approximation error. The direct frame lemma now gives
\begin{equation}\label{eq:frameestimate}
 \eps\le\frac{1+\sqrt2}{2}\sqrt{R_0(\beta+1/N)}
       +\frac12\big[R_0(R_0-1)(\beta+\kappa/N)\big]^{1/4}
       +\frac1{4\kappa}.
\end{equation}
For one bit \(R_0=1\) and we may let \(\kappa\to\infty\).

\subsection{The cubic curve and the exact key count}

It remains to realize the character bound with a single seed for
all the words. Let \(n=2h\), \(K=\F_{2^h}\), and identify \(K^4\)
with the Pauli
label space by the pairing
\[
 [v,v']=\Tr_{K/\F_2}(v_0v'_2+v_2v'_0+v_1v'_3+v_3v'_1).
\]
A binary basis for the first two coordinates is paired with
its trace-dual basis for the last two. We fix a binary linear
injection \(J_0:\F_2^m\longrightarrow K\). We sample \(t\)
uniformly in a fixed \(b\)-dimensional binary subspace of \(K\)
and independently sample \(w\) uniformly in \(K\). To ensure
injectivity for every seed, we set \(w'=w\) for \(w\ne0\)
and \(w'=1\) for \(w=0\). The entire frame uses the single seed
\(\nu=(t,w)\) through
\begin{equation}\label{eq:curveframe}
               z(\nu,a)=w'J_0(a)(1,t,t^2,t^3).
\end{equation}
The first coordinate ensures injectivity. Each \(K\)-line is totally
isotropic for this pairing, so the labels of the standard basis vectors
give commuting independent generators.
The key length counts fair bits, including both \(w=0\) and \(w=1\),
which give the same \(w'\) and hence the same frame at fixed \(t\).
At \(t=0\) the second coordinate pair is idle. In both examples
of~\eqref{eq:examples}, however, no nonzero Pauli direction commutes
with every frame. Four distinct values of \(t\) give a Vandermonde
basis of \(K^4\), and for any fixed \(a\ne0\) the multipliers
\(w'J_0(a)\) run through all of \(K^\times\). The labels therefore
span the full binary space, whose pairing is nondegenerate.

For fixed \(u\ne0\) and \(a\ne0\) the character equals
\[
 (-1)^{\Tr_{K/\F_2}(w'J_0(a)f_u(t))},\qquad
      f_u(T)=u_2+u_3 T+u_0 T^2+u_1 T^3 .
\]
Since \(u\ne0\), \(f_u\) is a nonzero polynomial of degree at most
three. At a nonroot,
averaging with \(w\) in place of \(w'\) gives zero by nondegeneracy
of the trace pairing. Replacing zero by one can only decrease that
average, since the replaced summand was \(+1\). At most three
choices of \(t\) are roots. Hence the implemented fair-bit law
satisfies~\eqref{eq:framebias} with \(\beta=3\cdot 2^{-b}\).

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
The full key uses \(b\) bits for \(t\), \(h\) for \(w\) and \(m\)
for the mask. To put the column contribution in~\eqref{eq:frameestimate}
on the same scale as the character bound, we set
\(\kappa=2^{2h-b}\). Since \(b\le h\),
\(\beta+1/N\le4\cdot 2^{-b}\) and \(\beta+\kappa/N=4\cdot 2^{-b}\).
With \(R_0=2^{m-1}\) this gives
\[
 \eps\le\frac{1+\sqrt2}{\sqrt2}\cdot 2^{-(b-m)/2}
       +\frac12\cdot 2^{-(b-2m)/4}+\frac14\cdot 2^{-b}
       \le 3\cdot 2^{-(b-2m)/4}.
\]
This proves~\eqref{eq:curve}. The choices \(h=4m\) and \(h=5m\),
both with \(b=3m\), give~\eqref{eq:examples} without padding.

For arbitrary \(n\), let \(h=\lfloor n/2\rfloor\) and
\(b=\lceil n/2\rceil-m\). The hypotheses ensure \(0\le b\le h\).
Use \(2h\) active qubits and, for odd \(n\), one independent
maximally mixed qubit. The partial expectation in Corollary~\ref{cor:padding}
preserves every joint score and the extra qubit costs one private bit.
Thus the private count is \(n-m\), while \(h+b+m=n\) and
\(b-2m=\lceil n/2\rceil-3m\).
This proves~\eqref{eq:exactkey}, with circuit synthesis given in
Section~\ref{sec:framecircuit}.
\end{proof}

\section{Packing all nonzero words}\label{sec:packedproof}

In Theorem~\ref{thm:packed} each nonzero label identifies both seed
and word. This yields an elementary bound for any auxiliary Hilbert space.

\subsection{The labels and their second moment}

Let \(K=\F_{2^n}\), \(L_1=\F_{2^s}\), where \(s=n-m\ge m\).
We fix a binary linear injection \(J_1:\F_2^m\to L_1\) and a
binary linear isomorphism \(\iota:\F_2^m\oplus L_1\to K\).
The seed consists of \(r_0\) uniform in \(K\) and \(t\)
independently uniform in a fixed binary subspace of \(L_1\) of
dimension \(\ell-n-m\). This dimension is between zero and \(s\).
For \(\nu=(t,r_0)\), the labels are
\begin{equation}\label{eq:packedframe}
 x_t(a)=\iota(a,tJ_1(a)),\qquad
 z(\nu,a)=(x_t(a),r_0 x_t(a))\in K^2 .
\end{equation}
The pairing on this space is \(\Tr_{K/\F_2}(xz'+zx')\)
on \((x,z),(x',z')\).
Trace-dual coordinates identify this with the binary Pauli pairing.
Each seed gives an injective binary linear map into a totally isotropic
\(K\)-line. Moreover every label with \(a\ne0\) determines \emph{both}
the seed and the word. Inverting \(\iota\) gives \(a\) and
\(tJ_1(a)\), hence \(t\) by division. Dividing the second coordinate
by the nonzero first coordinate recovers \(r_0\).
The \(n\) slope bits and \(\ell-n-m\) subspace bits give
\(D_1=2^{\ell-m}\) equiprobable seeds. The remaining \(m\)
independent bits supply the mask in~\eqref{eq:framewords}.

Set \(\gamma_{\rm p}=N/D_1=2^{n+m-\ell}\). For \(L=A,F\) or either transpose,
and every fixed positive block \(G\) on an arbitrary auxiliary space,
write \(\Tr_N G=\sum_iG_{ii}\). Then
\begin{equation}\label{eq:packedmoment}
       \E(L\otimes I)G(L\otimes I)
                \le \gamma_{\rm p} I_N\otimes\Tr_N G .
\end{equation}
Indeed, averaging the mask in~\eqref{eq:framewords} leaves a sum of
Pauli conjugations with coefficient \(1/D_1\). By injectivity each
label occurs at most once. Since each summand is positive we may
extend to all labels. The full sum is \(N I_N\otimes\Tr_N G\),
as is seen by expanding \(G\) in the physical Pauli basis. The sum
of each nonconstant character vanishes. This calculation involves
only the finite physical matrix indices.

\subsection{A direct repair by the absolute value}

Mask orthogonality and disjointness also give
\[
 J_L=D_1^{-1}\sum_z\ket{D_z}\langle D_z\rvert
      \preceq\gamma_{\rm p}\id ,
\]
summing over the labels for \(L\), since \(D_z/\sqrt N\) are orthonormal.
Apply~\eqref{eq:endall} with \(\lambda=\sqrt{\gamma_{\rm p}}\),
multiplying each test by the phase making the pairing nonnegative.
The diagonal and mixed bounds are
\(\sqrt{\gamma_{\rm p}}\,\bn(p)\norm p\) and
\(\sqrt{\gamma_{\rm p}}\,\cn(q)\norm p\), respectively. Including the
exchanged bounds gives \(a_{\rm d}=a_{\rm o}=\sqrt{\gamma_{\rm p}}\).
For the product, \eqref{eq:jointsecond} on~\eqref{eq:framebounds}
gives \(\E D_X^2\preceq\gamma_{\rm p}\kappa I\).
This second moment lets us use the explicit majorant
\(D'=|D_X|\) in~\eqref{eq:framerepair}.
Since \(1-(1+u)^{-1/2}\le u\) for \(u\ge0\), we have
\((I-E_X)^2\le D_X^2\). The diagonal action commutes with \(P\le R_0 I\),
so
\[
 \E\norm{\widetilde p-p^\circ}^2
       \le R_0\,\E\ip p{D_X^2p}
       \le R_0\gamma_{\rm p}\kappa\norm p^2 .
\]
The same holds for \(q\). Thus \(\delta_\kappa=\sqrt{R_0\gamma_{\rm p}\kappa}\)
works in~\eqref{eq:framerisk}, with no approximation error.

\begin{proof}[Proof of Theorem~\ref{thm:packed}]
Equation~\eqref{eq:framecombine} now reads
\begin{equation}\label{eq:packedbound}
       \eps\le\sqrt{\gamma_{\rm p}}+\tfrac12\sqrt{R_0\gamma_{\rm p}\kappa}
                                  +\frac1{4\kappa}.
\end{equation}
Writing \(g=\ell-n-2m>0\), we have \(R_0\gamma_{\rm p}=2^{-g-1}\).
The last two terms have the same order for the choice
\(\kappa=(R_0\gamma_{\rm p})^{-1/3}\ge1\).
Since \(0<\gamma_{\rm p}\le1\) and \(R_0\ge1\),
\(\sqrt{\gamma_{\rm p}}\le(R_0\gamma_{\rm p})^{1/3}\).
The right side of~\eqref{eq:packedbound} is at most
\(\tfrac74(R_0\gamma_{\rm p})^{1/3}\le 2\cdot 2^{-g/3}\).
This proves~\eqref{eq:packed} without using modular conjugation.
\end{proof}

\subsection{Comparison with the global estimates}\label{sec:frameglobal}

The small constants in~\eqref{eq:curve} and~\eqref{eq:packed} come
from direct repairs. For comparison, the same frames also allow a
different tradeoff by Section~\ref{sec:cost}. Its cost bound
\eqref{eq:obstruction} fixes the comparison parameter at the scale
\(1/\sqrt r\). We may allow a larger parameter here.

\paragraph{Cubic frame.}
On the \(2h\) active qubits the dimension is \(N_{\rm act}=2^{2h}\).
Apply~\eqref{eq:framepauli} on this space, retaining the raw
seed multiplicities. Both word counts satisfy \(j_L\le R_0\).

With \(\Pi_{\rm act}(X)=(\Tr X)I/N_{\rm act}\), the eigenvalues
of \(N_{\rm act}\Pi_{\rm act}+\id\) are \(N_{\rm act}+1\) on \(I\)
and \(1\) on its orthogonal complement. Hence both lists satisfy
\eqref{eq:axiom} with
\[
 \lambda_{\rm c}^2=R_0\max\{1/N_{\rm act},\beta\}
                =3\cdot 2^{m-1-b},
 \qquad \beta=3\cdot 2^{-b},\quad 0\le b\le h .
\]
The comparison principle~\eqref{eq:criterion} gives
\begin{equation}\label{eq:curveglobal}
          \eps\le 374\sqrt{3/2}\cdot 2^{-(b-m)/2}.
\end{equation}
For odd \(n\) we first trace out the appended qubit in the splitter
as in the proof of Theorem~\ref{thm:cubic}. A nonidentity Pauli
supported only on that qubit would have eigenvalue \(j_L\) on the
enlarged space. With \(h=\lfloor n/2\rfloor\) and
\(b=\lceil n/2\rceil-m\), we have \(\ell=n\) and
\((b-m)/2\ge(1/4-\alpha)n\) for \(m=\lfloor\alpha n\rfloor\).
This gives exponential decay for every fixed
\(0<\alpha<1/4\). The factor \(374\sqrt{3/2}\) can make the estimate
weaker at finite lengths.

\paragraph{Packed frame.}
The covariance bound \(J_L\preceq\gamma_{\rm p}\id\) above uses
\(N=2^n\) and \(\gamma_{\rm p}=N/D_1\) from~\eqref{eq:packedmoment}.
The parameter of~\eqref{eq:axiom} is therefore
\(\lambda_{\rm p}=\sqrt{\gamma_{\rm p}}\) by~\eqref{eq:cov}.
Consequently
\begin{equation}\label{eq:packedglobal}
          \eps\le374\lambda_{\rm p}=374\cdot 2^{-(\ell-n-m)/2}.
\end{equation}
This argument works whenever \(s\ge m\) and \(0\le\ell-n-m\le s\).
The strict condition \(g=\ell-n-2m>0\) enters the direct optimization
in Theorem~\ref{thm:packed}. Wherever both estimates apply, the
key and ciphertext laws agree, so one may take the smaller bound.

\section{Uniform Clifford circuits for the two frames}\label{sec:framecircuit}

The two frames differ in their labels, but in both cases the
first half of a label determines the word. This lets us implement
the syndrome measurement by the same Clifford construction.
We track the signs explicitly because the decoder must recover
the specified syndrome without spending any further key bits.

Let \(d\) be the active qubit count. It equals \(n\) except for
the odd-length cubic construction, where \(d=n-1\).
Construct the fields by Section~\ref{sec:fields}. Repeated squaring
evaluates the absolute trace and its nondegenerate pairing
(Section~\ref{sec:keys}). Elimination gives the trace-dual basis.
Take initial basis vectors for the injections and subspaces, and
concatenation for \(\iota\) in~\eqref{eq:packedframe}. All choices
are public and deterministic.

To pass from field coordinates to a circuit, write
\((x_i,z_i)\in\F_2^d\oplus\F_2^d\) for the \(i\)-th generator
label. In~\eqref{eq:curveframe} the first field coordinate is injective
in the word, and in~\eqref{eq:packedframe} the \(X\) coordinate
recovers the word. Thus the \(x_i\) are linearly independent.
We complete them to the columns of an invertible binary matrix \(T\).

The phase layer requires a symmetric binary matrix \(D\)
satisfying \(Dx_i=z_i\). Equivalently, the first \(m\) columns
of \(T^\tp D T\) must be \(T^\tp z_i\). Its leading square
is symmetric because commutation gives \(x_i\cdot z_j=x_j\cdot z_i\).
We complete the matrix by symmetry with zero remaining diagonal
block and conjugate back by \(T^{-1}\) and its transpose.

Let \(L_T\ket u=\ket{Tu}\). Each diagonal one of \(D\) contributes
a phase gate \(\diag(1,\ii)\), and each strictly upper triangular
one contributes a controlled \(Z\). Let \(D_{\rm ph}\) be their
product. With \(H\) the Hadamard gate, set
\[
 \mathcal U=D_{\rm ph} L_T (H^{\otimes m}\otimes I),\qquad
 \gamma(x)=\sum_j D_{jj}x_j+2\sum_{j<l}D_{jl}x_jx_l\pmod4 .
\]
The phase at \(\ket u\) is \(\ii^{\gamma(u)}\).
Expanding the binary sum gives
\(\gamma(u+x)-\gamma(u)=\gamma(x)+2u^\tp Dx\pmod4\).
Consequently
\[
 D_{\rm ph}X^xD_{\rm ph}^*=\ii^{\gamma(x)} X^x Z^{Dx},\qquad
 \mathcal U Z_i\mathcal U^*=(-1)^{\sigma_i}D_{(x_i,z_i)},\qquad
 \sigma_i=\frac{\gamma(x_i)-\sum_j(x_i)_j(z_i)_j}{2}\pmod2 .
\]
Here \(Z_i\) acts on input qubit \(i\). The numerator is even since
\(x_i^\tp D x_i=x_i\cdot z_i\) over \(\F_2\). In particular the
canonical Hermitian Pauli convention fixes the sign without an
additional secret bit.

For \(y=x+e\) the encoder prepares the prefix \(y+\sigma\)
and an independent uniform suffix of \(d-m\) private bits.
Applying \(\mathcal U\) produces a uniform element of an
orthonormal basis for the desired syndrome
space. Its density is \(2^{m-d}Q_{\nu,y}\) on the active register.
The decoder applies \(\mathcal U^*\), reads the prefix and adds
\(\sigma+e\) to recover \(x\). In the odd case the encoder appends
the independent mixed qubit and the decoder ignores it.
The total number of private bits is \(s\) and none is revealed.
Binary elimination
implements \(L_T\) by \(O(d^2)\) controlled NOTs and swaps. Together
with the phase layer and Hadamards this uses \(O(n^2)\) Clifford
gates. Computing the labels, the matrix completion and the signs
takes polynomial classical time.

\section{Scope and open questions}\label{sec:open}

All unconditional bounds concern one fresh key and one ciphertext,
with full key release after the split.

Repeated encryption under one key, several copies of a challenge and
batches of distinct challenges define different experiments.
Appendix~\ref{sec:application} treats a computational transformation
for a single ciphertext. We make no claim about key reuse.

\paragraph{A shorter key for joint recovery.}
For \(d=\max\{m,s\}\), Appendix~\ref{sec:phase} gives
\eqref{eq:jointbound} with \(2n+m+2d\) key bits. At
\(s=m+2\lambda+4\) it gives both bounds of Theorem~\ref{thm:joint}
with \(7m+8\lambda+16\) bits and polynomial-time field preparation.

At these lengths, how short can a key be while retaining both
guarantees? The distinguishing converse alone gives \(\ell\ge n-O(1)\).
It does not determine the cost of the additional recovery guarantee.

Corollary~\ref{cor:padding} gives exponential decay with fewer than
\(n\) key bits at every fixed rate below one. The thresholds \(1/6\)
and \(1/4\) in~\eqref{eq:exactkey} and~\eqref{eq:curveglobal}
describe two explicit bounds for the same cubic frame at \(\ell=n\).
Padding by \(n-d\) qubits costs a factor \(2^{(n-d)/2}\) in the
advantage scale.

\paragraph{Two receivers at the optimal scale.}
For each fixed \(0<\alpha<1\), \(m=\lfloor\alpha n\rfloor\), can
one achieve both
\[
        \ell\le n
        \qquad\text{and}\qquad
        \eps=\Theta(2^{-(n-m)/2})
\]
for two commuting receivers? Equation~\eqref{eq:bits} forces
\(\ell\ge n-O(1)\) at this scale. The finite-search lists of
Appendix~\ref{sec:many} attain it at or below \(n\) bits only under
a much larger receiver threshold, with no polynomial bound on
description length or synthesis time.

Can one keep the upper bound with \(\ell\le n\) and an absolute
prefactor as the rate tends to \(1/2\) or to \(1\)? In the latter
case we take \(s\to\infty\). The target is then exponential in \(s\),
since~\eqref{eq:lower} rules out exponential decay in \(n\).
Theorem~\ref{thm:successive} attains the leading key coefficient
when \(s=o(n)\) tends to infinity. Even a uniform \(\ell\le n+O(s)\)
at the optimal scale, with absolute constants across all rates,
would improve~\eqref{eq:high}. For a single fixed rate,
\(n+O_\alpha(s)\) already follows from any linear bound.

\appendix

\section{Second moments on positive inputs}\label{sec:positive}

This appendix supplies both the direct cubic estimate and the
comparison principle. We keep two coefficients separate throughout.
For a random Hermitian array \(G\) suppose that a weighted Hermitian
list \(H\) satisfies, in Hilbert--Schmidt order,
\begin{equation}\label{eq:twoorders}
 J_G\preceq J_H,\qquad T_H\preceq c_0 N\Pi+c_1\id,\qquad c_0,c_1\ge0 .
\end{equation}
The maps are those of~\eqref{eq:axiom}. That hypothesis is the case
\(c_0=c_1=\lambda^2\). Only Appendices~\ref{sec:tail} and~\ref{sec:finish}
need it for both arrays \(A,F\) together with \(\E P=I\).
Use Haagerup \(L_p\) as in Section~\ref{sec:duality}. The functional
\(\Tr\) on \(L_1\) imposes no trace on the receiver algebra.

\subsection{The sign in the comparison}

For \(B\in L_2(M_N\bar\otimes\mathcal D)\) write
\[
 B_0=\Tr_N B=\sum_i B_{ii},\qquad
 \mathcal L_c(B)^2=c_0\norm{B_0}_2^2+c_1\norm B_2^2 .
\]
Tensor identities on \(\mathcal D\) are suppressed.

\begin{lemma}[Positive inputs]\label{lem:positive}
Under~\eqref{eq:twoorders}, for positive \(B,C\) in this \(L_2\)
and for \(G\) or its transpose,
\begin{equation}\label{eq:moment}
 \begin{aligned}
 0\le \E\Tr(BGBG)&\le\mathcal L_c(B)^2,\\
 0\le \E\Tr(BGCG)&\le2\mathcal L_c(B)\mathcal L_c(C).
 \end{aligned}
\end{equation}
In particular~\eqref{eq:axiom} gives these bounds with
\(\mathcal L_c(B)=\lambda(\norm{B_0}_2^2+\norm B_2^2)^{1/2}\).
\end{lemma}
\begin{proof}
Positivity lets us compare the quadratic forms even in the
presence of the auxiliary algebra. Indeed, for Hermitian \(H\),
\(\Tr(BHCH)=\norm{B^{1/2}HC^{1/2}}_2^2\).
This is a nonnegative quadratic form on the real space of Hermitian
matrices. In an orthonormal Hermitian basis the coordinates of \(H\)
are real. Thus \(J_G\preceq J_H\) bounds the expectation of the form
by the sum over the list, even with the auxiliary algebra present.
For \(C=B\) the latter sum is
\[
 \ip B{(T_H\otimes\id)B}_{L_2}
       \le c_0\norm{\Tr_N B}_2^2+c_1\norm B_2^2 .
\]
Here we tensor the second inequality in~\eqref{eq:twoorders} with the
identity on \(L_2(\mathcal D)\). For the mixed bound we apply
the diagonal estimate to \(uB+u^{-1}C\), \(u>0\).
Discarding the two nonnegative diagonal terms on the left
bounds twice the mixed term by
\((u\mathcal L_c(B)+u^{-1}\mathcal L_c(C))^2\).
Minimization proves the claim, including the zero case by continuity.
Transposition conjugates both orders by the unitary
\(X\mapsto X^\tp\) on \(M_N\), which fixes \(\Pi\) under conjugation.
\end{proof}

For the Pauli list the diagonal calculation has a useful explicit
form. Write \(B_v=\sum_{ij}(D_v)_{ji}B_{ij}\), so
\(B=N^{-1}\sum_v D_v\otimes B_v\) and
\(\sum_v\norm{B_v}_2^2=N\norm B_2^2\). Then
\begin{equation}\label{eq:realign}
 \sum_u w(u)\Tr(BD_u C D_u)=
                 \frac1N\sum_v f(v)\Tr(B_v C_v).
\end{equation}
When \(C=B\), each coefficient \(f(v)\) multiplies a square.
This explains why an upper bound alone suffices, even for
the large negative character in~\eqref{eq:characters}.

\subsection{The change in a row square}

For rows \(X_i\in M_{1,e}(\mathcal D)\) write \(X=[X_1\ \cdots\ X_N]\),
\(L=XX^*,\ V_X=\sum_iX_i^*X_i\). In~\eqref{eq:jointgram} take
\(W_k=P_k^{1/2}\), \(Z_{ki}=\sum_j(W_k)_{ij} X_j\), so
\begin{equation}\label{eq:fluct}
 D_{Xk}=\sum_i Z_{ki}Z_{ki}^*-L=X(F_k^\tp\otimes I_e)X^* .
\end{equation}
If \(F\) satisfies~\eqref{eq:twoorders}, then for \(R\in L_2(\mathcal D)_+\),
\begin{equation}\label{eq:weighted}
 \E\Tr(RD_{Xk}RD_{Xk})\le
 \Tr\!\left[R^2\left(c_1 L^2+c_0\sum_i X_i V_X X_i^*\right)\right].
\end{equation}
With equal coefficients the parenthesis is \(\lambda^2 G_X\),
\(G_X=L^2+\sum_i X_i V_X X_i^*\). Apply~\eqref{eq:moment} to
\(B=X^*RX\), \(G=F^\tp\), with auxiliary algebra \(M_e(\mathcal D)\).
Cyclicity gives exactly the left side.
For the two terms on the right,
\[
 \begin{aligned}
 \norm B_2^2&=\Tr(RLRL)\le\Tr(R^2L^2),\\
 \norm{B_0}_2^2&=\sum_{ij}\Tr(RX_iX_j^*RX_jX_i^*)
                 \le\Tr\Big(R^2\sum_i X_i V_X X_i^*\Big).
 \end{aligned}
\]
Both inequalities follow by bounding twice a real inner product by
the sum of squared norms. In the second inequality the two
vectors are \(RX_iX_j^*\) and \(X_iX_j^*R\), and we interchange
\(i,j\) in one of the two sums.

\subsection{A positive majorant with small mean}

We need an operator inequality after weighting the rows. A bound
on \(\E\Tr(RD_k RD_k)\) does not directly control
\(\norm{\E D_k^2}\). We will pay only for the excess over a fixed
positive allowance.

\begin{lemma}[Weighted excess]\label{lem:excess}
Let \(D_k=D_k^*\in\mathcal D\) have finite law, and let
\(G\in\mathcal D\) be positive and boundedly invertible. Suppose
\[
 \E\Tr(RD_kRD_k)\le\eta^2\Tr(R^2G)\qquad
                       (R\in L_2(\mathcal D)_+).
\]
For each \(u>0\) there exist \(\Delta_k\in\mathcal D_+\) satisfying
\begin{equation}\label{eq:excess}
       D_k\le uG+\Delta_k,\qquad \E\Delta_k\le\frac{\eta^2}{4u}I .
\end{equation}
\end{lemma}
\begin{proof}
We first estimate the cost of the excess for one normal state
with density \(\rho\in L_1(\mathcal D)_+\). A separation argument
will then give the same operator bound for all states at once.
For the dual estimate the choice
\[
 R=G^{-1/2}(G^{1/2}\rho G^{1/2})^{1/2}G^{-1/2}
\]
gives \(RGR=\rho\) and \(\Tr(R^2G)=1\). For every \(0\le\rho_k\le\rho\)
we can write
\begin{equation}\label{eq:orderfactor}
 \rho_k=R^{1/2}J_kR^{1/2},\qquad
                0\le J_k\le R^{1/2}GR^{1/2}.
\end{equation}
Indeed \(x\rho^{1/2}\mapsto x\rho_k^{1/2}\), \(x\in\mathcal D\),
is contractive in \(L_2\) by domination. Its continuous extension,
set to zero on the orthogonal complement of its closed domain,
commutes with left multiplication since the domain is reducing.
It is right multiplication by a contraction in \(\mathcal D\).
Hence \(\rho_k=\rho^{1/2}T_k\rho^{1/2}\) for a positive contraction
\(T_k\) in \(\mathcal D\). The right polar decomposition
\(RG^{1/2}=\rho^{1/2}U\) has \(UU^*\) equal to the support of \(\rho\).
Taking \(J_k=R^{1/2}G^{1/2}U^*T_kUG^{1/2}R^{1/2}\)
proves~\eqref{eq:orderfactor} even for a nonfaithful state.

Now \(\Tr J_k^2\le\Tr(J_kR^{1/2}GR^{1/2})=\Tr(\rho_kG)\).
With \(z=\E\Tr(\rho_kG)\), we pair \(J_k\) with
\(R^{1/2}D_kR^{1/2}\) in \(L_2\). Cauchy--Schwarz and the
hypothesis give
\begin{equation}\label{eq:dualexcess}
 \E\Tr\big(\rho_k(D_k-uG)\big)\le \abs{\eta}\sqrt z-uz
                                    \le\frac{\eta^2}{4u}.
\end{equation}

Apply~\eqref{eq:framehb} to \(D_k-uG\) with functional \(\rho\).
Every dominated positive functional is normal by domination, so the
dual maximum ranges precisely over \(0\le\rho_k\le\rho\) in \(L_1\).

It remains to find a single family of majorants that works for
all the states. Consider the set of self-adjoint \(Y\) for which
\(Y\ge\E\Delta_k\) with \(\Delta_k\ge0,\ \Delta_k\ge D_k-uG\).
This convex set is ultraweakly closed. On a ball of radius \(b\)
every witness has norm at most \(b/\mu_k\) after zero masses are
removed. The constraints are ultraweakly closed, so projecting the
compact product of the corresponding balls gives compactness on
each ball. The claim follows by Krein--\v Smulian on the
self-adjoint dual space.
If \(\eta^2I/(4u)\) were outside, strict separation and upward closure
would give a normal state whose infimum on this set exceeded
\(\eta^2/(4u)\). For that state the scalar infimum formula, applied
independently at each of the finitely many keys, contradicts
\eqref{eq:dualexcess}.
\end{proof}

\subsection{Mixed and diagonal estimates}\label{sec:mixed}

Suppose~\eqref{eq:twoorders} holds and set \(\sigma=\sqrt{c_0+c_1}\).
For bounded \(D_k\in\B\) and \(D=\E[G_k\otimes D_k]\) we claim
\begin{align}
 \abs{\ip y{Dz}}&\le\sqrt2\,\sigma\,\cn_+(y)\bn_+(z)
                    \norm{\E D_kD_k^*}^{1/2},\label{eq:mixed}\\
 \abs{\ip y{Dy}}&\le\sigma\,\cn_+(y)^2
                       \quad\text{if }\norm{D_k}\le1.\label{eq:diag}
\end{align}
Both bounds hold with algebras exchanged. For~\eqref{eq:axiom}
the respective coefficients are \(2\lambda,\sqrt2\,\lambda\).

The order of the product in the first bound comes from realizing
the two vectors in \(L_2(\mathcal D)\), with \(\B\) acting on
the left and \(\C\) on the right. To obtain this realization
for an arbitrary representation, we decompose \(\HH\) into
cyclic reducing subspaces for \(\B\). A summand with cyclic vector \(\xi\)
and normal vector functional \(\phi\) has the GNS embedding
\(x\xi\mapsto x\phi^{1/2}\) into \(L_2(\B)\). Together these embeddings
give a reducing subspace of
\(L_2(\B)\otimes\ell_2(I_0)\) for an index set \(I_0\).
Extending the commutant operators by zero on the complement places
them in the amplified commutant, the right copy of \(\B\) tensored
with \(B(\ell_2(I_0))\). We identify the multiplicity space with
a fixed row of Hilbert--Schmidt matrices, using basis transpose
for right multiplication. This gives the claimed realization in
a row corner of
\(L_2(\mathcal D)\), where
\(\mathcal D=\B\bar\otimes B(\ell_2(I_0))\). The original row
bounds persist, including for a nonseparable multiplicity space.

Apply~\eqref{eq:jointinput} with \(c=1\) to an attaining row
for \(z\), giving both squares at most \(I\) and squared input cost
\(\bn_+(z)^2\). In the polar decomposition of the column of
\(L_2\) entries of this new input, we can absorb the partial
isometry into the rows while preserving both bounds. For \(y\)
we take adjoints to do the same for the right action. Renaming
the resulting single entries gives
\begin{equation}\label{eq:weightedvectors}
 z_i=X_i R^{1/2},\qquad y_i=L^{1/2}Y_i,\qquad
 \Tr R=\bn_+(z)^2,\qquad \Tr L=\cn_+(y)^2 ,
\end{equation}
where \(R,L\in L_1(\mathcal D)_+\) and
\(\sum_i X_iX_i^*,\sum_i X_i^*X_i\le I\), likewise for \(Y\).

To leave the key-dependent operator next to the left weight,
we divide the right weight equally between two rows. For
\(U=[X_i R^{1/4}]_i\) let \(B=U^*U\). Then
\[
 \norm{B_0}_2^2\le\Tr R,\qquad
 \norm B_2^2=\left\|\sum_i X_i R^{1/2}X_i^*\right\|_2^2\le\Tr R .
\]
Indeed \(0\le B_0\le R^{1/2}\), and the square of the sum in the
second expression is bounded by \(\sum_i X_i R X_i^*\) by row
contractivity. Taking the trace and applying the column bound
gives the second inequality.
The same estimates hold for \(V=[Y_i R^{1/4}]_i\) with the
\emph{same} \(R\). Cyclicity in~\eqref{eq:weightedvectors} gives
\[
 \ip y{Dz}=\E\Tr(L^{1/2}D_k\,U G_k^\tp V^*).
\]
The first factor \(L^{1/2}D_k\) has mean squared \(L_2\) norm at most
\(\Tr L\,\norm{\E D_kD_k^*}\). The other factor has mean squared
norm at most \(2\sigma^2\Tr R\) by~\eqref{eq:moment} on \(U^*U,V^*V\).
Cauchy--Schwarz proves~\eqref{eq:mixed}.

For~\eqref{eq:diag} the weight comes from the left, so we set
\(Z=[L^{1/4}Y_i]_i\). Here \(ZZ^*\le L^{1/2}\) and
\(\Tr_N(Z^*Z)=\sum_iY_i^*L^{1/2}Y_i\) has square bounded by
\(\sum_i Y_i^*LY_i\) by the column bound. Thus
\(\mathcal L_c(Z^*Z)^2\le\sigma^2\Tr L\). Pair
\(L^{1/4}D_kL^{1/4}\) with
\(ZG_k^\tp Z^*\). H\"older bounds the
first norm by \((\Tr L)^{1/2}\), and the diagonal part
of~\eqref{eq:moment} bounds the second mean squared norm by
\(\sigma^2\Tr L\). This proves~\eqref{eq:diag}.

Under~\eqref{eq:axiom}, in the split of Lemma~\ref{lem:aligned},
\(\bn_+(p)^2,\cn_+(q)^2\le5/4\). Using~\eqref{eq:diag} on the
two diagonal terms and~\eqref{eq:mixed} on the cross terms gives
\begin{equation}\label{eq:splitbound}
                 \re\ip v{Tp+Sq}\le10\lambda .
\end{equation}
Here \(2(\sqrt2+2)(5/4)<10\).

\subsection{The Tomita pairing on positive blocks}\label{sec:framepair}

Let \(\mathcal A\) be a von Neumann algebra on a Hilbert space
\(\mathcal L\) with vector \(\eta\ne0\). For pairings between
\(\mathcal A\) and \(\mathcal A'\), we may reduce to a cyclic
separating vector. Let \(e,f\) project onto
\(\overline{\mathcal A'\eta},\overline{\mathcal A\eta}\), respectively.
Then \(e\in\mathcal A,\ f\in\mathcal A'\) and \(e\eta=f\eta=\eta\).
On \(ef\mathcal L\) we restrict \(e\mathcal A e\) and
\(f\mathcal A'f\). Each has cyclic vector \(\eta\), since, for
example, \(\overline{e\mathcal A e\eta}=ef\mathcal L\).
They commute, so \(\eta\) separates the first. For \(a\in\mathcal A\)
and \(b'\in\mathcal A'\),
\[
 \ip\eta{(eae)(fb'f)\eta}=\ip\eta{ab'\eta}.
\]
These compressions preserve positivity, norm upper bounds for
positive blocks and partial trace inequalities. For \(\eta=0\) take all forms to be zero.

By the Tomita conjugation theorem~\cite{Hiai}, the closure of
\(a\eta\mapsto a^*\eta\) in this representation has polar decomposition
\(\mathfrak{J}\Delta_\eta^{1/2}\), where \(\mathfrak{J}\) is an antiunitary involution fixing
\(\eta\) and carrying the first algebra onto its commutant. The map
\(a\mapsto\Delta_\eta^{1/4}a\eta\) on positive elements generates
Araki's natural cone by closure. We use its inner product
\begin{equation}\label{eq:tomitapair}
 s_\eta(a,b)=\ip\eta{a^*\mathfrak{J}b^*\mathfrak{J}\eta}
       =\ip{\Delta_\eta^{1/4}a\eta}{\Delta_\eta^{1/4}b\eta}.
\end{equation}
Indeed \(\mathfrak{J}b^*\mathfrak{J}\eta=\Delta_\eta^{1/2}b\eta\). Thus \(s_\eta\) is positive
semidefinite,
\(s_\eta(a,a)\le\norm{a\eta}\norm{a^*\eta}\), and
\(s_\eta(a,\mathfrak{J}b'^*\mathfrak{J})=\ip\eta{a^*b'\eta}\).

For blocks set \(\mathcal S_\eta(G,H)=\sum_{ij}s_\eta(G_{ij},H_{ij})\).
Besides Cauchy--Schwarz we have
\begin{equation}\label{eq:tomitapos}
 \mathcal S_\eta(G,H)\ge0\quad(G,H\ge0),\qquad
 \mathcal S_\eta(G,G)\le\ip\eta{(\Tr_N G^2)\eta}\quad(G=G^*).
\end{equation}
For the first assertion we place \(G\) on the first of two physical
matrix indices and \((\mathfrak{J}H_{ij}\mathfrak{J})_{ij}\) on the second, with a common
auxiliary space. The latter is positive by conjugation with the
antiunitary acting as \(\mathfrak{J}\) on each component. These positive
operators commute. Their product on
\(\sum_i\ket{i,i}\otimes\eta\) has quadratic form
\(\sum_{ij}\ip\eta{G_{ij}\mathfrak{J}H_{ij}\mathfrak{J}\eta}=\mathcal S_\eta(G,H)\)
by interchanging \(i,j\). Summing the scalar estimate and using
\(2xy\le x^2+y^2\) and \(G_{ij}^*=G_{ji}\) proves the second assertion.

For example, fix \(0\le G\le\kappa I\), \(\Tr_N G\le I\), and put
\(f(z)=s_\eta(\Tr_N(D_zG),\Tr_N(D_zG))\). Expanding in the orthogonal
Pauli basis and using \(D_uD_zD_u=(-1)^{[u,z]}D_z\) gives
\begin{equation}\label{eq:framefourier}
 N^{-2}\sum_z(-1)^{[u,z]}f(z)=N^{-1}\mathcal S_\eta(G,D_u G D_u)\ge0 .
\end{equation}
The zero coefficient is at most \(\kappa\norm\eta^2/N\) by
\eqref{eq:tomitapos}, and all coefficients sum to \(f(0)\le\norm\eta^2\).
For the frame law~\eqref{eq:framebias}, Fourier inversion followed by
mask orthogonality therefore gives, for \(L=A,F\) or either transpose,
\begin{equation}\label{eq:framevar}
 \E s_\eta(H_L,H_L)\le j_L(\beta+\kappa/N)\norm\eta^2,\qquad
 H_L=\Tr_N(LG).
\end{equation}
Indeed each nonzero word contributes one average of \(f\) and the
product and transpose signs square to one.

\section{Approximating the tail by a second row}\label{sec:tail}

Assume \(\E P=I\) and~\eqref{eq:axiom} for both \(A,F\).
Write \(W_k=P_k^{1/2}\). Normalizing a weighted row tests its
fluctuation on a vector depending on the very same key.
Even a scalar row of unit norm illustrates the cost.

At a key of mass \(\mu\), let the row entries form a unit
vector in the range of \(P_k\). With \(c=M/2\) the quantity
\(\sum_i Z_{ki}^*D_{Xk}^2 Z_{ki}\) then equals \(c(c-1)^2\).
A uniform \(O(1/r)\) bound on the expected value of this third
moment would force \(\mu c(c-1)^2=O(1/r)\), hence at least
\(3n-2s-O(1)\) bits for \(m\ge2\).

To avoid this third moment we isolate the part with large dual
norm and approximate it by a second row on a small input. The row
may vary with the key. Its input must be fixed before the key is
drawn for the mean order estimate in~\eqref{eq:excess} to apply.
Throughout the argument we assume \(0<\lambda\le1\). The probability
cap covers larger values.

\begin{lemma}[Tail approximation]\label{lem:tail}
Let \(\norm p\le1\) and let \(y_0\) be the Hilbert metric projection
of \(p\) onto \(\{\cn\le1/\sqrt\lambda\}\). There is a fixed vector
\(\xi_1\) and, at each key, a family of rows over \(\B\) of total
row square at most \(I\) representing \(g_1=g_{1k}\) on \(\xi_1\),
such that
\begin{equation}\label{eq:tail}
 \norm{\xi_1}^2\le99\lambda\norm p^2,\qquad
 \E\norm{W_k(p-y_0)-g_1}^2\le24\lambda .
\end{equation}
The assertion holds also with the algebras interchanged.
\end{lemma}

\begin{proof}
\noindent\emph{Projection budget.}
We decompose the residual by projecting onto successively larger
balls in the opposite row norm. For integers \(i\ge0\) let
\(\rho_i=8^i/\sqrt\lambda\). Starting with \(w_0=p\), we project
\(w_i\) onto \(\{\cn\le\rho_i\}\) to obtain \(y_i\) and put
\(w_{i+1}=w_i-y_i\). The projection inequality makes \(y_i\)
maximize the real pairing with \(w_{i+1}\) on the ball.
By duality and telescoping,
\[
 \re\ip{y_i}{w_{i+1}}=\rho_i\bn(w_{i+1}),\qquad
 \sum_{i\ge0}\norm{y_i}^2+2\sum_{i\ge0}\rho_i\bn(w_{i+1})\le\norm p^2.
\]
The process ends since \(\cn(w_i)\le\sqrt N\norm{w_i}\le\sqrt N\).
For \(i\ge1\) set \(u_i=\norm{y_i}\) and \(m_i=\rho_i\bn(y_i)\).
The triangle inequality on the two consecutive residuals gives
\begin{equation}\label{eq:budget}
 \sum_{i\ge1}u_i^2\le1,\qquad \sum_{i\ge1}m_i\le(9/2)\norm p^2,\qquad
 \bn(p-y_0)\le\sqrt\lambda/2 .
\end{equation}
In particular \(\sum_{i\ge1}\bn_+(y_i)^2\le1+(9/2)^2/64<2\).

\smallskip
\noindent\emph{Weighting each scale.}
We omit zero pieces while retaining the original indices.
Rescaling an attaining \(\B\)-factorization of \(y_i\) so that
its input has squared norm \(\lambda m_i\) gives a row square
at most \(\ell_i I\), where
\(\ell_i=\bn(y_i)^2/(\lambda m_i)=m_i/64^i<1/8\).
Apply~\eqref{eq:jointinput} with \(c=\lambda m_i/u_i^2\).
The input \(\eta_i\) now has squared norm \(2\lambda m_i\),
the column square is at most \(u_i^2I/(\lambda m_i)\), and the
row bound \(\ell_i I\) persists.

Applying \(W=W_k\) to the coordinate index and concatenating
horizontally gives \(Z_i\). Thus \(Z_iZ_i^*=L_i+D_i\)
with \(L_i\le\ell_i I\)
as in~\eqref{eq:fluct}. The right side of~\eqref{eq:weighted} is bounded
by \(d_i^2\Tr R^2\), where
\[
 d_i^2=\lambda^2\ell_i^2+u_i^2/\rho_i^2,\qquad
 \sum_{i\ge1}\rho_i^2d_i^2\le1+(9/2)^2/64 .
\]
Indeed \(\lambda\ell_i u_i^2/m_i=u_i^2/\rho_i^2\).
A piece will be paired with earlier pieces at several different
scales. At each retained \(i\ge1\) we therefore consider all
dyadic allowances \(u=2^{-h}\) for integers \(h=0,\ldots,i-1\),
starting at \(u=1\). Lemma~\ref{lem:excess} with \(G=I\)
and \(\eta=d_i\ge0\) gives a choice of majorants satisfying
\begin{equation}\label{eq:allowances}
 D_i\le2^{-h}I+\Delta_{i,h},\qquad
       \Delta_{i,h}\ge0,\qquad \E\Delta_{i,h}\le2^h d_i^2 I/4 .
\end{equation}

\smallskip
\noindent\emph{Backward recursion.}
To obtain decay in every off-diagonal Gram block, include all
allowances in one normalization, starting from the last piece.
\begin{equation}\label{eq:back}
 \begin{gathered}
 S_i=\sum_{h=0}^{i-1}2^{-2h}\Delta_{i,h}+\sum_{j>i}2^{3(j-i)}H_j,\\
 C_i=(I+S_i)^{-1/2},\qquad H_i=I-C_i^2 .
 \end{gathered}
\end{equation}
These are auxiliary operators in \(\B\). Put
\(\nu_i^2=\norm{\E S_i}\), \(a_i=\rho_i\nu_i\).
Since \(0\le H_i^2\le H_i\le S_i\), reversing the sums gives
\[
 \sum_i a_i^2\le\tfrac12\sum_i\rho_i^2d_i^2+
    \sum_{h\ge1}(8/64)^h\sum_j a_j^2
 \le\tfrac12(1+81/256)+\tfrac17\sum_j a_j^2 .
\]
In particular \(\sum_i a_i^2\le1\).

Set \(N_i=C_i Z_i\) and \(M_i=C_i N_i\).
The identity \(C_i S_i C_i=H_i\) and~\eqref{eq:allowances} give
\[
 N_iN_i^*\le(\ell_i+2^{-h})C_i^2+2^{2h}H_i
                         \quad(0\le h<i).
\]
At \(h=0\) the right side is \(I+\ell_i C_i^2\le(9/8)I\).
Since \(C_i\) commutes with \(H_i\), the same bounds hold for
\(M_iM_i^*\). For \(j>i\) we can now set \(h=j-i<j\) in the
bound at scale \(j\). Using \(C_iH_jC_i\le2^{-3h}I\)
from~\eqref{eq:back}, we obtain
\[
 \norm{C_iM_j}^2\le\ell_j+2^{-h}+2^{2h}2^{-3h}\le3\cdot2^{-h},
 \qquad \norm{M_i^*M_j}\le\norm{N_i}\norm{C_i M_j}\le2\cdot2^{-h/2}.
\]
The row and column sums of the Gram block norms are at most
\(9/8+4\sum_{h\ge1}2^{-h/2}=9/8+4/(\sqrt2-1)<11\).
The scalar Schur bound on the input block norms gives
\(\sum_i M_iM_i^*\le11I\). Regrouping by coordinate and
dividing the rows by \(\sqrt{11}\) gives the representation
\[
 g_1=\sum_{i\ge1} C_i^2 W y_i
 \quad\text{on}\quad \xi_1=\bigoplus_{i\ge1}\sqrt{11}\,\eta_i,
 \qquad \norm{\xi_1}^2=22\lambda\sum_i m_i\le99\lambda\norm p^2 .
\]
For an empty tail both the row and the input are zero.

\smallskip
\noindent\emph{Ordered error sum.}
Expanding the mean square of \(\sum_{i\ge1}H_i W y_i\) gives
\(\sum_{i,j}\ip{y_i}{\E_k[P_k\otimes H_{ik}H_{jk}]y_j}\).
The identity part of \(P=I+F\) costs at most
\((\sum_i u_i\nu_i)^2\le\lambda/64\).
For \(j>i\), \(h=j-i\), write \(H_jH_i=H_j-H_j C_i^2\).
In this order we have
\[
 C_i^2H_j^2C_i^2\le2^{-3h}C_i^2 S_i C_i^2\le2^{-3h}S_i .
\]
The mean-square triangle inequality on each fixed vector gives
\(\norm{\E H_iH_j^2H_i}^{1/2}\le\nu_j+2^{-3h/2}\nu_i\).
This bound also holds on the diagonal by contractivity.
The order of the factors now agrees with~\eqref{eq:mixed}
for \(D_k=H_iH_j\). Using \(\cn_+(y_i)\le\sqrt2\,\rho_i\)
and counting the diagonal twice, we bound the absolute
contribution of \(F\) by
\[
 \begin{aligned}
 &4\sqrt2\,\lambda\sum_{i\le j}
   \big(8^{-(j-i)}a_j+2^{-3(j-i)/2}a_i\big)\bn_+(y_j)\\
 &\qquad\le 8\lambda\left(\frac{1}{1-1/8}
                    +\frac{1}{1-2^{-3/2}}\right)<23\lambda .
 \end{aligned}
\]
Here we used Cauchy--Schwarz at each fixed gap. Adding the identity
part gives~\eqref{eq:tail}.
\end{proof}

\section{Agreement with a two-component correction}\label{sec:finish}

The second row approximates the tail on a small fixed input.
Estimating its contribution to each linear term separately
would still cost the norm of this input, whereas we need its
square. To prove~\eqref{eq:criterion} we keep both rows in the
agreement pairing and estimate the four resulting terms together.

We start with the aligned split of Lemma~\ref{lem:aligned},
with \(p_i=X_i\xi,\ q_i=Y_i\zeta\). We suppress identity factors
and the key when the meaning is clear.
Write \(x=Wp,\ y=Wq\). Matrices on the coordinate index commute
with both receiver algebras.

\subsection{Paying for the main row}

Adjust \(X,\xi\) by~\eqref{eq:jointinput} with \(c=\lambda\),
writing \(\xi_0\) for the new input. Let
\(G=I+\sum_i\widehat X_i V_X\widehat X_i^*\).
Then \(a_0^2=\norm{\xi_0}^2=h^2+\lambda\norm p^2\) and
\(\widehat L+\lambda(G-I)=L\le I\). As \(\widehat V_X\le V_X\)
and \(\widehat L^2\le I\), \(G_{\widehat X}\le G\) in~\eqref{eq:weighted}.
We can therefore apply Lemma~\ref{lem:excess} with \(u=\eta=\lambda\).
After weighting by \(W\), the row square satisfies
\begin{equation}\label{eq:mainrow}
 \widehat L+D_{\widehat X k}\le I+Z,\qquad
 Z=\lambda I+\Delta_k\ge0,\qquad \E Z\le2\lambda I .
\end{equation}
Choosing the full operator \(G\) in the allowance cancels the column
contribution exactly.

To combine the two rows without increasing their joint row
bound, we use functions of \(Z\) in \(\B\) whose squares will
supply complementary weights. Specifically, let
\[
 \begin{aligned}
 T_*&=(I+Z)^{-1/2},& L_X&=2T_*(I+T_*^2)^{-1},\\
 H_X&=(I-T_*^2)(I+T_*^2)^{-1},& U_X&=H_X T_*^{-1}.
 \end{aligned}
\]
We have \(L_X T_*=I-H_X\), \(L_X^2+H_X^2=I\),
\(0\le H_X\le I\), \(H_X\le Z\) and \(U_X^2\le Z\).
The last bounds follow from \(H_X=Z(2I+Z)^{-1}\).
The vector \(g_0=T_* x\) has contractive rows on \(\xi_0\)
by~\eqref{eq:mainrow}. For \(g_1,\xi_1\) from Lemma~\ref{lem:tail}
put
\begin{equation}\label{eq:rotate}
 g=L_X g_0+H_X g_1,\qquad
 e=x-g=H_X(x-g_1)=U_Xg_0-H_Xg_1 .
\end{equation}
The two weighted row families together have total row square at
most \(L_X^2+H_X^2=I\), so \(g\) is represented on
\(\xi_0\oplus\xi_1\).
Interchanging \(p,\B\) with \(q,\C\) gives \(f_0,f_1\),
\(f=L_Y f_0+H_Y f_1\) and \(e'=y-f\). With
\(a_i=\norm{\xi_i},\ b_i=\norm{\zeta_i}\) we have
\begin{equation}\label{eq:rowcost}
 \begin{gathered}
 a_0^2+b_0^2=2h^2+\lambda(1-2h^2)\le1,\qquad
 a_1^2+b_1^2\le99\lambda,\\
 \E H_X,\ \E U_X^2,\ \E H_Y,\ \E U_Y^2\le2\lambda I .
 \end{gathered}
\end{equation}

\subsection{Splitting a positive weight across the pairing}

When the intervening test commutes with the correction, we can
put a square root of \(H_X\) on each side of the pairing.
On the opposite vector, applying~\eqref{eq:diag} to the centered
part of \(P\) gives
\begin{equation}\label{eq:oppmain}
 \E\norm{H_X^{1/2}y}^2
 \le2\lambda\norm q^2+\sqrt2\,\lambda\cn_+(q)^2\le5\lambda .
\end{equation}
For the initial projection \(y_0\) of \(p\), we have
\(\norm{y_0}\le1\), \(\cn(y_0)\le1/\sqrt\lambda\) and
\(\bn(y_0)\le h+\sqrt\lambda/2\le1\) by~\eqref{eq:budget}.
Here~\eqref{eq:mixed} with \(D_k=H_X\) and \(H_X^2\le H_X\) gives
\[
 \E\norm{H_X^{1/2}W y_0}^2
 \le2\lambda+2\lambda\sqrt{1+\lambda^{-1}}\,\sqrt2\sqrt{2\lambda}
 \le8\lambda .
\]
For the rest of the vector we have~\eqref{eq:tail}. Combining
these estimates by the mean-square triangle inequality gives
\begin{equation}\label{eq:meansq}
 E^2:=\E\norm e^2\le\E\norm{H_X^{1/2}(x-g_1)}^2
               \le(\sqrt8+\sqrt{24})^2\lambda<60\lambda .
\end{equation}
The exchanged estimates hold for \((E')^2:=\E\norm{e'}^2\) and for
\(H_Y^{1/2}x\).

\subsection{Using disagreement to isolate two linear terms}

At each key put \(\Sigma=(Q_{kx_0}-Q_{kx_1})^\tp\), so \(W\Sigma W=A\).
Then \(W^2=P\) identifies the two disagreement costs
in~\eqref{eq:pairedsplit} with those in~\eqref{eq:split}. Apply
\eqref{eq:residual} to \(B=B_k,C=C_k\) and~\eqref{eq:rotate}.
We first estimate the terms containing \(e\).

\smallskip
\noindent\emph{The part \(I-\Sigma C\).}
This commutes with \(H_X^{1/2}\). By~\eqref{eq:rotate},
\eqref{eq:oppmain} and~\eqref{eq:meansq}, its mean absolute contribution
is at most \(2\sqrt{5\cdot60}\,\lambda<35\lambda\).

\smallskip
\noindent\emph{The part \(\Sigma B\).}
Writing \(e=H_X x-H_Xg_1\), the first summand satisfies
\[
 \abs{\E\ip y{\Sigma BH_X x}}
   =\abs{\ip q{(\E[A_k\otimes B_k H_X])p}}
   \le 2\lambda\cn_+(q)\bn_+(p)\le3\lambda
\]
by~\eqref{eq:mixed}. In the negative term we replace \(y\) by
\(f\). To estimate the difference we write \(e'=U_Y f_0-H_Y f_1\).
Since \(U_Y\) commutes with \(\Sigma B H_X\) and the representing rows
of \(g_1\), we can move it to their input.
By duality the mean cost is at most
\(b_0\E\norm{U_Y\xi_1}\le b_0\sqrt{2\lambda}\,a_1\)
because \(\xi_1\) is fixed. The other term costs at most
\(\cn(H_Y f_1)\bn(\Sigma B H_Xg_1)\le b_1a_1\).
The term \(-\ip{\Sigma f}{B H_X g_1}\) retains its sign so that we
can combine it with the main pairing. Together with the
exchanged substitution below, the two errors cost at most
\[
 \sqrt{2\lambda}(b_0a_1+a_0b_1)+2a_1b_1
       \le(\sqrt{198}+99)\lambda
\]
by~\eqref{eq:rowcost} and Cauchy--Schwarz.

For \(e'\) use \(H_Y^{1/2}\) against \(I-\Sigma B\) and
\(CH_Y\) against \(A\), with the same costs \(35\lambda,3\lambda\).
Replacing \(x\) by \(g\) in the subtraction incurs the second
substitution error above and leaves \(-\re\ip{CH_Y f_1}{\Sigma g}\).
Thus the signed expression still to bound is
\begin{equation}\label{eq:joint}
 \mathcal J=\re\big(\ip{C f}{B g}
      -\ip{\Sigma f}{B H_X g_1}-\ip{C H_Y f_1}{\Sigma g}\big).
\end{equation}
Bounding the subtractions separately by their input norms could
lose a factor of order \(1/\sqrt\lambda\).

\subsection{The joint estimate}

To preserve these signs we write \(g=g^{(0)}+g^{(1)}\) and
\(f=f^{(0)}+f^{(1)}\) for the weighted summands, so
\(g^{(1)}=H_X g_1,\ f^{(1)}=H_Y f_1\).
Their joint row representations have the form
\[
 g_i^{(\alpha)}=G_i^\alpha\xi_\alpha,\quad
 f_i^{(\delta)}=F_i^\delta\zeta_\delta,\qquad
 \sum_{\alpha,i}G_i^\alpha(G_i^\alpha)^*\le I,\quad
 \sum_{\delta,i}F_i^\delta(F_i^\delta)^*\le I .
\]
Here \(\alpha,\delta\in\{0,1\}\) and \(F_i^\delta\) denotes a row
over \(\C\). Summing over \emph{all four} pairs allows us to
include both subtractions in the factors. Expanding~\eqref{eq:joint}
in this way yields
\[
 \sum_{\alpha,\delta}
 \re\ip{(C-\alpha \Sigma) f^{(\delta)}}{(B-\delta \Sigma)g^{(\alpha)}}
   =\mathcal J+\re\ip{\Sigma f^{(1)}}{\Sigma g^{(1)}}.
\]
The additional term has modulus at most \(a_1b_1\) by duality.
For fixed \(\alpha,\delta\) write \(D=(B-\delta \Sigma)G^\alpha\),
\(D'=(C-\alpha \Sigma)F^\delta\). By~\eqref{eq:jointarray} the summand is
the real pairing of the arrays
\[
 \big(D_{ij}^*(\zeta_\delta)_l\big)_{ijl},\qquad
 \big((D'_{il})^*(\xi_\alpha)_j\big)_{ijl}.
\]
For fixed \(\delta\) we first concatenate both \(\alpha\) rows.
The multiplier \(B-\delta \Sigma\) increases the row norm by at most
\(1+\delta\) by scalar coordinate contractivity and the triangle
inequality. The first arrays thus cost at most \(b_0^2+4b_1^2\)
in squared norm. Fixing \(\alpha\) instead bounds the second
arrays by \(a_0^2+4a_1^2\). Taking half the sum gives
\begin{equation}\label{eq:sumjoint}
 \mathcal J\le\tfrac12(a_0^2+b_0^2)+2(a_1^2+b_1^2)+a_1b_1
       \le h^2+\left(\tfrac12+\tfrac52\cdot99\right)\lambda .
\end{equation}
The coefficient of \(h^2\) cancels \(\re\ip q p\) exactly.

\begin{proof}[Conclusion of the comparison principle]
By~\eqref{eq:split}, \eqref{eq:residual}, \eqref{eq:splitbound}
and~\eqref{eq:sumjoint},
using \(EE'+2(E^2+(E')^2)\le5\cdot60\lambda\), we obtain
\[
 \begin{aligned}
 \tfrac12\ip v{\G v}
 &\le \left[10+2(35+3)+\sqrt{198}+99+
             \tfrac12+\tfrac52\cdot99+5\cdot60\right]\lambda\\
 &=(733+\sqrt{198})\lambda<748\lambda .
 \end{aligned}
\]
This holds for every unit vector. Equation~\eqref{eq:game} gives
\(\win-1/2\le\win^{(12)}-1/2\le374\lambda\) for every finite \(t\ge2\).
\end{proof}

\section{A smaller constant at small redundancy}\label{sec:phase}

We apply the fixed-message transfer of Section~\ref{sec:jointmoments}
before averaging a binary pair. The full-message estimate gives the
large-suffix constant. A covariance bound on the odd entries covers
the remaining lengths.
\begin{proposition}[Compressed phase key]\label{prop:six}
Under the same recovery, secrecy, efficiency and receiver requirements
as Theorem~\ref{thm:successive}, each of the key lengths
\(5n-s,\ 6n-s,\ 2n+m+2\max\{m,s\}\) gives
\begin{equation}\label{eq:sharp}
      \eps\le\min\left\{\frac{\sqrt{1+3/r}}4,\frac5{2\sqrt r}\right\}.
\end{equation}
\end{proposition}

\subsection{The three field laws}\label{sec:phasemoment}

\begin{proof}[Proof of Proposition~\ref{prop:six}]
Put \(d=\max\{m,s\}\). We first retain the linear phase.
In the encoder~\eqref{eq:encoder} we use the lift~\eqref{eq:polar}
on the whole field \(D=\F_{2^n}\) in an \(n\)-element polynomial
basis. The phase coefficients \(a_{\rm ph},b_{\rm ph},c_{\rm ph}\)
control the linear phase, quadratic lift and trace of the cube.
Draw all three and the hash coefficients
\(\alpha,\delta,\eta\) independently and uniformly from \(D\).
We embed an \(m\)-bit string \(u\) in the first \(m\) coordinates
by \(\iota\) and project onto the last \(s\) by \(\pi\).
With \(X=\iota(u)\) the encoder parameters are
\begin{equation}\label{eq:six}
 w=0,\qquad
 \theta_y=(-1)^{\tr_D(a_{\rm ph}y+c_{\rm ph}y^3)}
              \ii^{q_{b_{\rm ph}}(y)},\qquad
 L(u)=\pi(\alpha X+\delta X^2+\eta X^4).
\end{equation}
All Frobenius powers are binary linear. Use three choices of hash.
The displayed law costs \(6n\) bits. Setting \(\eta=0\) costs \(5n\).
With \(\eta=0\) we can also draw \(\alpha,\delta\) in a separate
field of degree \(d\), taking a binary linear injection \(\iota\)
and a surjection \(\pi\) there, for \(3n+2d\) bits. In each case
conditioning on \(\eta\) only translates prescribed outputs.
One nonzero input has uniform image, and the two rows
\((X,X^2),(Y,Y^2)\) have determinant \(XY(X+Y)\ne0\) at distinct
nonzero inputs. Projection therefore gives probabilities
\(\beta=1/r,\beta^2\) for one and two specified values.

\paragraph{One message.}
For equal-length lists of at most three vertices the phase moment
\(\E\prod_j\theta_{y_j}\overline{\theta_{y'_j}}\) detects equality
of multisets. Pad by zeros since \(\theta_0=1\).
Averaging over \(a_{\rm ph}\) forces equality of \(\sigma_1\) by
trace nondegeneracy. By~\eqref{eq:polar},
\[
 \sum_j q_{b_{\rm ph}}(y_j)
 =q_{b_{\rm ph}}(\sigma_1)-2\tr_D(b_{\rm ph}\sigma_2)\pmod4 .
\]
Thus \(b_{\rm ph}\) tests \(\sigma_2\), and \(c_{\rm ph}\) tests \(p_3\).
The identity \(p_3=\sigma_1^3+\sigma_1\sigma_2+\sigma_3\) fixes
\(\sigma_3\). Both triples are the roots of the same monic cubic
with multiplicities. Conversely equal multisets give product one.

For fixed \(x\), \eqref{eq:walsh} now gives \(R=N\rho_{k,x}^\tp\ge0\)
with \(\E R=I\). In \(R-I\) the message signs cancel on matching
multisets. Two edges must be opposite and three must form a directed
triangle, with pairwise distinct prefixes because \(L(0)=0\).
Two consecutive hash equations imply the third. Thus the weights
are exactly \(\beta,\beta^2\), with no parity restriction.
Section~\ref{sec:jointmoments} gives~\eqref{eq:jointbound} and its
refinement for all three laws.

\paragraph{A pair.}
For \(\Delta=x_0+x_1\ne0\), the odd and even restrictions of
\eqref{eq:walsh} give~\eqref{eq:cov} with \(\beta_A=\beta_F=1/r\).
Only in \(F=P-I\) must all three prefixes have the same parity
against \(\Delta\). Each surviving triangle still has weight \(r^{-2}\).
In particular, for~\eqref{eq:fluct} with \(L\le I,\ V_X\le uI\),
\begin{equation}\label{eq:third}
 \E\sum_i Z_{ki}^*D_{Xk}^2 Z_{ki}\le
       [\beta u+\beta^2(4u^2+u)] V_X .
\end{equation}
Indeed~\eqref{eq:jointsecond} gives the identity term. Restrict both
rows in~\eqref{eq:jointorders} to one parity and use unit signs.
The column squares of the two restrictions sum to \(V_X\), so
there is no factor for combining paths.

Lemma~\ref{lem:overlap} gives \(\eps\le\sqrt{1+3/r}/4\) for all \(s\).
For \(s<6\), \(r+3\le35<100\), so this is at most \(5/(2\sqrt r)\).
For \(s\ge6\) take \(a=1/2\) in the refined fixed-message estimate.
It gives \(\eps\le2\sqrt2\sqrt{1/(2r)}=2/\sqrt r\le5/(2\sqrt r)\).
This proves the minimum in~\eqref{eq:sharp} on the entire range.
\paragraph{Removing the linear phase.}
Write \(\tr_D(a_{\rm ph}y)=v(a_{\rm ph})\cdot y\), with
\(v(a_{\rm ph})=(v_1,v_2)\)
uniform by nondegeneracy of the trace pairing. The corresponding
diagonal character translates the Hadamard input by \(v(a_{\rm ph})\).
Relabeling the private suffix by \(z'=z+v_2\) changes the input to
\((x+w+L^\tp z',z')\), where \(w=v_1+L^\tp v_2\).
Thus we can omit \(a_{\rm ph}\) in~\eqref{eq:six} and use an independent
uniform \(m\)-bit \(w\) in~\eqref{eq:encoder}. Conditional on the
other seeds, exactly \(2^s\) values of \(a_{\rm ph}\) give each \(w\).
The mixed ciphertext agrees for each original key and every message.
After release each receiver can compute this shorter key locally.
Pulling the short-key effects back to the long key preserves
cross-key commutation, the means~\eqref{eq:jointmean} at each key
and the joint score. No moment assertion about the residual phases
alone is needed. All three lengths drop by \(s\), giving
\(6n-s,5n-s,2n+m+2d\), respectively, including the mask.
The lift and \(y^3=y\,y^2\) give quadratic bit phases and an
\(O(n^2)\)-gate Clifford diagonal. Field construction
(Section~\ref{sec:fields}) and classical preparation take polynomial
time. Inversion in~\eqref{eq:encoder} is exact and the uniform mask
gives mean \(I/N\) with \(s\) private bits.
\end{proof}

\subsection{Simultaneous guarantees after compression}\label{sec:fieldjoint}
The same pullback proves~\eqref{eq:jointbound} for every finite
independent label law. In particular, for \(s=m+2\lambda+4\) we have
\(d=s\), and the two substitutions in the proof of Theorem~\ref{thm:joint}
give both probability bounds for one scheme using
\[
 3n+2d-s=2n+m+2d=3m+4s=7m+8\lambda+16
\]
fair key bits. The quadratic Boolean operation bound in that theorem
is specific to the polynomial implementation.

\section{Existence of public lists for many receivers}\label{sec:many}

The preceding bounds already apply to two receivers. When there
are enough receivers to assign one to each unordered pair of
challenge states, a single classical record suffices for optimal
play. In this regime a finite search for public bases yields
short keys without an efficiency guarantee.

\begin{proposition}[Finite search, with no efficiency bound]\label{prop:list}
For each \(1\le m<n\) there exists a public list of \(r\) complex
unitary matrices with rational real and imaginary parts such that
a perfectly correct and perfectly secret scheme with \(n\) fair key
bits and \(s\) private bits has \(\eps\le\sqrt{11/r}\) for every
finite \(t\ge N/2\) in \(\qc\). For \(s\ge3\), another list gives
\(n-3\) fair key bits and \(\eps\le9/\sqrt r\) for
\(t\ge\max\{2,N/16\}\).
The public description is excluded from the key count. There is no
polynomial bound here on its length, the circuit size or the search time.
\end{proposition}

In the spatial setting the optimal joint success approaches a
classical-record value as the number of receivers grows
\cite[Theorem~10]{BCR25}. For finitely many keys we can give
a sufficient receiver count for exact equality in either model.

\begin{lemma}\label{lem:types}
For a fixed challenge pair let \(J\) count the unordered pairs
\(\{\rho_{kx_0},\rho_{kx_1}\}\) as \(k\) varies. If \(t\ge J\), the
optimal joint success in either model equals the optimal success
from a classical record made before key release.
\end{lemma}
\begin{proof}
Sharing a record proves one inequality. For the converse we
assign a distinct receiver to each type and fix an orientation
of its two states. Within each type we average the designated
receiver's binary effects over the conditional key distribution,
reversing the answers for reversed keys. Different types now
use different receivers, so their effects commute even across
keys. Their products form a joint POVM that \(\Phi\) pulls back
to the ciphertext space. Its outcome is a table of one answer
per type, available before key release.

After orienting the challenge bit, the input state conditional on the
type and that bit is independent of the key within the type.
Consequently the success of the table entry, restored to the true
orientation, equals the designated receiver's conditional marginal
success averaged within the type. This bounds the all-correct
probability in that type. Averaging proves the claim.
\end{proof}

\subsection{A finite list of bases}

We seek \(L\) public orthonormal bases in dimension \(N\).
In basis \(j\) we partition the vectors into \(M\) blocks of
size \(r\) with projections \(Q_{j,x}\). The secret key consists
of a uniform index \(j\) and an independent uniform \(m\)-bit
mask \(z\). The ciphertext is
\(Q_{j,x+z}/r\). The mask gives perfect secrecy and the block measurement
gives perfect correctness. Each nonzero \(\Delta=x_0+x_1\) divides
the labels into \(M/2\) disjoint pairs per basis. Hence \(J\le LM/2\).

The metric uncertainty estimates of Fawzi, Hayden and Sen~\cite{FHS}
and Adamczak~\cite{Ada} motivate the list argument. We give a direct
bound with constants.

\begin{lemma}\label{lem:list}
For every positive integer \(L\) there is a list for which, for
every nonzero difference and every choice of signs on its oriented
pairs, the mean of the signed block reflections has norm strictly
less than \(2\sqrt{10/L+1/r}\). Simultaneously for every pair the
classical-record advantage is at most
\begin{equation}\label{eq:list}
                       \sqrt{10/L+1/r}.
\end{equation}
\end{lemma}
\begin{proof}
To bound the advantage uniformly over records, we first express
the choice of answer by a sign. For fixed \(\Delta\) we orient
its pairs \(e=(x,x+\Delta)\) and assign arbitrary signs
\(\omega_{j,e}\). In basis \(j\) the operator
\[
 D_j=\sum_e\omega_{j,e}(Q_{j,x}-Q_{j,x+\Delta})
\]
is a balanced reflection. For any record POVM \((E_i)\) the optimal
advantage is
\[
 \frac{1}{4rLM}\sum_{i,j,z}
 \abs{\Tr E_i(Q_{j,x_0+z}-Q_{j,x_1+z})}
 \le \frac12\max_\omega\norm{L^{-1}\sum_jD_j}.
\]
Indeed the two orientations give equal absolute values, signs can
be chosen separately at each outcome, and \(\sum_i\Tr E_i=N\).
A record may always be coarsened to a finite answer table.

We now sample the bases independently from Haar measure. For
fixed signs and a unit vector \(v\), the real variable \(v^*D_jv\)
has law
\(2B-1\) for \(B\) beta distributed with parameters \(N/2,N/2\).
This follows by normalizing independent exponential coordinates.
The density of \(2B-1\) is proportional to
\((1-x^2)^{N/2-1}\) on \([-1,1]\), so the odd moments vanish and
\[
 \E(2B-1)^{2k}
 =\frac{(2k-1)!!}{\prod_{i=1}^k(N+2i-1)}
 \le\frac{(2k-1)!!}{N^k}.
\]
The exponential series gives \(\E\exp(u v^*D_jv)\le\exp(u^2/(2N))\).
Thus the tail of the absolute empirical mean at \(a>0\) is at most
\(2\exp(-NLa^2/2)\).

A maximal \(1/4\)-separated set of unit vectors has size at most
\(9^{2N}\) by the disjoint-ball volume bound and is a \(1/4\)-net.
For a Hermitian operator the largest absolute quadratic form on this
net is at least half its norm, since replacing the vector costs at
most twice its distance times the norm. Summing over the net, the
differences and the sign assignments gives a failure probability at most
\[
 2M\,9^{2N}\,2^{LM/2}\exp(-NLa^2/2).
\]
At \(a=\sqrt{10/L+1/r}\) the exponent \(NLa^2/2=5N+LM/2\)
strictly exceeds the log prefactor, since
\(\ln(2M)\le\ln N\le N/2,\ 2\ln9<9/2,\ \ln2<1\).
With positive probability all sign tests have operator norm strictly
below \(2a\). The factor \(1/2\) in the record bound proves~\eqref{eq:list}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:list}]
The strict inequality in the preceding proof is what allows a
finite search with rational data. For each positive integer
\(L\) we enumerate \(L\)-tuples of rational skew-Hermitian
matrices by increasing height and form their Cayley transforms.
For each nonzero difference and each assignment of signs, let
\(D=L^{-1}\sum_jD_j\). We accept a list if all the matrices
\(4(10/L+1/r)I-D^2\) are positive definite. This is a finite
rational test per candidate by the principal-minor criterion.
The Cayley
transform \(X\mapsto(I-X)(I+X)^{-1}\) covers unitaries avoiding
\(-1\), by the inverse formula. These are dense by scalar rotation.
Approximating the skew-Hermitian inputs by rational ones and using
the strict inequalities above proves termination. For \(L=r\) the
test uses \(44I/r-D^2\) and checks \(2^{N/2}\) sign assignments per
difference. A dense list has \(rN^2\) complex entries.

For powers of two \(L\) the mask and basis cost \(m+\log_2 L\)
fair bits. The encoder selects a vector within the block with
\(s\) private bits. Applying Lemmas~\ref{lem:types}
and~\ref{lem:list} with \(L=r\) and \(L=r/8\), respectively,
gives the two claims, since \(LM/2=N/2\) and \(N/16\) in the
respective cases.
\end{proof}

For target \(0<\eps\le1/32\), let \(u=\lceil\log_2(11/\eps^2)\rceil\).
If \(u\le s\) and \(t\ge2^{m+u-1}\), the encoder can use the first
list on \(m+u\) active qubits and append \(s-u\) independent
maximally mixed qubits. As in Corollary~\ref{cor:padding},
this preserves the game value
and gives mean ciphertext \(I/2^n\). Thus the minimum
fair-bit count for this target lies between
\(m+2\log_2(1/\eps)-9\) and \(m+u\).
The limiting exponent alone is weaker than a bound with a fixed
prefactor. For example, using \(u=s-\lfloor\sqrt s\rfloor\) on the
active register and \(t\ge2^{n-1}\) gives
\(\eps=\Theta(2^{-u/2})\) by Theorem~\ref{thm:lower} and
Proposition~\ref{prop:list}. Then \(-\log_2\eps/s\to1/2\) while
the key has \(n-\lfloor\sqrt s\rfloor\) bits.

\section{A single-ciphertext computational application}\label{sec:application}

A public-key transformation of Ananth and Kaleoglu~\cite{AK} uses
single-key functional encryption. Ananth et al.~\cite{AKLLZ}
discuss preservation of indistinguishability, and
\c{C}akan et al.~\cite{CGKY25} consider multi-copy security.
For one ciphertext we count the components in a transformation
using receiver non-committing encryption~\cite[Appendix~E]{HKNY},
with the bit construction of Hiroka et al.~\cite[\S1.3]{HMNY}.
\begin{headerbound}
Take a perfectly correct symmetric payload with \(\ell\) fair key bits
and unanimous UE-IND success at most \(1/2+\eps\) for any pair and
two commuting receivers. Use a classical public-key bit scheme with
post-quantum IND-CPA security and honest error at most \(\delta\)
for either bit. All lengths and honest running times are polynomial in
a common security parameter. In the experiment below, for every
quantum polynomial-time adversary choosing the pair and splitting
the ciphertext, and two noncommunicating quantum polynomial-time
receivers, unanimous success
is at most \(1/2+\eps+\ell\eta\). Here \(\eta\) bounds the absolute
acceptance probability difference for each of the \(\ell\) base
reductions below. An abort loses. Honest recovery error is at most
\(\ell\delta\). One challenge uses \(2\ell\) published base keys,
\(2\ell\) header ciphertexts and \(\ell\) indexed secret keys at release.
\end{headerbound}

\paragraph{Setup, challenge and release.}
At setup the recipient generates two independent base key pairs
\((pk_{i,j},sk_{i,j})\), \(j=0,1\), for each \(1\le i\le\ell\),
independently across positions. The recipient publishes all \(2\ell\)
public keys. The real secret key retains, for each position, a hidden
independent fair index \(J_i\) and \(sk_{i,J_i}\). The other secret
key is erased. Independence allows the indices to be drawn at setup.

After publication the adversary fixes a pair of distinct messages before
the fair challenge bit and fresh payload key \(k\) are drawn.
The sender encrypts the selected message with \(k\) and encrypts
each \(k_i\) under both \(pk_{i,0}\) and \(pk_{i,1}\) with fresh coins.
The splitter receives this one payload and its classical header.
Only after the split do both receivers receive the same list
\((J_i,sk_{i,J_i})_{i=1}^{\ell}\).

\begin{proof}
\emph{Simulated header.}
The simulator keeps both secret keys at each position. It draws
a uniform string of order bits \(U_1,\ldots,U_\ell\) independently
of the payload and base keys. This fixes the plaintexts in the
header before the simulator knows the payload key. It encrypts
zero on branch \(U_i\) and one on the other branch. Only after
learning \(k\) does it open branch \(J_i=U_i+k_i\), with addition
modulo two.

In the real and simulated distributions the opened indices are
independent fair bits conditional on \(k\) and the public keys.
For this distributional comparison alone, pre-sample the indices
and set \(U_i=J_i+k_i\) in the simulated law. The only changes
are the unopened plaintexts, from \(k_i\) to \(1-k_i\).
We change these branches one at a time. For the changing position the
reduction places its IND-CPA challenge public key on the unopened
branch at setup. It generates every other key pair, publishes the
public keys, runs pair selection, and prepares the fresh payload.
It submits \((k_i,1-k_i)\) for the base challenge and fills every
other header slot according to the hybrid. It can release all selected keys and
accept exactly on joint success. Let \(\eta\) bound the absolute
difference of its acceptance probabilities for the two base challenge
choices in each hybrid. The total change is at most \(\ell\eta\).

It remains to realize the simulated experiment with separated
receivers. Since the simulated public data and header are
independent of the payload key, the splitter in the payload game
can simulate setup and message selection before the challenge.
Before the split it privately supplies \emph{each} local simulator
with both candidate secret keys and the order bit \(U_i\) for
every position. The simulated adversary has no access to these
records.

Only after release of \(k\) does each local simulator compute
the same indices \(J_i\) and give its simulated receiver just the
selected list \((J_i,sk_{i,J_i})_{i=1}^{\ell}\). Both sites have
all the data for this computation, so they need no communication.
Thus simulated success is at most \(1/2+\eps\), and real success
is at most \(1/2+\eps+\ell\eta\). A union bound on the \(\ell\)
selected base decryptions gives honest error at most \(\ell\delta\).
\end{proof}
For \(s=o(n)\), \(s\to\infty\), \eqref{eq:count} gives \(2n+o(n)\)
components of each of the first two kinds. With~\eqref{eq:examples} the counts are
\(2n\) and \(9n/5\) of each for the two respective parameter choices.
The shortest choice in Proposition~\ref{prop:six} gives \(2(2n+m+2\max\{m,s\})\) of each.
The unconditional \(\qc\) guarantee applies to the underlying payload
with one fresh key and one ciphertext. This computational comparison
does not cover repeated encryption under the same key or a batch of
challenges.

\begin{table}[tbp]
\centering\small
\caption{Error budgets for one ciphertext. The first five rows use information-theoretic bounds. Only the header comparison
adds a computational loss to a payload bound.}\label{tab:budget}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.22\linewidth}@{\hspace{.02\linewidth}}p{.40\linewidth}@{\hspace{.02\linewidth}}p{.33\linewidth}@{}}
\hline
Estimate & Dependence and release order & Cost or conclusion\\
\hline
Hidden label & Label law and splitter fixed, effects after release
& Excess \(\le4\sqrt{a\beta}\), or \(\le2\sqrt2\sqrt{a\beta}\) for \(s\ge6\)\\
Short measurement & Successful seeds keep their mass. The test may use the seed and outcome.
& Success costs \(\le E_0\), rank failure costs \(\le2E_0\) in mean distance\\
Prefix repairs & Past keys only for inputs, final key allowed for the common test
& Each rms error \(\le5\theta\), \(\E\Delta^2\le300\theta\)\\
Terminal score & Paired rows fixed given the prefix, one fresh last key
& Score \(\le642\lambda+100\theta\), divide by four\\
Global comparison & Fixed tail input, \(\E P=I\) and~\eqref{eq:axiom}
& Score \(<2\cdot748\lambda\), advantage \(\le374\lambda\)\\
\hline
Real to simulated & Publish keys before pair choice. Change one unopened branch per hybrid.
& \(\ell\) differences of at most \(\eta\) each\\
Simulated payload & Private local records before split. Selected list only after release.
& Simulated \(\le1/2+\eps\), real \(\le1/2+\eps+\ell\eta\)\\
Honest decryption & One selected branch at each position
& Failure \(\le\ell\delta\)\\
\hline
\end{tabular}
\end{table}

\section*{Finite verification}

For Theorem~\ref{thm:joint} the companion program \texttt{verify.py}
checks the ranks of the hash maps, extension fibers, polarization,
the cubic identity, and exact circuit amplitudes and inverse Walsh
transforms at small lengths. At \(m=2,s=1\), for one fixed message,
it evaluates all \(178\,808\) ordered words of one to three
off-diagonal entries over the \(2^{19}\) keys. It enumerates the
hash strings and factors the sums over independent phase and mask
bits. The resulting moments test both sums in~\eqref{eq:jointorders}
on a noncommuting matrix example. For the same message and lengths,
the program also compares these scalar moments with those obtained
directly from the compressed field key of Appendix~\ref{sec:fieldjoint},
before any restriction to a binary pair. For aligned rows with
\(\xi\ne\zeta\), independent rational calculations check the
variances of \(D_X\zeta\) and \(D_Y\xi\) used in
\eqref{eq:jointopposite}--\eqref{eq:jointother}. Exchanging the
inputs changes both values. The program also checks all 48 ordered
coefficients in~\eqref{eq:jointsquares}, the marginal
matrix example and the parameter substitutions. The variational
construction and the bounds for general operators are proved
analytically in Section~\ref{sec:joint}.

For the successive measurements the program checks the exact length
recurrence, grid overlaps and conditional bias. On a small grid it
compares the row space of the evaluation table over all assignments
of the shared cells with the independently expanded coefficient span.
It tests the Pauli Fourier identity, changes
of history basis, the transpose in the row square, the dual allowance
and the row pairing defect. The terminal tests include all six-point
subsets of the field of order sixteen, all phase seeds in the
two-qubit example, and a comparison of the two ordered triangle sums
with an independent moment calculation on noncommuting rows. A reduced
prefix circuit checks the score and disagreement identities, including
equal final substrings and the order of the correction factors.

The program enumerates the Hankel strings for \(1\le s\le9\),
checks the shared form for \(2\le n\le5\) and all \(1\le m<n\),
and tests 30 quadric parameter triples and 23 projected families.
It also checks the compressed masks, key counts and scalar constants,
including the strict comparison of the log prefactor with \(5N+LM/2\)
in Lemma~\ref{lem:list} for selected list lengths through \(n=256\).
For \(n=2,3,4,5\) and \(s=\lfloor n/2\rfloor\) it encloses eight
winning-operator norms by integer arithmetic. Four phase examples
use the two-coefficient hash and the full \(n\)-bit linear seed \(a_{\rm ph}\)
before compression in~\eqref{eq:six}. Four auxiliary field examples
use observables paired under mask translation. All eight upper
endpoints lie below \(1/2\). Each enclosure concerns fixed observables.
The optional numerical tests use other matrices, including a shared
trace-form example with value above \(1/2\).

The additional arithmetic checks cover both suffix regimes of
Proposition~\ref{prop:six}, the propagation and comparison constants,
and the opened and unopened header bits for \(1\le\ell\le8\).
For five cubic parameter choices, 90 ordered tests with integer
matrices compare the two coefficients of~\eqref{eq:twoorders}
on positive inputs, including the empty even list at \(m=1\).
The program also compares the printed bounds with literal formulas
separately from its arithmetic tests.

The label tests count seed trials with multiplicity. The 442 cubic
and 3,552 packed trials give 397 and 3,424 distinct tables,
respectively, counting by \(n,m\) and ordered binary labels.
The tests include 697,845 nonconstant character sums,
the replacement of the zero multiplier, signed projector
identities in 212 mask and difference cases, the three terms
of~\eqref{eq:quarter} for 324 common words, and 1,452 scalar score
tests. On 24 sampled circuits of 16 to 128 qubits the program checks
binary completions and generator phases, with amplitude ratios at
selected basis indices.

The 30 comparisons in Section~\ref{sec:frameglobal} test both \(A,F\)
for all three nonzero differences at \(m=2\). There are 24 cubic
cases and six packed cases. Two cubic choices have \(b=h\).
The other two have \(\ell=n\), with \((n,h,b)=(9,4,3),(10,5,3)\).
On the active qubits the largest nonidentity eigenvalues for \(A\)
are \(23/32,47/64\), respectively, and for \(F\) both are \(3/8\).
The longer loops over key budgets and exponents check arithmetic.

Separate floating-point tests use left and right multiplication on
two-by-two matrices with noncentral vector states. They exercise
the reversed Gram block, dual cost, row order and repair error over
all keys and differences of two four-qubit examples, with the
modular pairing checked on selected cases. The packed example has
\(g=0\), outside the strict range of Theorem~\ref{thm:packed}.
In both examples the uniform repair and score bounds exceed \(1\)
and \(2\), respectively. The program separately checks tighter
inequalities using the measured row errors. It neither
optimizes over receiver strategies nor certifies the infinite-dimensional
estimates, asymptotic claims or public-list existence.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}